\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=29mm,top=27mm,bottom=29mm,headheight=15pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{lmodern,amssymb}
\usepackage[final]{microtype}
\usepackage{booktabs,array,enumitem,xcolor,fancyhdr,needspace}
\usepackage[unicode,colorlinks=true]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{152631}
\definecolor{deep}{HTML}{095953}
\definecolor{slate}{HTML}{465968}
\hypersetup{linkcolor=deep,citecolor=deep,urlcolor=deep,
 pdftitle={Distinct indices in coset covers and partitions of groups},
 pdfauthor={Zhao, Chunyin and Zhou, Taiheng},
 pdfsubject={Coset partitions, finite groups, composition factors and finite images},
 pdfkeywords={Herzog-Schonheim conjecture, Erdos problem 274, distinct covering systems}}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt,parsep=1pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},ref=\textup{(\roman*)}}
\newtheoremstyle{result}{8pt}{7pt}{\itshape}{}{\bfseries\color{deep}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\ee}{\mathbb E}
\newcommand{\prb}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathfrak C}
\newcommand{\DD}{\mathfrak D}
\newcommand{\EE}{\mathfrak E}
\newcommand{\MM}{\mathfrak M}
\newcommand{\BB}{\mathfrak B}
\newcommand{\AAc}{\mathfrak A}
\newcommand{\XX}{\mathfrak X}
\newcommand{\calU}{\mathcal U}
\newcommand{\calV}{\mathcal V}
\newcommand{\calI}{\mathcal I}
\newcommand{\calT}{\mathcal T}

\newcommand{\mc}[1]{\mathcal{#1}}

\newcommand{\gen}[1]{\langle #1\rangle}

\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PSU}{\mathrm{PSU}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\St}{\mathrm{St}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\core}{\operatorname{core}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\odd}{\operatorname{odd}}

\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\hs}{Herzog--Sch\"onheim}
\newcommand{\Erd}{Erd\H{o}s}
\newcommand{\cod}[1]{\texttt{#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ghlink}{\href{https://github.com/IEadCa1/erdos-274/tree/v0.1.0}{\texttt{IEadCa1/erdos-274}, tag \texttt{v0.1.0}}}
\newcommand{\ha}{\delta_r}
\newcommand{\dpv}{D_*}

\newcommand{\px}{P^+}

\title{Distinct indices in coset covers and partitions of groups}
\author{Zhao, Chunyin \and Zhou, Taiheng}
\date{December 2026}
\begin{document}
\thispagestyle{plain}
\phantomsection\pdfbookmark[1]{Title and abstract}{titlepage}
\begin{center}
{\fontsize{22}{26}\selectfont\bfseries\color{ink} Distinct indices in coset covers\\[2pt] and partitions of groups\par}
\vspace{9pt}
\begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
\large\href{https://github.com/Naszt}{Zhao, Chunyin}&
\large\href{https://github.com/IEadCa1}{Zhou, Taiheng}\\[-1pt]
\footnotesize\href{https://github.com/Naszt}{\texttt{github.com/Naszt}}&
\footnotesize\href{https://github.com/IEadCa1}{\texttt{github.com/IEadCa1}}
\end{tabular}\par
\vspace{4pt}
{\small\itshape\color{slate}The authors are listed in lexicographic order by surname.\par}
\vspace{4pt}
{\small Preprint, December 2026\quad\textperiodcentered\quad Prepared with assistance from OpenAI Codex\par}
\end{center}

\begin{abstract}
We study finite coset covers and partitions with distinct subgroup indices.
For partitions of a finite group of order \(n\), we give a computer-assisted
argument for the \hs{} conjecture under the condition
\(\prod_{p\mid n}p/(p-1)\le 6.332\). This includes every order with at
most ten distinct prime divisors. We also give two criteria with no
restriction on the cyclic composition factors. In one, the orders of the
nonabelian factors have no prime divisor above eleven. In the other, each
nonabelian factor has a faithful permutation representation of degree at
most thirteen. The proof compares projections onto four quotients.
A local estimate for the maximum of two weights prevents the same
part of a fibre from being counted twice. We obtain consequences for
abstract subnormal subgroups of profinite groups, including groups acting
on rooted trees. For covers allowing overlap, we obtain an absolute upper bound on the least index by ordering the simple factors by their least permutation degrees and estimating high moments. Further applications concern connected locally compact groups and a packing bound of \(0.97\) for elementary and Steinberg groups.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 20D60, 20E34. Secondary 11B25, 20B15, 20E18.}
\section{Introduction}\label{sec:intro}
A finite family of left cosets \(g_iU_i\) in a group \(G\) is a
\emph{cover} if its union is \(G\), and a \emph{partition} if it is also
pairwise disjoint. Write \(d_i=[G:U_i]\). In a finite group a partition
gives \(\sum_i 1/d_i=1\). The identity \(1/2+1/3+1/6=1\) shows that the equation alone permits distinct indices. Yet two cosets of relatively prime indices always
intersect. How much more does disjointness force?

The \hs{} conjecture~\cite{HS}, also listed as
\Erd{} problem~274~\cite{Erdos}, asserts that a partition with at least
two parts always has \(d_i=d_j\) for some \(i\ne j\).
Call a group with this property an \emph{HS group}. All subgroups and
quotients in a partition are understood abstractly, even when the
ambient group has a topology.

Write \(\pi(n)\) for the prime divisors of \(n\), \(\pi(G)=\pi(|G|)\)
for a finite group, \(P(x)=\{p\le x:p\text{ prime}\}\), and \(P_j\)
for the first \(j\) primes. Put
\[
 D(P)=\prod_{p\in P}\frac p{p-1}, \qquad
 m(S)=\min_{U<S}[S:U]\quad(S\text{ finite simple}).
\]
Here \(<\) denotes proper inclusion. The minimum \(m(S)\) is the least
degree of a nontrivial permutation action of \(S\), and \(m(C_p)=p\).

\begin{mainthm}\label{th:A}
A finite group \(G\) is HS if \(D(\pi(G))\le 6.332\). In particular,
this holds if \(|G|\) has at most ten distinct prime divisors.
\end{mainthm}
Indeed \(p/(p-1)\) decreases with \(p\) and
\[
 D(P_{10})=\frac{2800733}{442368}=6.33122875\ldots .
\]
The product condition also admits arbitrarily many distinct primes
if they are sufficiently large.

\begin{mainthm}\label{th:B}
Let \(G\) be finite. Either one of the following hypotheses suffices
for \(G\) to be HS.
\begin{enumerate}
\item\label{it:order} Every nonabelian composition factor \(S\) of \(G\)
satisfies \(\pi(S)\subseteq P_5=\{2,3,5,7,11\}\).
\item\label{it:degree} Every nonabelian composition factor \(S\) of \(G\)
satisfies \(m(S)\le13\), or equivalently embeds in \(\Sym(13)\).
\end{enumerate}
The multiplicities of all factors and the primes occurring as orders of
cyclic factors are unrestricted.
\end{mainthm}

The two tests are independent. For example, \(A_{13}\) passes the
degree test but has order divisible by \(13\). The group
\(\PSp_4(3)\) passes the order test but has least degree \(27\).
Write \(\BB\) and \(\MM\) for the two classes in
Theorem~\ref{th:B}, in that order.

\begin{mainthm}\label{th:C}
Fix \(\mathfrak F\in\{\BB,\MM\}\).
Suppose all continuous finite quotients of a profinite group \(P\) belong to
\(\mathfrak F\). Each abstract subnormal subgroup of \(P\), each subgroup
of finite index in such a subgroup, and every quotient of any of these
groups is HS.
\end{mainthm}
In particular the conclusion applies to the root-preserving automorphism
group of any rooted tree with at most thirteen children per vertex.
There is no measurability assumption on the cosets.

\begin{cor}\label{cor:restriction}
In any counterexample to the \hs{} conjecture the quotient by the
intersection of the subgroup cores is finite, its order has at least
eleven distinct prime divisors and its prime product exceeds \(6.332\).
Among its nonabelian composition factors there must be one with order
divisible by a prime at least thirteen and one of least permutation
degree at least fourteen. These two conclusions do not require a common witness.
\end{cor}
This follows from Theorems~\ref{th:A} and~\ref{th:B} by the reduction
in Section~\ref{sec:basic}.

A different consequence of the same use of simple sections concerns
covers which need not be disjoint. Here and below logarithms are natural
unless a base is displayed. Let \(\tau(n)\) be the divisor function and
\(\px(n)\) the largest prime divisor of \(n>1\).

\begin{mainthm}\label{th:D}
Let \(s\ge1,\ a\ge0,\ 0<\epsilon\le1\). In a finite cover of an arbitrary
group by proper cosets, suppose that each finite index \(n\) occurs at most
\(s\px(n)^{1-\epsilon}\tau(n)^a\) times. Then the smallest index \(N\) is
bounded in terms of \(s,a,\epsilon\) alone. For fixed \(a,\epsilon\), as
\(s\to\infty\),
\[
 \log N\le(\epsilon^{-2}+o(1))\frac{(\log s)^2}{\log\log s}.
\]
If the cover is irredundant and the indices are distinct, then its
\(j\)-th smallest index satisfies, uniformly as \(j\to\infty\),
\[
       \log d_{(j)}\le\big((\log 2)^3+o(1)\big)
                       \frac{j^2}{(\log j)^2}.
\]
\end{mainthm}

Thus even in a cover with overlaps, distinct indices force a member of
absolutely bounded index. This does not exclude a partition containing
a small index. The proofs of Theorems~\ref{th:A} and~\ref{th:B}
use disjointness more strongly, in particular inside sections that
are shared by several projections.

\subsection{Earlier work and scope}
For the partition problem we build on the arithmetic approach of Sun
\cite{Sun}, the prime-factor criteria of Ginosar and Schnabel~\cite{GS}, the small-group and disjointness methods of Margolis and
Schnabel~\cite{MS}, and recent work of Garonzi and Margolis~\cite{GM}
on simple and symmetric groups. Menon~\cite{Menon} treats solvable groups.
Owens and Hart~\cite{OH} treat finite almost simple groups by a
normal-subgroup reduction. Uyar~\cite{Uyar} treats orders with at most
five prime divisors. In particular, the weighted comparison, marking of
cosets and use of actual coset positions below are indebted to
\cite[Sections 4 and 19, Lemmas 91 and 95--98]{Uyar}. We give the
versions we use. We make no claim of formal verification for the present
paper.

For covers, Hough~\cite{Hough} proved the minimum modulus theorem for the
integers. Balister, Bollob\'as, Morris, Sahasrabudhe and Tiba~\cite{BBMST}
developed the distortion method. Klein, Koukoulopoulos and
Lemieux~\cite{KKL} studied the \(j\)-th modulus, and Duan, Ge, Wang, Wang
and Xue~\cite{Duan} studied covers over finite nilpotent groups and
lattices. We replace the ordering of primes by an ordering of isomorphism
types of simple sections. Only the distinct isomorphism types enter the count of layers.

\subsection{Guide to the proof}
After the common reductions of Section~\ref{sec:basic},
Section~\ref{sec:covers} proves Theorem~\ref{th:D} without numerical searches and gives a relative form of the estimate. Sections~\ref{sec:comparison}--\ref{sec:conclusion}
prove Theorem~\ref{th:A}. We apply it to finish
Theorem~\ref{th:B}\ref{it:order} by reduction to ten primes.
For Theorem~\ref{th:B}\ref{it:degree} we use a truncated comparison
on \(A_{13}\). Sections~\ref{sec:pro}--\ref{sec:linear} treat profinite,
connected locally compact and linear groups. The appendices describe
the computation. Earlier drafts and code are archived in~\cite{archive}.

\subsection{Where disjointness enters the calculation}
Let \(H\ge N\) be the middle residuals of Section~\ref{sec:chain}.
Let \(g,f\) be the proportions of split fibres for \(H,N\), respectively.
We prove
\[
  f\ \ge\ \sum_{j=1}^4 b_jg_j,\qquad  g=\sum_{j=1}^4 g_j ,
\]
where the four classes distinguish how the unsplit \(N\)-fibres sit
inside an \(H\)-fibre. In the smallest-margin class an index-eight
coset occurs on \(H/N\). Disjointness from this coset constrains
\emph{every} projection of a term that splits an \(N\)-fibre. It
therefore also bounds the losses in the next comparison, even though
the projected terms may now intersect one another.

A section with simple quotient
\(\PSL_2(13)\) has local cost \(47/546\). Multiplying this by
the worst comparison factor \(12.3499\ldots\) gives a number larger
than one. To use this information we separate the terms whose
indices have no prime divisor above thirteen. A term supported on a single block forces all competing projections through that block.
Lemma~\ref{lem:joint} then bounds the maximum of their weights before integration.
When all six initial primes occur, the first class gives a lower coefficient above
\(0.00032019\) and an upper coefficient below \(0.00030491\).
By Table~\ref{tab:finish} all four gaps are strict. This forces \(g=0\) and leads to a quotient with prime factors at most five.

\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.0em}}
\makeatother
\renewcommand{\contentsname}{Contents}
\tableofcontents
\endgroup

\subsection*{Notation for the finite-group argument}
The primes in \(P_j\) are the first \(j\) primes, while \(P(x)\)
contains all primes at most \(x\). For instance \(P_5=P(11)\).
The row for a quotient below records the normal subgroup used to
form its fibres, the comparison parameter, the product weight,
and the purpose of the estimate.
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
Quotient&Parameter&Weight&Use\\\midrule
\(G/K\)&\(\theta\)&\(1\)&Bound the loss at \(A_7\)\\
\(G/H\)&\(\psi\)&\(w_i\)&Separate four classes of fibres\\
\(G/N\)&\(r\)&\(\omega_i\)&Control the contribution of \(N/L\)\\
\(G/L\)&\(r\)&\(\omega_i v_i a_i\)&Bound the mass at the last level\\\bottomrule
\end{tabular}
\end{center}
The corresponding proportions of split fibres are
\(\nu\ge g\ge f\ge e\). Within a block \(X\), the kernel \(V\)
and simple top \(S\) always refer to \eqref{eq:block}.
The two lists of losses are \(M_0\) and \(M_1\) in
Table~\ref{tab:weights}. They are expressed in subgroup orders and
indices, respectively. All probabilities refer either to normalized
counting measure on a specified finite group or to the independent
index tests of Section~\ref{sec:comparison}.

\para{A consequence of combining the two methods}
Corollary~\ref{cor:gap} combines the relative moment estimate with
Theorem~\ref{th:A}. It gives an absolute \(Y>30\) for which composition
factors of degree at most thirty can occur in any combination with
factors of degree above \(Y\), including cyclic factors of arbitrarily
large prime order. Here degree means \(m(S)\).
\clearpage

\section{Finite quotients and simple sections}\label{sec:basic}

\subsection{Reduction and indices}
In any finite cover the finite-index members alone cover. This is the
covering lemma of B.\,H. Neumann~\cite{Neumann}. To see it, first
suppose a group were covered by finitely many cosets of infinite-index
subgroups. Induct on the number of distinct subgroups used. For one of
them, \(H\), choose a left coset missing from the list of \(H\)-cosets.
Intersecting with it and translating to \(H\) shows by induction that
\(H\cap K\) has finite index in \(H\) for some other subgroup \(K\).
Each listed \(H\)-coset is then contained in finitely many \(K\)-cosets,
which reduces the number of subgroups. The case of one subgroup is
immediate. In the general case intersect the normal cores of all
finite-index subgroups. An uncovered coset of this finite-index normal
subgroup would itself be covered by finitely many cosets of
infinite-index subgroups, a contradiction.

An irredundant cover, in particular a partition, therefore descends to
the finite quotient by
\[
             \bigcap_i\core_G U_i,\qquad
             \core_G U=\bigcap_{g\in G} gUg^{-1}.
\]
All indices and incidences are preserved. For a general cover we may
first remove infinite-index terms. We use normalized counting measure
on a finite group and, for a Boolean combination of finite-index cosets
in an arbitrary group, its measure on a common finite quotient.

Suppose \(V\trianglelefteq G\). The image \(Y_i\) of \(g_iU_i\) in
\(G/V\) has index \(h_i=[G:VU_i]\), and above any point of \(Y_i\)
the coset cuts out a left coset of \(V\cap U_i\) in the translated
fibre. In particular
\begin{equation}\label{eq:factor}
             d_i=h_i t_i,\qquad t_i=[V:V\cap U_i].
\end{equation}
There is no coprimality assumption here. Along a subnormal series
\(1=G_0\trianglelefteq G_1\trianglelefteq\cdots\trianglelefteq G_s=G\)
the step subgroups of \(U\) are
\[
 U[j]=(U\cap G_j)G_{j-1}/G_{j-1}\ \le G_j/G_{j-1}.
\]
Their indices multiply to \([G:U]\). Computing them above a term of
the series after quotienting by that term gives the same subgroups,
by the modular law.

Call \(U,W\le G\) \emph{compatible} if \(UW=G\). This is equivalent
to intersection of every left coset of \(U\) with every left coset of
\(W\). Coprime indices suffice, since the index of the intersection
is a common multiple at most the product. If the step subgroups are
compatible at every step, then \(U,W\) are compatible. Choose a common
point of the projections at the top step, translate the fibre and
induct. It follows that two disjoint cosets
must have an incompatible step. In particular an index-one step on either
side cannot witness their disjointness.

\subsection{Residuals}
For a set of finite simple groups write \(\XX\) for the class of finite
groups with all composition factors in that set. Put
\[
      G^{\XX}=\bigcap_{V\trianglelefteq G,\ G/V\in\XX} V .
\]
The class is closed under normal subgroups, quotients, extensions
and finite subdirect products. For the last assertion project to one
factor and observe that the kernel, for two factors, is isomorphic to
a normal subgroup of the other. Thus \(G/G^{\XX}\in\XX\).
The residual \(G^{\XX}\) has no nontrivial quotient in \(\XX\).
Otherwise intersect all \(G\)-conjugates of the kernel of such a quotient
and use subdirect products and extensions to contradict minimality.
For \(V\trianglelefteq G\) contained in \(G^{\XX}\) this gives
\((G/V)^{\XX}=G^{\XX}/V\).

\begin{lem}\label{lem:blocks}
The residual admits a subnormal series whose nontrivial factors \(X\)
have no nontrivial quotient in \(\XX\) and fit into
\begin{equation}\label{eq:block}
                    1\longrightarrow V\longrightarrow X
                     \longrightarrow S\longrightarrow1,
              \qquad V\in\XX,\quad S\text{ simple},\quad S\notin\XX .
\end{equation}
\end{lem}
\begin{proof}
Write \(U=G^{\XX}\), assume \(U\ne1\), and let \(A\) be its largest
normal subgroup in \(\XX\), which exists by extension closure. Take a
minimal nontrivial normal subgroup \(S_1\times\cdots\times S_b\) of \(U/A\).
The factors are isomorphic simple groups outside \(\XX\). Denote by
\(M,M_i\) the inverse images in \(U\) of the product and the coordinate
groups. Each \(M_i^{\XX}\) maps onto \(S_i\), is normal in \(M\), and
has kernel in \(\XX\), since the kernel is normal in \(A\).
Include all \(U\)-conjugates of these residuals, which are again normal
in \(M\). This handles elementary abelian minimal normal subgroups even
when a chosen basis is not permuted. Multiply them in one at a time.
Each nontrivial section is a quotient of one of these residuals.
The image of its kernel still belongs to \(\XX\), and factoring out
that image must leave the original simple group, since the section
cannot itself be in \(\XX\).
The product \(Z\ne1\) is normal in \(U\). Apply induction to \(U/Z\),
which is its own \(\XX\)-residual, and lift the series.
\end{proof}

A subgroup of \(\Sym(b)\) with simple quotient \(S\) has \(m(S)\le b\).
Indeed, if a point stabilizer has proper image, its image has index
at most the orbit size. Otherwise delete the fixed point and induct on
the stabilizer acting faithfully on the remaining points.
Every nontrivial quotient of \(X\) in \eqref{eq:block} has simple
quotient \(S\). Thus every nontrivial permutation action has degree at
least \(m(S)\). If \(S\) is nonabelian then \(X\) is perfect. If \(S=C_p\)
then \(X\) is generated by its elements of \(p\)-power order, since
the quotient by these elements could not have simple quotient \(C_p\).

\subsection{A primitive action calculation}
Let \(B<X\) and \(t=[X:BV]\), \(u=[V:B\cap V]\).
If \(t>1\), it is a multiple of a maximal subgroup index of \(S\).
For \(t=1\) take a maximal subgroup containing \(B\) and let \(F\)
be the primitive permutation image, with point stabilizer \(D_0'\).
The image of \(V\) is transitive and contains a minimal normal subgroup
\(M\) of \(F\). Then \(F=MD_0'\) and \([M:M\cap D_0']\mid u\).

If \(M\) is abelian it is elementary abelian and regular, of order
\(\ell^a\), say. Its centralizer is itself, so \(F/M\le\GL_a(\ell)\).
For nonabelian \(S\), the quotient is nontrivial and perfect, whence
\begin{equation}\label{eq:affine}
            |S|\mid |\SL_a(\ell)|,\qquad a\ge2,\qquad \ell^a\mid u.
\end{equation}
For \(S=C_p\), in the cases used below \(p\nmid |V|\).
Then \(p\mid |F/M|\) and \(\ell^{\ord_p(\ell)}\mid u\).

If \(M=T^b\) with \(T\) nonabelian simple, suppose that \(T\) and
the composition factors of \(\Out(T)\) are allowed in \(\XX\).
When \(b=1\) the conjugation image is a nontrivial quotient in \(\XX\),
an impossibility. When \(b>1\), \(F\) permutes the factors transitively,
so \(b\ge m(S)\), and \(D_0'\) is also transitive on them. If \(M\cap D_0'\)
has proper projections of common index \(v\), then \(v^b\mid u\).
If all projections are full, it is a product of twisted diagonal
subgroups on disjoint sets of coordinates. Indeed, delete one
coordinate. The kernel in that coordinate is normal in \(T\). A full
kernel splits off the factor. A trivial kernel gives a surjection
from the earlier diagonal factors to \(T\), necessarily an isomorphism
on one factor and trivial on the others, since their images commute
and are normal. This proves the assertion by induction.
A singleton coordinate block would, by transitivity, imply
\(M\le D_0'\). Hence
\[
                    |T|^{\lceil b/2\rceil}\mid u.
\]
In either case \(u\) is divisible by \(\ell^{m(S)}\) for some
\(\ell\mid |T|\), using \(4\mid |T|\) in the diagonal case.
For \(S=C_p\) the corresponding multiplicative-order test already covers
these powers. The outer automorphism condition used here is checked
for the relevant small lists in Appendix~\ref{app:inputs}.

\section{Minimum index and the uncovered part of a cover}\label{sec:covers}

Here we prove Theorem~\ref{th:D}. The only group-specific estimate
needed in the moment argument is a uniform bound on the distinct
indices contributed by a layer. We explain why it remains uniform
even when copies of earlier simple factors occur inside that layer.

\subsection{Introducing one isomorphism type at a time}
List the distinct simple composition factor types of a finite group
\(G\) as \(S_1,\ldots,S_b\) with \(d_j'=m(S_j)\) nondecreasing.
Let \(R_j\) be the residual for the first \(j\) types, \(Q_j=G/R_j\),
and \(L_j=R_{j-1}/R_j\). In particular \(R_0=G\), \(R_b=1\).
If \(L_j\ne1\), each of its simple quotients is \(S_j\).
Indeed it is normal in \(Q_j\) and has no nontrivial quotient supported
on the earlier types. Every prime in \(\pi(Q_j)\) is at most \(d_j'\),
since a simple group embeds in its least-degree permutation group.

For a proper coset \(C=gU\) take the first \(j\) such that \(R_j\le U\)
and put \(\lambda(C)=d_j'\). This number is the maximum of \(m(S)\)
over the composition factors of \(G/\core_G U\), independently of ties.
In particular \(\px([G:U])\le\lambda(C)\le [G:U]\), by the point
stabilizer argument in Section~\ref{sec:basic}.

\begin{lem}\label{lem:layers}
For fixed \(a\ge0\), write \(\calI^*(Y)\) for the set of distinct
proper subgroup indices of \(Y\). Uniformly in the layer, for \(d=d_j'\to\infty\),
\[
      \sum_{u\in\calI^*(L_j)}\frac{\tau(u)^a}{u}
                 \le d^{-1+o(1)} .
\]
There are \(O(x\log(2x))\) isomorphism types of finite simple groups
of least degree at most \(x\).
\end{lem}

\begin{proof}
Put \(L=L_j,\ S=S_j\), and suppose \(d\ge16\). Take the primitive image
of \(L\) on the cosets of a maximal subgroup. All its nontrivial quotients
have simple quotient \(S\). Let \(T^c\) be a minimal normal subgroup of
the image. If \(T=S\), its transitivity and the index factorization
along the direct product show that the degree has a divisor which is
a maximal subgroup index of \(S\). If \(T=C_\ell\ne S\), the quotient by
the regular subgroup embeds in \(\GL_c(\ell)\), has a quotient \(S\) and
cannot act by scalars, since \(\ell-1<d\). Its action on projective points
therefore gives \((\ell^c-1)/(\ell-1)\ge d\).
If \(T\) is nonabelian and distinct from \(S\), the case \(c=1\) is
impossible. Indeed \(|\Out(T)|\le3\log_2 m(T)\le3\log_2 d<d\)
by~\cite[Theorem A(4)]{BEJ}, so the outer action is trivial, leaving
a quotient \(T\). For \(c>1\), transitivity on the factors gives \(c\ge d\).
The projection and diagonal arguments of Section~\ref{sec:basic} give a
divisor \(\ell^{\lceil d/2\rceil}\) for some prime \(\ell\le d\).

Consequently we may take as divisors \(v\) of proper indices of \(L\) the maximal subgroup indices of \(S\), the powers
\(\ell^{b_\ell}\) with \(b_\ell\) least such that
\((\ell^{b_\ell}-1)/(\ell-1)\ge d\), and the powers
\(\ell^{\lceil d/2\rceil}\), where \(\ell\le d\). Every proper index has at least one such divisor.
By submultiplicativity the asserted sum is at most
\[
 \left(\sum_v\frac{\tau(v)^a}{v}\right)
        \prod_{\ell\le d}\left(\sum_{k\ge0}\frac{(k+1)^a}{\ell^k}\right),
\]
where products over \(\ell\) hereafter are over primes.
The product is \((\log d)^{O_a(1)}\) by the prime harmonic sum.
The powers in the second list contribute at most
\(O_a((1+\log d)^a\log d/d)\), using
\(\ell^{b_\ell}\ge1+d(\ell-1)\) and \(b_\ell=O(\log d)\).
The third list is exponentially small.

For completeness, consider the first list. We may use
\(\tau(v)^a\ll_{a,\eta} v^\eta\) for arbitrary fixed \(\eta>0\).
There is one index for a cyclic simple group. For \(A_d\), the
intransitive and imprimitive maximal subgroups give \(O(d)\) indices,
all but the point index at least \(\binom d2\) for large \(d\).
Primitive proper subgroups have order at most \(4^d\) by
Praeger and Saxl~\cite{PS}. Even allowing every integer order up to
\(4^d\), their contribution is
\(O_{a,\eta}(4^d(2\cdot4^d/d!)^{1-\eta})\).
For classical simple groups of natural dimension \(n\) over the
parameter \(q\), we have \(n=O(\log d)\), \(q=O(d)\), and the number of maximal subgroup classes is
\(O(n^{5.2}+n\log\log(3q))\) by~\cite[Theorem 1.1]{Hasa}.
For exceptional groups of Lie type, \(|S|=d^{O(1)}\), so even all
divisors of the order give \(d^{o(1)}\) possible indices.
We use the degree and order bounds in~\cite[Tables 2 and 5]{GM}.
The sporadic list and small exceptions are finite. These estimates give
the first assertion on letting \(\eta\) tend to zero. The same ranges
for \(n,q\), with the finitely many classical and exceptional families,
give the count of types.
\end{proof}

\subsection{A measure that need not retain its full mass}
At the first level \(j\) of \(C_i\), let \(X_i\) be its projection in
\(Q_{j-1}\), of index \(h_i\), and let \(u_i\) be the index in \(L_j\).
Thus \(d_i=h_i u_i\), \(u_i>1\). For fixed \(h\) the multiplicity
assumption and Lemma~\ref{lem:layers} give
\begin{equation}\label{eq:row}
       \sum_{i:\,h_i=h}\frac1{u_i}
          \le s d^{1-\epsilon}\tau(h)^a
                    \sum_{u\in\calI^*(L_j)}\frac{\tau(u)^a}{u}
          \le s\tau(h)^a d^{-\epsilon+o(1)}
                \qquad(d=d_j').
\end{equation}
The sum is over the current level only. Fixing \(h,u\) fixes the
global index, even if the local index occurs many times.

Stop first at the last level with \(d_j'\le y\), using level zero if
necessary. Restrict uniform measure to the uncovered set at that
level. Its mass \(\nu_y\) is the proportion left uncovered on deleting
all cosets with \(\lambda(C)>y\). At a subsequent level \(j\) denote by
\(\alpha_j(x)\) the fraction of the fibre above \(x\in Q_{j-1}\) covered
by the new terms. If \(\alpha_j(x)>1/3\), discard the mass at \(x\).
Otherwise spread that mass uniformly over the remaining points of its
fibre. Denote the resulting subprobability measures by \(\mu_j\).
No previously removed coset receives mass. Since the family covers,
the final mass is zero.

Write \(\Omega(m)\) for the number of prime factors with multiplicity
and \(F(m)=(3/2)^{\Omega(m)}/m\). An index-\(m\) coset at any level has
mass at most \(F(m)\). Indeed if its relative index is \(u>1\), its
share of the mass at any supporting point is at most \(3/(2u)\).
For \(u=1\) it receives at most the original mass. Induct using
\eqref{eq:factor}. A nonempty intersection of projected cosets is a coset
of index divisible by all their indices. As \(F\) decreases under
divisibility, its mass is bounded by \(F\) of their least common multiple.

For any positive integer \(k\) the mass lost at a level is at most
\(3^k\int\alpha_j^k\,d\mu_{j-1}\). Expand
\(\alpha_j(x)\le\sum_i\one_{X_i}(x)/u_i\) to the \(k\)-th power.
Using \eqref{eq:row}, and extending the sums over \(h_i\) to all integers
with prime factors at most \(d\), we obtain
\begin{align}
  \int\alpha_j^k\,d\mu_{j-1}
 &\le (s d^{-\epsilon+o(1)})^k
 \sum_{h_1,\ldots,h_k}F(\lcm(h_1,\ldots,h_k))\prod_i\tau(h_i)^a \notag\\
 &\le (s d^{-\epsilon+o(1)})^k
 \prod_{\ell\le d}\left(1+\sum_{b\ge1}(b+1)^{B}(3/(2\ell))^b\right),
 \quad B=\lceil(a+1)k\rceil .\label{eq:moment}
\end{align}
At maximum valuation \(b\), at most \((b+1)^k\) vectors occur.
The logarithm of the product is
\[
  O\big(2^B[B\log(B+2)+\log\log(3d)]\big).
\]
For \(\ell>3\cdot 2^B\) use \(b+1\le2^b\). For the other primes
use \((b+1)^B\le B!\binom{b+B}{B}\) and
\(\sum_{b\ge0}\binom{b+B}{B}(3/4)^b=4^{B+1}\).
The constant is absolute.

Summing over dyadic intervals, each containing only
\(O(d\log(2d))\) types up to degree \(2d\), gives for fixed \(k\epsilon>1\)
\begin{equation}\label{eq:fixed}
                 \nu_y\le s^k y^{1-k\epsilon+o(1)}
\end{equation}
uniformly in \(s\). For fixed \(s,a,\epsilon\) we can instead take
\(k=\lfloor(1-\eta)\log\log d/((a+1)\log 2)\rfloor\) with \(0<\eta<1\).
The loss estimate is valid for this choice separately at every level.
The logarithm of the product in \eqref{eq:moment} is then
\(o(\log d\log\log d)\). Summing the resulting dyadic bounds and
letting \(\eta\downarrow0\) yields
\begin{equation}\label{eq:layer-tail}
       \nu_y\le \exp\big(-(c-o(1))\log y\log\log y\big),
                 \qquad c=\frac{\epsilon}{(a+1)\log2}.
\end{equation}

\subsection{From layers to indices}
For \(\beta=(1-\eta)\log\log y/\log y\), a Rankin bound gives, uniformly
for \(X\ge2\),
\begin{equation}\label{eq:smooth-tail}
 \sum_{\substack{n\ge X\\ \px(n)\le y}}\frac{\tau(n)^a}{n}
          \le \exp(-\beta\log X+o(\log y)).
\end{equation}
Factor out \(X^{-\beta}\) and sum the Euler product at \(1-\beta\).
Its logarithm is \(O_a(y^\beta\log\log(3y))=o(\log y)\), since
eventually \(\beta<1/2\).

Choose \(y\) so that \(\nu_y<1/2\). The remaining indices give
\[
     \tfrac12\le s y^{1-\epsilon}
                  \sum_{n\ge N,\ \px(n)\le y}\tau(n)^a/n .
\]
For fixed \(y\) the series converges, giving the uniform bound.
For growing \(s\) use \(y=s^{(1+\eta)/\epsilon}\) and a fixed integer
\(k>(1+\eta)/(\eta\epsilon)\) in \eqref{eq:fixed}. Then
\(\beta\log N\le \log s+(1-\epsilon)\log y+o(\log y)
\le (1+o(1))\log y\). This gives the first asymptotic in
Theorem~\ref{th:D} on letting \(\eta\downarrow0\).

Write \(E(X)\) for the proportion missed by the cosets of index at most
\(X\). Combining \eqref{eq:layer-tail} and \eqref{eq:smooth-tail} with
\(\log y=\sqrt{\log X/c}\) gives, for fixed parameters,
\begin{equation}\label{eq:tail}
 E(X)\le\nu_y+s y^{1-\epsilon}\exp(-\beta\log X+o(\log y))
 \le\exp\left[-\left(\frac{\sqrt c}{2}-o(1)\right)
                       \sqrt{\log X}\log\log X\right].
\end{equation}
For the last bound let \(\eta\downarrow0\). In a partition \(E(X)\)
is the sum of the reciprocals of the deleted indices.

A proper union of \(b\) cosets misses at least \(2^{-b}\) of a finite
group~\cite[Theorem 1]{Sambale}. Here is the short argument. Choose a
minimal collection of translates of the union with empty intersection,
and a point \(x_i\) in every translate except the \(i\)-th. For each
of the \(b\) subgroups, label its cosets by distinct real numbers.
Let \(a_{ih}\) label the coset containing \(x_i\) for subgroup \(h\)
and \(b_{jh}\) label the corresponding coset of translate \(j\).
The polynomials \(\prod_{h=1}^b(X_h-a_{ih})\) are linearly independent
by evaluation at the vectors \(b_j\). There are at most \(2^b\) of them.
The complements of these translates cover the group, proving the bound.
For an irredundant cover this implies
\(E(d_{(j)}-1)\ge2^{-(j-1)}\). Substitution in \eqref{eq:tail} gives
\(\log d_{(j)}\le((\log2)^2/c+o(1))j^2/(\log j)^2\), since substituting
\(A j^2/(\log j)^2\) for \(\log X\) gives an exponent
\(-(\sqrt{cA}-o(1))j\). Taking \(s=\epsilon=1,\ a=0\) proves the
remaining assertion of Theorem~\ref{th:D}.

\subsection{A relative estimate and a gap in the degrees}\label{sec:gap}
In a partition, the set left uncovered at an intermediate stage may
be extremely small. To rule out filling it at later stages we need a
bound proportional to its size.

For a finite set of primes \(P_0\), put
\[
       K(P_0)=\prod_{p\in P_0}
                   \frac{1+p^{-1/2}}{1-p^{-1/2}} .
\]
For a finite set \(\mc H\) of distinct \(P_0\)-smooth integers,
\begin{equation}\label{eq:schur}
 \sum_{h,k\in\mc H}\frac1{\lcm(h,k)}
             \le K(P_0)\sum_{h\in\mc H}\frac1h .
\end{equation}
Indeed the summand is \((hk)^{-1/2}\) times
\(\prod_{p\in P_0}p^{-|v_p(h)-v_p(k)|/2}\). Use
\((hk)^{-1/2}\le (1/h+1/k)/2\). In a fixed row the valuation
difference vectors are distinct. Extending their range to all integral
vectors gives the product \(K(P_0)\). If one coset of each of these
indices is contained in a set of proportion \(u\), Cauchy--Schwarz
on their sum of indicators and \eqref{eq:schur} give
\begin{equation}\label{eq:rel}
                 \sum_{h\in\mc H}1/h\le K(P_0)u ,
\end{equation}
since an intersection has measure at most the reciprocal of the lcm.
Compare the antichain estimate in~\cite[Section 0.3]{Uyar}.

\begin{prop}\label{prop:gap}
For each fixed \(P_0\) there is \(y_0(P_0)\) with the following
property. Suppose \(\pi(Q_{j_0})\subseteq P_0\) in the series of
Section~\ref{sec:covers}, and \(d_j'>y_0(P_0)\) whenever \(j>j_0\).
Every partition with distinct indices descends to \(Q_{j_0}\).
\end{prop}
\begin{proof}
Start the mass construction at \(Q_{j_0}\), restricting uniform measure
to the set \(U\) left uncovered there, of proportion \(u\).
Every later coset projects into \(U\) by disjointness. Let
\(\mc H\) be the distinct indices of these projections. At a subsequent
level \(j\), factor the index \(h_i\) of \(X_i\) as \(b_ic_i\),
where \(b_i\in\mc H\) is its projected index in \(Q_{j_0}\)
and \(c_i\) is its index in the kernel of \(Q_{j-1}\to Q_{j_0}\).
For a nonempty intersection, its projection lies in the intersection
of the two projected cosets, and its relative index is divisible by
both relative indices. The induction proving the mass bound above
therefore yields
\[
  \mu_{j-1}(X_i\cap X_k)
       \le\frac{F(\lcm(c_i,c_k))}{\lcm(b_i,b_k)}.
\]
For each fixed \(b_i,c_i\), \eqref{eq:row} bounds the sum of inverse
relative indices \(1/u_i\) by \(d^{-1+o(1)}\).
Expand the second moment. The \(c_i\)-sum is bounded by the Euler
product in \eqref{eq:moment} with \(k=2,\ a=0\).
The \(b_i\)-sum is at most \(K(P_0)^2 u\) by
\eqref{eq:schur}--\eqref{eq:rel}. Thus the mass lost at this level
is at most \(K(P_0)^2 u\,d^{-2+o(1)}\). Summing over levels of degree
above \(y_0\) gives \(K(P_0)^2u\,y_0^{-1+o(1)}\). Choose \(y_0\)
so this is less than \(u\) whenever \(u>0\).
A partition leaves no final mass, so \(u=0\).
\end{proof}

\begin{cor}\label{cor:gap}
There exists an absolute \(Y>30\) such that a finite group is HS if
every simple composition factor \(S\), including every cyclic factor,
satisfies \(m(S)\le30\) or \(m(S)>Y\).
\end{cor}
\begin{proof}
Take \(Y>\max\{30,y_0(P(30))\}\) and cut the series after all types
of degree at most thirty. The quotient has prime support contained
in \(P(30)\), a set of ten primes. Proposition~\ref{prop:gap} and
Theorem~\ref{th:A} give the result. The argument provides no practical
numerical value for \(Y\).
\end{proof}

There is also a restriction on the indices themselves. In the common
core quotient of a hypothetical counterexample let
\(d=\max_S m(S)\), \(P_0=\pi(\lcm_i d_i)\), and \(r_0=|P_0|\).
The final layer \(L_b\) is nontrivial because \(S_b\) occurs in the
quotient. At least one partition term first occurs there, since the
common core is trivial. Let \(u>0\) be the proportion of their projected
union in \(Q_{b-1}\). They fill the entire preimage of that union.
For each distinct projection index \(h\), the local indices are distinct.
Lemma~\ref{lem:layers} and \eqref{eq:rel} give
\(u\le d^{-1+o(1)}K(P_0)u\).
The prime number theorem, applied to the first \(r_0\) primes \(p_i\),
gives \(\log K(P_0)\le2\sum_{i\le r_0}p_i^{-1/2}+O(1)
=(4+o(1))\sqrt{r_0/\log r_0}\) as \(r_0\to\infty\).
It follows first that \(r_0\to\infty\) with \(d\), then that
\(r_0\ge(1/16-o(1))(\log d)^2\log r_0\), and hence
\[
             r_0\ge(1/8-o(1))(\log d)^2\log\log d .
\]

\subsection{A larger multiplicity allowance}
For fixed \(b'>\log2\) and \(s\ge1\), a uniform minimum-index bound
also holds with multiplicity at most
\[
 s\,t\exp(-b'\log t/\log\log t),\qquad t=\px(n)\ge3,
\]
and at most \(s\) when \(t=2\).
Indeed, at \(a=0\) Lemma~\ref{lem:layers} gives the sharper
\(O(d^{-1}(\log d)^C)\). For the exceptional Lie types use the
\(O(1+\log\log q)\) bound for distinct maximal subgroup orders
in~\cite[Table 5 and accompanying discussion]{GM}. The other bounds
in that proof are already polynomial in \(\log d\) after removal of
\(d^{-1}\). The new multiplicity function is eventually increasing.
Use it in \eqref{eq:row} and take
\(k=\lfloor(1-\eta)\log\log d/\log2\rfloor\)
with \((1-\eta)b'>\log2\). The logarithm of the Euler product is
\(o(\log d)\). Hence the loss is at most
\(d^{-(1-\eta)b'/\log2+o(1)}\), summable over the layers by the
type count. The fixed-\(y\) argument in Section~\ref{sec:covers}
concludes the proof.

\section{Weighted union comparisons}\label{sec:comparison}

We now turn to partitions. All probability spaces used for index tests are
independent of any uniform point chosen in a group. A maximum over the
empty set is zero.

\subsection{An arithmetic test}
Let \(P\) be a finite prime set containing \(2\). Call a positive integer
\(P\)-smooth if all its prime divisors belong to \(P\). Given
\(\xi_2=2,\ 1\le\xi_p<p\) for odd \(p\), put
\[
 h_\xi(n)=\prod_{p\in P}\xi_p^{v_p(n)},\qquad
 W_\xi(P)=2\prod_{\substack{p\in P\\p>2}}\frac{p}{p-\xi_p}.
\]
Use independent variables \(X,V_p\) with
\(\prb(X\ge t)=1/t\) for \(t\ge1\) and
\(\prb(V_p\ge j)=(\xi_p/p)^j\) for \(p>2,\ j\in\ZZ_{\ge0}\).
The test \emph{hits} \(n\) if \(X\ge h_\xi(n)\) and
\(V_p\ge v_p(n)\) at every odd prime. Its probability is \(1/n\).
Let \(\delta_\xi(T)\) denote the probability of hitting some member of
\(T\). Extra unused primes make no difference. If all odd parameters are
one this gives ordinary divisibility density, written \(\delta(T)\), since
\(\lfloor\log_2 X\rfloor\) supplies the two-adic coordinate.

Here are three facts about the test. The first is where distinctness of
the \emph{global} indices enters.
\begin{lem}\label{lem:test}
For finitely many distinct \(P\)-smooth numbers \(n_i\) and nonnegative
\(c_i\), some positive,
\begin{equation}\label{eq:atoms}
   \sum_i c_i/n_i < W_\xi(P)\,\ee\max_{i:\,n_i\ {\rm hit}} c_i .
\end{equation}
For general \(n_i=\prod_j n_{ij}\), the expected maximum can only
increase if the \(j\)-th factors are tested with independent copies of
the variables and all tests for a given \(i\) must succeed.
Decreasing an odd parameter cannot decrease the expected maximum.
\end{lem}
\begin{proof}
Assign to \(n\) the cell \(h_\xi(n)\le X<2h_\xi(n)\),
\(V_p=v_p(n)\) at every odd prime. Its probability is
\(1/(nW_\xi(P))\). These cells are disjoint. A positive-weight term is
also hit with positive probability above all the cells.

For splitting, merge one coordinate at a time. Conditional on all other
coordinates, each surviving event retains its probability, and the merged
events are nested. This minimizes the union probability. Apply the
argument at each weight level and integrate. Factorizations may vary
with \(i\), padding with ones when needed.
To increase an odd parameter from \(a\) to \(b\), first replace its
threshold of exponent \(j\) by the conjunction of an exponent test
with parameter \(b\) and a fresh continuous test of threshold
\((b/a)^j\). The events remain nested in \(j\) and have the original
probabilities. Merging the fresh continuous coordinate into \(X\)
proves the last assertion.
\end{proof}

\subsection{From tests to coset unions}
A finite group \(Q\) satisfies the \(\xi\)-comparison with weights
\(0\le w(U)\le1,\ w(Q)=1\) if every coset family in \(Q\) satisfies
\begin{equation}\label{eq:compare}
 \frac{|\bigcup_i x_iU_i|}{|Q|}
          \ge \ee\max_{i:\,[Q:U_i]\ {\rm hit}}w(U_i).
\end{equation}
We call the comparison exact when all weights are one. Prime-order
groups have exact comparison. Comparison passes to a subgroup with
the restricted weights, since multiplying all indices by the same
integer \(b\) scales the test by \(1/b\), as follows by conditioning
on a hit of \(b\). For nonnegative \(c_i\), integrating
\eqref{eq:compare} on subfamilies \(\{i:c_i>t\}\) gives
\begin{equation}\label{eq:levels}
 \ee_{x\in Q}\max_{i:\,x\in x_iU_i}c_i
     \ge \ee\max_{i:\,[Q:U_i]\ {\rm hit}}c_iw(U_i).
\end{equation}
For a fixed test outcome, the integral on the right before taking
expectation dominates the contribution of each particular successful
term.

If \(V\trianglelefteq G\) and \(V,G/V\) have comparisons with the
same parameters, then \(G\) has comparison with the product weights
from \eqref{eq:factor}. Apply comparison in each fibre, interchange
expectations, use \eqref{eq:levels} on the projections whose relative
indices were hit, and merge the two tests by Lemma~\ref{lem:test}.
Thus along a subnormal series one may multiply the weights of the
step subgroups.

\begin{lem}[Projection inequality]\label{lem:fibre}
Suppose the \(d_i\) are distinct, \(I\) is any subfamily and \(G/V\)
has the \(\xi\)-comparison with projection weights \(w_i\). In the
notation of \eqref{eq:factor},
\begin{equation}\label{eq:fibre}
 \sum_{i\in I}\frac{w_ic_i}{d_i}
 \le W_\xi(P)\,\ee_{x\in G/V}
      \ee\max_{\substack{i\in I,\ x\in Y_i\\ t_i\ {\rm hit}}} c_i .
\end{equation}
The inequality is strict when the left side is positive. It suffices
that \(P\) contain the primes of the selected indices, together with
\(2\).
\end{lem}
\begin{proof}
Apply \eqref{eq:atoms} with coefficients \(w_ic_i\), split off the
relative indices and apply \eqref{eq:levels} conditional on their hits.
The zero case is immediate.
\end{proof}

We use the following three sets of parameters. All unlisted odd
parameters equal one. In the last column all displayed primes are
assumed present.
\begin{center}
\begin{tabular}{@{}lccccc@{}}\toprule
 &\(\xi_3\)&\(\xi_5\)&\(\xi_7\)&\(\xi_{11}\)&\(W_\xi(P)/D(P)\)\\\midrule
\(\theta\)&1&2&1&1&\(4/3\)\\
\(\psi\)&1&2&2&1&\(8/5\)\\
\(r\)&\(13/8\)&\(11/8\)&2&\(9/8\)&\(R_*=\prod_{p=3,5,7,11}(p-1)/(p-r_p)\)\\\bottomrule
\end{tabular}
\end{center}
In particular a hit of \(5\) implies a hit of \(2\) under \(\theta\), and a hit of \(7\) also does so under \(\psi\).

\subsection{A bound independent of the length of the series}
A step with weight \(1-d\) is said to have loss \(d\).
For a finite list \(M\) of pairs \((t,d)\) of step index and positive
loss, retain only the largest loss at any repeated index. Define
\[
  \Delta_\xi(M)=\delta_\xi(\{t:(t,d)\in M\}),\quad
  \Gamma_\xi(M)=\ee\max_{(t,d)\in M:\,t\ {\rm hit}}d,\quad
  L_\xi(M)=\frac{\Gamma_\xi(M)}{1-\Delta_\xi(M)} .
\]
All our lists have \(\Delta_\xi(M)<1\).
\begin{lem}\label{lem:loss}
For any family of products of step indices, let \(v_i\) be the corresponding
product weights, with all positive losses in \(M\). On testing the products,
\(\ee\max_{i:\,{\rm hit}}(1-v_i)\le L_\xi(M)\).
\end{lem}
\begin{proof}
Bound a product loss by the sum of its step losses. Order the
positive losses of each term. In bounding the maximum contribution of
the \(j\)-th loss, split the first \(j\) relevant steps into independent
tests and discard the remaining requirements. The first \(j-1\) tests
must each hit some index of \(M\), and the last contributes an expected
maximum at most \(\Gamma_\xi(M)\). Sum the geometric series.
\end{proof}
We compute \(\Gamma_\xi\) by integrating the hit probability of the
indices with loss at least \(t\) over \(0<t\le1\). This is a finite
sum of rational numbers.

\section{The residual chain and comparison data}\label{sec:chain}
Fix a hypothetical partition with distinct indices and at least two
parts. For a normal subgroup \(V\), call term \(i\) \emph{active at \(V\)}
if \(V\not\le U_i\). A fibre of \(G\to G/V\) is active if more than one
term meets it. The union of the active terms is exactly the union of
the active fibres. A term inactive at \(V\) fills every fibre it meets.
All proportions of classes of fibres are measured against the whole
group unless specified otherwise.

Put \(R=\PSL_2(7)\cong\GL_3(2)\). We use the following factor classes
and their residuals.
\begin{center}\small
\begin{tabular}{@{}lclc@{}}\toprule
Class&Cyclic primes&Nonabelian types&Residual\\\midrule
\(\CC_0\)&\(P_3\)&\(A_5,A_6\)&\(K\)\\
\(\CC_1\)&\(P_4\)&previous row and \(R\)&\(J\)\\
\(\CC_2\)&\(P_4\)&previous row and \(A_7\)&\(H\)\\
\(\DD\)&\(P_5\)&as displayed below&\(N\)\\
\(\EE\)&\(P_6\)&the types in \(\DD\) and six more&\(L\)\\\bottomrule
\end{tabular}
\end{center}
The nonabelian lists for the last two classes are
\begin{align*}
 \DD:\ & A_5,\ldots,A_{12},\ R,\ \PSL_2(8),\ \PSL_2(11),
              \ M_{11},M_{12},\ \PSp_4(3),\\
 \EE\setminus\DD:\ & A_{13},A_{14},A_{15},A_{16},\ \PSL_2(13),\ \PSL_3(3).
\end{align*}
Here the second line lists the additional simple types only.
Thus \(K\ge J\ge H\ge N\ge L\). Write
\(\nu,g,f,e\) for the respective proportions active at \(K,H,N,L\),
so \(0\le e\le f\le g\le\nu\).
The four sections \(K/H,H/N,N/L,L\) are residuals in \(G/H,G/N,G/L,G\)
for \(\CC_0,\CC_2,\DD,\EE\), respectively. Their proper subgroup indices
are at least \(7,8,13,17\), respectively, by Lemma~\ref{lem:blocks}
and the small-degree list in Appendix~\ref{app:inputs}.
Also \(K/H\) is generated by its \(7\)-elements, since every quotient
of order prime to \(7\) belongs to \(\CC_0\).

Fix a composition series through the named residuals. In \(H/N\)
and \(N/L\) refine the series from Lemma~\ref{lem:blocks}.
We call a section \(X\) as in \eqref{eq:block} a \emph{block} of the
series. Within it take a chief series of \(X\) through \(V\) and refine
the direct products of simple groups. A \emph{step} is one simple
factor of this refinement. The last step of the block is \(S\).

\begin{prop}[Finite comparison data]\label{prop:weights}
The following comparisons hold on the fixed series.
\begin{enumerate}
\item \(G/K\) has exact \(\theta\)-comparison.
\item \(G/H\) has \(\psi\)-comparison. Only subgroups of order \(7\)
at \(A_7\)-steps receive weight \(4/5\). All other weights are one.
\item \(G/N\) has \(r\)-comparison with the losses in the first panel
of Table~\ref{tab:weights}.
\item \(G/L\) has \(r\)-comparison with both panels of that table.
\end{enumerate}
\end{prop}

\begin{table}[htbp]
\centering\small
\caption{Step losses. In the upper panel \(s\) is the subgroup order.
Use the first applicable column. In the lower panel \(t\) is the subgroup
index. Take the largest applicable loss, including loss one for
\(t>50000\) in the four alternating rows. Unlisted losses are zero.}
\label{tab:weights}
\begin{tabular}{@{}lccc@{}}\toprule
Simple group & \multicolumn{3}{c}{List \(M_0\), by order \(s\)}\\\midrule
\(A_9\)&\(s\le15,\ 3/40\)&\(s\le168,\ 1/25\)&\(s\le192,\ 1/50\)\\
\(A_{10}\)&\(s\le100,\ 1/10\)&\(s\le600,\ 1/20\)&\(s\le1200,\ 1/100\)\\
\(A_{11}\)&\(s\le100,\ 1\)&\(s\le5000,\ 1/10\)&\(s\le12000,\ 1/20\)\\
\(A_{12}\)&\(s\le2000,\ 1\)&\(s\le12000,\ 1/10\)&\(s\le50000,\ 1/20\)\\
\(\PSL_2(11)\)&\(s=11,\ 7/79\)&&\\
\(M_{11}\)&\(s=11,\ 10/79\)&&\\
\(M_{12}\)&\(s=11,\ 15/79\)&&\\\midrule
 &\multicolumn{3}{c}{List \(M_1\), by index \(t\)}\\\midrule
\(A_{13}\)&\(t\ge156,\ .02\)&\(t\ge10296,\ .04\)&\\
\(A_{14}\)&\(t\ge1092,\ .07\)&\(t\ge17160,\ .10\)&\\
\(A_{15}\)&\(t\ge455,\ .17\)&&\\
\(A_{16}\)&\(t\ge1680,\ .15\)&&\\
\(\PSL_2(13)\)&\(t=42,\ .06\)&\(t=84,\ .12\)&\\
\(\PSL_3(3)\)&\(t\in\{144,432\},\ .04\)&&\\\bottomrule
\end{tabular}
\end{table}

The proof of the proposition, including the search over actual cosets in
five groups, is in Appendices~\ref{app:algorithm}--\ref{app:geometry}.
In a list specified by order, use step index \(t=|S|/s\) when taking
\(\Delta,\Gamma,L\). Throughout the paper terminating decimals used as
bounds are rational numbers. Exact arithmetic gives
\begin{equation}\label{eq:prices}
 \begin{aligned}
 L_\psi(M_0)&<0.001721,& L_\theta(M_0)&<0.001755,\\
 \Gamma_r(M_1)&<0.003044,&
 L_r(M_1)&=4422708179/1398098772000<0.003164 .
 \end{aligned}
\end{equation}
On restricting \(M_0\) to \(A_9,A_{10}\), the two bounds become
\(0.000200,0.000230\). The \(r\)-probability of hitting a step with
loss greater than \(0.176\) in \(M_1\) is less than \(0.0004\).

Use \(w_i=(4/5)^{j_i}\) for the second comparison, where the \(j_i\)
steps are all in \(J/H\), each of index \(360\).
Let \(\omega_i\) be the third comparison weight, coming only from
\(H/N\). In \(N/L\) let \(v_i,a_i\) be the separate products for
lists \(M_0,M_1\). The fourth comparison weight is
\(\omega_i v_i a_i\). Inside a block of \(N/L\) the losses of
\(M_0\) can occur only inside \(V\), and those of \(M_1\) can occur only
at the final step.

\section{Disjoint families on the last two sections}\label{sec:pairs}

The following device turns bounds on a single block into bounds
independent of the number of blocks. Split the test over the blocks of a
subnormal series. At each block a state permits the subgroups whose
indices it hits. It always permits the whole block. Call a state active
if it permits a proper subgroup. We may enlarge this active set. We may
also use more permissive tests obtained by splitting a block into its
quotient and kernel and decreasing parameters on either test, as in
Lemma~\ref{lem:test}.

Partition the active mass into single portions and pairs of portions
of equal mass. Subdivision is permitted. Require that any subgroup
allowed on one side of a pair be compatible with every subgroup allowed
on its other side. Count each pair only once, and each single portion
once. Call the resulting sum the cost of the block. Formally one may
refine the states by the sets of permitted subgroups. There are only
finitely many such sets, so a coupling between the two sides gives an
ordinary finite splitting after passing to these sets.

\begin{lem}[Pairing over a series]\label{lem:tensor}
If the cost at every block is at most \(\rho\le 1/3\), the hit
probability of the indices of any disjoint family of proper cosets is
at most \(\rho\).
\end{lem}
\begin{proof}
Take \(0<\rho\le 1/3\), the zero case being immediate. In each block
choose a pair or a single portion of mass \(a\) with probability
\(a/\rho\), and choose nothing with the remaining probability.
Conditional on a choice, assign probability \(\rho\) to each selected
label and the rest to a null label permitting only the whole block.
This restores the marginal law. Make the choices independently.

Fix the choices. For the conditional law \(\nu\) on a block use the
transition matrix
\[
               P=\frac{\one\nu^{\mathsf T}-\rho I}{1-\rho}.
\]
It is nonnegative because the null label has probability at least
\(1-2\rho\ge\rho\). It is self-adjoint on \(L^2(\nu)\), with eigenvalue
one on constants and \(-\rho/(1-\rho)\) on their orthogonal complement.
Its non-null labels have no loops. Any positive transition thus gives
compatible subgroups at this block. The tensor product \(T\) of the
matrices has least eigenvalue at least \(-\rho/(1-\rho)\).

Let \(A\) be the event that some term is allowed at every block.
There is no positive transition between two points in \(A\). Such a
transition would imply intersection of the two corresponding cosets
by stepwise compatibility. The same term cannot occur on both sides
either, since it is proper somewhere. Writing \(z=\prb(A)\) conditional
on the choices, we have
\[
  0=\langle\one_A,T\one_A\rangle
       \ge z^2-\frac{\rho}{1-\rho}z(1-z).
\]
Hence \(z\le\rho\). Average and use Lemma~\ref{lem:test}.
\end{proof}

\subsection{Pairing a surjective projection with a proper one}
In \eqref{eq:block} split the index into projection and kernel parts.
Use the indicated parameter on the projection and ordinary divisibility
on the kernel. Suppose the event covering proper projection indices has
probability \(A\). For proper subgroups projecting onto \(S\), let
\(D\) denote a necessary kernel event. Write \(b\) for an upper bound on
the sum of the reciprocals of its single-prime-power tests and \(e_0\)
for a union bound on the remaining tests. Suppose the product of
\(p/(p-1)\) over primes in any one remaining test is at most \(D_0\ge2\).

Couple two kernel states \(w,w'\) with disjoint prime supports.
For each \(p\) take one independent uniform variable on \([0,1]\).
The left valuation is positive on the first interval of length \(1/p\)
and the right on the last such interval. Sample the positive exponents
according to their conditional laws. Given \(w'\), any required positive
power on the left has its probability increased by a factor at most
\(p/(p-1)\). Thus
\[
   \prb(D)\le b+e_0,\qquad
   \prb(D\mid w')\le\lambda=2b+D_0e_0 .
\]
Take the part of this coupling on which \(w\in D\). Place it on the
projection miss on the left and the projection hit on the right,
sampling projections from the respective conditional laws. Multiply
its mass by \(1-A\), and retain only a proportion
\(\min(1,A/((1-A)\lambda))\) if the denominator is positive.
The right demand does not exceed its available marginal. The left
projection is full for every permitted subgroup, and the kernel indices
are coprime. Hence these are compatible pairs. Counting the remaining
active mass singly and using \(b+e_0\le\lambda/2\) gives cost at most
\begin{equation}\label{eq:cost}
              \max\left(A,\frac{A+(1-A)\lambda}{2}\right).
\end{equation}
For a cyclic top \(C_p\) with \(p\nmid|V|\), we may take \(A=1/p\),
\(b=\sum_{\ell\mid |V|}\ell^{-\ord_p(\ell)}\) over primes and \(e_0=0\).

\subsection{The numerical bounds}
In the remainder of this section assume \(D(\pi(G))\le\dpv=6.332\)
and \(2\in\pi(G)\). Define
\[
                  \rho=\frac{47}{546},\qquad \rho'=0.0667 .
\]
\begin{prop}\label{prop:deep}
For disjoint families of proper cosets the \(r\)-hit probability of the
indices is at most \(\rho\) in \(N/L\), at most \(\rho'\) in \(L\),
and at most \(\rho\) in \(N\). Every proper index in \(N/L\) is
divisible by an element of
\begin{equation}\label{eq:U}
 \calU=\{13,14,15,16,27,625,2695,2750,4851,6125,9625,7^6,11^6\}.
\end{equation}
\end{prop}

\begin{proof}
Use Lemma~\ref{lem:blocks} on \(N/L\) and \(L\) and concatenate
their series for \(N\). The kernel prime sets are contained in
\(P_5\) and \(P_6\), respectively. For the cyclic tops \(C_p\)
we have \(p=13\) in the first section and \(p\ge17\) in the second.
For \(p<47\), \eqref{eq:cost} gives at most \(1/13\) for the first
and \(1/17\) for the second. For larger \(p\) the unpaired bound
is already sufficient, since
\[
  p\mid\frac{\ell^{\ord_p(\ell)}-1}{\ell-1}
   \quad(\ell<p),\qquad
  A+b\le\frac{1+\sum_{\ell\in P_6}1/(\ell-1)}{47}
          =\frac{3.1}{47}<\rho'.
\]

For a nonabelian top \(S\) put \(m=m(S)\). Take
\(e_0=6/2^m,\ D_0=7\) in \eqref{eq:cost}, by the power
divisibility in Section~\ref{sec:basic}. For each kernel prime \(\ell\)
take the least \(a\ge2\) for which
\[
           |S|\mid\ell^{a(a-1)/2}\prod_{i=2}^a(\ell^i-1).
\]
If none occurs through \(19\), use \(20\) as a lower bound. Sum
\(\ell^{-a}\) to obtain \(b\). For \(\PSL_3(4)\) replace the candidate
\(16\) by \(32\), since \(\GL_4(2)\cong A_8\) cannot have a subgroup
with simple quotient of least degree greater than eight. The same
refinement applies to \(\PSL_2(8)\) later.

For \(m\le110\) we take the primitive degrees below \(2500\) in
Appendix~\ref{app:inputs}, add all divisors of \(|S|\) at least
\(2500\), and discard divisibility redundancies. Call this operation
the \emph{projection list}. Every proper projection index is a multiple
of a list entry. Use \(A=\delta_r(\text{projection list})\), with
the separate treatment of alternating groups in \(L\) below.

\begin{table}[htbp]
\centering\small
\caption{The six nonabelian tops of \(N/L\). The middle bound allows all
proper subgroups, without disjointness.}\label{tab:deep}
\begin{tabular}{@{}lrrr@{}}\toprule
Top&\(A\)&\(A+b+e_0\)&Cost after pairing\\\midrule
\(\PSL_3(3)\)&\(1/12\)&0.121411&\(1/12\)\\
\(\PSL_2(13)\)&\(47/546\)&0.088127&\(47/546\)\\
\(A_{13}\)&0.081973&0.083105&0.081973\\
\(A_{14}\)&0.081317&0.081929&0.081317\\
\(A_{15}\)&0.073411&0.073841&0.073411\\
\(A_{16}\)&0.065345&0.065682&0.065345\\\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:deep} gives the bounds in \(N/L\).
The cyclic top \(C_{13}\) also has unpaired bound less than \(0.122\).
For \(\PSL_2(13)\) the projection list is \(14,78,91\).
Hitting \(14\) or \(91\) has probability \(1/13\).
Hitting both \(14\) and \(78\) implies a hit of \(91\), and the fraction
of hits of \(78\) also hitting \(91\) is \(2/7\). This gives
\(1/13+(1-2/7)/78=47/546\).
Every projection entry, affine power or remaining power \(\ell^m\)
in the six rows is divisible by a member of \eqref{eq:U}.
The same is true for \(13\) and the multiplicative-order powers in the
cyclic row. This proves the divisibility assertion.

For \(L\) there are 50 nonalternating rows with \(17\le m\le110\)
after excluding \(\PSp_4(3)\), already in \(\DD\).
Some of the larger costs are shown here.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Top&\(A\)&\(b\)&Cost bound\\\midrule
\(\PSL_2(16)\)&0.066667&0.003942&\(1/15\)\\
\(\PSL_2(17)\)&0.066688&0.003942&\(653/9792\)\\
\(\PSL_2(19)\)&0.067325&0.000490&0.066487\\
\(\PSL_3(4)\)&0.061756&0.033206&0.062043\\
\(\Sp_6(2)\)&0.066142&0.017513&0.066142\\\bottomrule
\end{tabular}
\end{center}
Only the \(\PSL_2(19)\) row needs a different pairing.
Its list is \(20,57,190\). The cells in the proof of
Lemma~\ref{lem:test} for \(20\) and \(57\) each have mass at least
\(1/(57\cdot12.350)>1/750\), since \(W_r(\pi(G))\le R_*\dpv<12.350\).
Within the first cell the only possible proper projection index is \(20\), and within the second it is \(57\). The odd valuations exclude the other
entries and the cell excludes every strict multiple of its own index.
Pair mass \(1/750\) between them with disjoint kernel supports.
The projection indices are coprime. Counting all remaining events
without further pairing gives \(A-1/750+b+e_0<0.066487\).

For \(A_n\) in \(L\), \(17\le n\le30\), since \(D(P_{11})>6.332\).
Intransitive and imprimitive subgroups have indices divisible,
respectively, by one of
\[
 \binom ni\quad(1\le i\le n/2),\qquad
 \frac{n!}{(i!)^{n/i}(n/i)!}\quad(1<i<n,\ i\mid n).
\]
The stabilizers in the symmetric group contain odd permutations.
Sum the reciprocals of the divisibility-minimal entries and for \(n=18\)
subtract \(1/\lcm(18,153)\) for their overlap.
A primitive proper subgroup has a base of size at most \(n/2\)
by Bochert's bound~\cite{Maroti}. It therefore has index at least
\(T=\lceil n/2\rceil!/2\). For \(n\le22\) add the reciprocals of
all divisors of \(n!/2\) at least \(T\), and for \(n\ge23\) add
\(\tau(n!/2)/T\). The largest total is less than \(0.063989\),
at \(n=18\). The same kernel estimate completes these rows.
For \(m\ge111\), Appendix~\ref{app:inputs} gives \(A\le0.06305\) and
\(b<0.02\). Apply \eqref{eq:cost} and Lemma~\ref{lem:tensor}.
All finite calculations here are in \cod{upper.py}.
\end{proof}

\section{The seven-element layer}\label{sec:seven}

The comparison on \(G/H\) loses weight at \(A_7\). To recover this
weight we must bound what remains of a step index after all discounted
factors of \(360\) have been removed. We use a marked subfamily, as
in~\cite{Uyar}. In this section put
\[
 Y=K/H,\quad B(T)=\tfrac{35}8\delta_\theta(T),\quad
 \sigma=\tfrac34,\quad \lambda=\tfrac{21}{25}.
\]
The possible simple tops of the blocks of \(Y\) are \(C_7,R,A_7\).
Every proper index in \(Y\) is a multiple of one of
\begin{equation}\label{eq:sevenlist}
                      7,\quad8,\quad15,\quad3^6,\quad5^6 .
\end{equation}
In fact proper indices of \(R\) are multiples of \(7\) or \(8\), and
those of \(A_7\) multiples of \(7\) or \(15\). For surjective projections
use Section~\ref{sec:basic} and the orders of \(2,3,5\) modulo \(7\),
which are \(3,6,6\). This also covers the high powers from nonabelian
minimal normal subgroups.

\subsection{Marks and a local inequality}
Consider a disjoint family of proper cosets in \(Y\), with index set
\(T\) and uncovered proportion \(\gamma\).
Mark a term if under some epimorphism from \(Y\) onto \(C_7\) or \(R\)
its subgroup has image of order prime to seven. Write \(M\) for the
marked indices and \(\beta\) for the proportion occupied by marked terms.
All these maps factor through \(K/J\) since \(J/H\) has no nontrivial
\(\CC_1\)-quotient.

In its actions on the seven nonzero vectors and on the seven planes
of \(\FF_2^3\), a subgroup of \(R\) containing an element of order seven is
transitive in both actions. A subgroup of order prime to seven has
a nonzero-vector orbit of size at most three. The sum of the vectors in that
orbit is fixed, and if it is zero the three vectors span an invariant
plane. Thus a marked subgroup of index \(7t\) lies inside an index-seven
subgroup \(A\) such that every unmarked subgroup is transitive on \(Y/A\).
Use the inverse image of the indicated stabilizer, or the kernel of the
map to \(C_7\). Every unmarked coset is distributed uniformly over the
seven left \(A\)-cosets, by the product formula for subgroup sizes.
The specified term fills a proportion \(1/t\) of one of them.
Intersecting there, an unmarked partner retains its index \(d\).
Consequently
\begin{equation}\label{eq:mark}
             \beta+\gamma\ge1/t,\qquad
             \gcd(d,t)>1\quad\text{for every unmarked index }d .
\end{equation}

For any additional coset disjoint from this family, write its index as
\(360^j b'\) by deleting just the \(j\) discounted \(A_7\)-steps in
the fixed series. The additional cosets need not be disjoint from each
other.
\begin{lem}\label{lem:mark}
There is \(u>0\) bounding the joint \(\theta\)-hit probability of
all the possible \(b'\) such that
\begin{equation}\label{eq:pressure}
              B(T)+\lambda\big(B(M)-\sigma(\beta+\gamma)\big)
                    \le \sigma-2u/17 .
\end{equation}
\end{lem}

\begin{proof}
If one term of index \(d\) has index \(1\) or \(7\) at every \(A_7\)-step,
it is compatible there with a subgroup of order seven at each deleted
step. This follows from transitivity of a seven-cycle in a faithful
action of degree seven. Hence \(\gcd(d,b')>1\) by stepwise
compatibility. We can take \(u=\delta_\theta(\pi(d))\le5/7\), since
hitting five entails hitting two. If no such term exists, every term
has an \(A_7\)-step with index divisible by one of \(15,21,35\), by
the subgroup orders in~\cite{CL}. A marked term has a separate factor
seven in \(K/J\). With \(V_*=\{15,21,35\}\) we get
\[
           B(T)+\lambda B(M)\le B(V_*)(1+\lambda/7)
                   =\tfrac{13}{24}(1+\lambda/7)<\sigma-2/17 .
\]
Use \(u=1\), also for the empty family.

In the remaining cases classify by the least index. Below sixteen
\eqref{eq:sevenlist} leaves \(7,8,14,15\). A transitive action of degree
\(7,8\) or \(15\) is primitive, since no proper divisor can be a
nontrivial block count at least seven. The image is generated by
seven-elements. A regular elementary abelian minimal normal subgroup
gives \(C_7\) in degree seven, or an affine group in degree eight
with linear part \(C_7\) or \(R\). These are the only nontrivial
subgroups of \(R\) generated by seven-elements, by its subgroup list.
Several nonabelian simple direct factors would require at least seven
factors and degree at least \(2^7\). For a single nonabelian factor,
it cannot be regular, and its centralizer is trivial since a transitive
centralizer would force regularity. The outer automorphism orders
exclude a proper almost simple extension. The only possible images are
therefore \(R,A_7\), and only \(R\) occurs in degree eight, only \(A_7\)
in degree fifteen.

\para{Least index seven or fifteen}
With seven all indices are multiples of seven. A marked seven gives
\(\beta+\gamma=1\) and
\(35/56+\lambda(35/56-\sigma)<\sigma-2/17\).
Otherwise the image on seven points is \(A_7\). Any partner subgroup
is intransitive in that image, for transitivity would force intersection
with the specified coset. Its projection has index divisible by seven.
A mark supplies another seven because the two quotient maps jointly surject
onto the product, since the simple images have no common nontrivial
quotient. Now \(B(T)+\lambda B(M)\le(35/8)(1/7+\lambda/49)\)
and \(u=1/7\) works. With fifteen, any partner projection in \(A_7\)
has index not coprime to fifteen, and is therefore divisible by some
member of \(V_*\). The same independent mark argument applies and
\(u=1\) works.

\para{Least index eight}
The action factors through \(K/J\). An intransitive partner subgroup in this
image with projection index prime to seven contains a seven-cycle.
It must fix the remaining point, so its index is a multiple of eight.
An index divisible by seven must also be even by incompatibility.
For additional cosets these factors occur outside the deleted steps, so take \(u=\delta_\theta(\{8,14\})=5/28\). Every unmarked subgroup
contains a seven-element in this image, using also the linear quotient
in the affine case. Thus unmarked indices are multiples of eight and
marked indices multiples of fourteen. For least mark \(7t\), use all
multiples of fourteen at least \(7t\), where \(t\) is even, and
\eqref{eq:mark}. The enumeration below gives \(583/800\) as the largest
upper bound for the left side of \eqref{eq:pressure}, attained for
\(t=2\). This is less than \(\sigma-5/238\).

\para{Least index fourteen}
Here \(u=4/7\) works by the first paragraph.
If there is a marked fourteen use \eqref{eq:mark} with \(t=2\).
Otherwise choose an unmarked term of index fourteen. Its action is
imprimitive. The primitive argument above leaves \(A_7\), which has
no such subgroup, or \(R\), whose index-fourteen subgroups lie inside
index-seven subgroups. Thus there are seven blocks of size two.
Their action has image \(A_7\), as an image \(C_7\) or \(R\) would
mark the chosen term. The full image \(D\) is an extension of a
two-group by \(A_7\), with no common nontrivial quotient with a marking
image.

A Sylow seven-subgroup of \(D\) has two orbits of length seven.
Conjugate each partner projection of index prime to seven to contain
this Sylow subgroup. Such a projection is intransitive, hence preserves
both orbits. Its index is divisible by the common index \(v\) of the
setwise stabilizer of one orbit. This stabilizer has index prime to
seven and even, by incompatibility with a point stabilizer.
The value eight is impossible since a degree-eight action would give
a \(C_7\) or \(R\) quotient of \(D\). By \eqref{eq:sevenlist}, if
\(v<32\) it suffices to allow \(16,20,24,30\), with harmless extra
possibilities. All indices are multiples of seven or \(v\), and marked
ones of \(49\) or \(7v\). If \(v\ge32\), or no partner needs \(v\),
the left side of \eqref{eq:pressure} is at most
\[
 B(\{14,21,35,49\})+\tfrac{35}8
       \big(1/32+\lambda(1/49+1/(7\cdot32))\big)<0.674554 .
\]

\para{Finite enumeration}
We give the details to specify the bounds even for unbounded exponents.
The prime supports of the indices are pairwise intersecting. Extend
them to a maximal intersecting family on \(P_4\). It is upward closed
and contains exactly one member of each complementary pair. Indeed, if
a set cannot be added, its complement contains a member. Starting with
the full set, choose one set from each remaining complementary pair,
rejecting disjoint choices. There are twelve families on \(P_4\) and
eighty-one on \(P_5\). Encode each by the squarefree products of its
minimal supports.

For a list of divisors and a lower threshold, replace each entry below
threshold by its products with the allowed primes, iterating until none
remains. Keep divisibility-minimal entries. To restrict to supports,
take pairwise least common multiples with the support products and
minimize again. Only finite lists occur. Separate no marks, a least
marked index \(7t\) with \(2\le t\le120\), and \(t\ge121\).
In the last case use the lower threshold \(847\) for the marked list,
without subtracting a marked fraction. In the middle case use only
\(P_4\)-smooth \(t\) with \(7t\) allowed, raise the marked threshold
to \(7t\), and subtract \(\lambda\sigma/t\). Except in the eight-point
calculation, restrict the unmarked list also by taking least common
multiples with each prime dividing \(t\), by \eqref{eq:mark}.

For eight, use the two lists just given, without the support filter.
For a marked fourteen and for minimum at least sixteen, use
\eqref{eq:sevenlist} for unmarked terms and seven for marked terms,
at the indicated minimum. For unmarked fourteen use \(7,v\) and
\(49,7v\), require the support of fourteen, and for fixed \(t\) require both \(\gcd(14,t)>1\) and \((7\mid t\text{ or }v\mid t)\). For lists \(U',M'\) the expression
to bound before subtraction is \(B(U'\cup M')+\lambda B(M')\).
The following upper bounds from \cod{lower.py} finish the check.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
Case&Bound before adding \(2u/17\)&\(u\)\\\midrule
Marked fourteen&0.672089&\(4/7\)\\
Unmarked fourteen, \(v=16,20\)&0.571384,\ 0.524858&\(4/7\)\\
Unmarked fourteen, \(v=24,30\)&0.600953,\ 0.570596&\(4/7\)\\
Minimum at least sixteen&0.665637&\(5/7\)\\\bottomrule
\end{tabular}
\end{center}
Each sum is below \(3/4\).
\end{proof}

\subsection{Averaging the marks}
In each active \(K\)-fibre \(x\) take the terms active at \(K\) and
inactive at \(H\), modulo \(H\). This is a disjoint family in \(Y\).
Put all local quantities equal to zero on inactive fibres.
Then \(\ee\gamma_x=g\). Marking depends only on the subgroup and hence
is independent of which fibre the term meets. By
Lemma~\ref{lem:fibre} on \(G/K\), with \(P=P_4\),
\[
          \ee B(T_x)\ge\sigma(\nu-g),\qquad
          \ee B(M_x)\ge\sigma\ee\beta_x ,
\]
since \(D(P_4)/W_\theta(P_4)=\sigma\).
Averaging \eqref{eq:pressure} cancels the marked proportion and gives
\begin{equation}\label{eq:u}
            \ee u_x\le(17/2)(1+\lambda)\sigma g=15.64\,\sigma g .
\end{equation}
Every projection of a term active at \(H\) that meets \(x\) is an
additional coset in the sense of Lemma~\ref{lem:mark}. It must avoid
the terms that already fill entire \(H\)-fibres.

\section{Four classes of intermediate fibres}\label{sec:middle}

Let \(I\) consist of terms active at \(H\) and inactive at \(N\).
Their total proportion is \(g-f\) and their global indices are
\(P_5\)-smooth. Within each active \(H\)-fibre \(y\) they form,
modulo \(N\), a disjoint family of proper cosets of \(Z=H/N\).
Write \(T_y\) for the set of their \(Z\)-indices, possibly empty.
Every projection of an \(N\)-active term meeting \(y\) is disjoint
from this family in \(Z\). No disjointness between these latter
projections is asserted.

\begin{prop}\label{prop:middle}
The active \(H\)-fibres can be divided into four classes of proportions
\(g_j\), with \(\sum_jg_j=g\), and the following bounds.
\begin{center}
\begin{tabular}{@{}lccc@{}}\toprule
Class \(j\)&\(\alpha_j\)&\(\beta_j\)&\(\kappa_j\)\\\midrule
1&\(1/8\)&\(1/8\)&0\\
2&\(4/33\)&\(4/33\)&0.000176\\
3&\(5/42\)&0.19&0.000176\\
4&0.103&1&0\\\bottomrule
\end{tabular}
\end{center}
In class \(j\), \(\delta_\psi(T_y)\le\alpha_j\).
In classes \(1,2,3\) one can designate a single step or block of \(Z\)
at which every \(N\)-active projection meeting \(y\) has proper index.
The \(\psi\)-hit probability of these designated indices is at most
\(\beta_j\), and the expected maximum of the corresponding \(M_0\)
losses is at most \(\kappa_j\). At most one step of the designated
part can have a loss, and it is never a \(\PSL_2(11)\)-step.
For class 4 designate the empty part, of index one and loss zero.
\end{prop}

\begin{proof}
A block of \(Z\) has top \(C_{11}\) or one of the ten simple types
in Table~\ref{tab:middle}. Its kernel belongs to \(\CC_2\).
Thus only its top can have a loss in \(M_0\).

\para{Small indices}
Suppose the least member \(d\) of \(T_y\) is at most twelve.
The corresponding transitive action is primitive because \(Z\)
has no proper index below eight. Several factors in a nonabelian
minimal normal subgroup would give degree at least \(2^8\).
For a single nonabelian factor the centralizer is trivial, and the
outer quotient is in \(\CC_2\), hence trivial. For an elementary
abelian minimal normal subgroup of degree \(8,9\) or \(11\), the point
stabilizer lies in \(\GL_3(2),\GL_2(3)\) or \(\GL_1(11)\), respectively.
Their subgroups are in \(\CC_2\), so the only affine image is \(C_{11}\).
Write \(\tau:Z\to S\) for the resulting simple image.

Every partner has intransitive image in this action, hence its
projection index shares a prime with \(d\). The following tests apply
also to the chosen term. We use \cite{Prim,CL} for the small lists.
\begin{itemize}
\item For \(d=8\) the image is \(A_8\). Stabilizing a nonempty
subset of size at most four forces an index divisible by
\(8,28,56\) or \(70\). Each hit requires \(X\ge8\) under \(\psi\).
Use class 1.
\item For \(d=9\) the image is \(A_9\) or \(\PSL_2(8)\). The subset
indices for the former are \(9,36,84,126\), while the latter has proper
indices divisible by \(9\) or \(28\), and a partner index must be
divisible by three. Thus \(9,84\) suffice and give \(5/42\).
For \(d=10\) use \(A_{10}\) and \(10,45,120,210,252\), giving
\(143/1260\). Both belong to class 3.
\item For \(d=11\) all indices are divisible by eleven. For \(d=12\)
with image \(A_{12}\) or \(M_{12}\), even the projection list has
\(\psi\)-probability below \(0.095\). Use class 4.
\item For \(d=12\) with image \(M_{11}\), the actual indices not
coprime to twelve require a hit of \(12\) or \(22\) under \(\psi\),
giving \(1/12+1/22-1/132=4/33\). Use class 2.
For \(\PSL_2(11)\) they are
\(12,60,66,110,132,165,220,330,660\), giving \(16/165\).
Use class 4.
\end{itemize}
For classes 1--3, designate the first term of the ascending composition
series of \(Z\) on which \(\tau\) is nontrivial. Its image is subnormal
in \(S\) and therefore all of \(S\). The previous term is killed,
so the induced map on the step is an isomorphism. Each step subgroup
maps inside the corresponding partner image. The projection index
therefore divides this step index, as required.

\para{Larger indices}
An empty family belongs to class 4. When \(\min T_y\ge64\), use the
\(81\) intersecting families on \(P_5\) as in Section~\ref{sec:seven},
with lower threshold \(64\) and initial list \(\{1\}\). The maximum
is less than \(0.095\), giving class 4.
For a least index between \(13\) and \(63\), at most one block can
have proper index because \(8^2=64\). All partners must have proper
index in this same block \(X\). This includes the projections of
the \(N\)-active terms.

Use the projection list for the top \(S\), together with the affine
powers of Section~\ref{sec:pairs} at primes in \(P_4\). For a nonabelian
top of least degree \(m\), the nonabelian kernel cases contribute an error bounded by
\begin{equation}\label{eq:tiny}
 \sum_{v\in\{5,6,7,8,10,15\}}v^{-m}
       +\sum_{b\in\{60,168,360\}}b^{-\lceil m/2\rceil}.
\end{equation}
Indeed the only kernel types to consider are \(A_5,A_6,R,A_7\).
Their proper indices are divisible by some listed \(v\), and their
orders by some listed \(b\). This bound also holds for indices with
further factors contributed elsewhere in the series.
For the disjoint family replace candidates below thirteen by their
products with each prime in \(P_5\), and impose the intersecting
support condition. To bound all partner indices in \(X\) itself,
make neither restriction.

\begin{table}[htbp]\centering\small
\caption{Intermediate blocks when the least index is in \([13,63]\).
The columns bound, respectively, hits of whole indices in the disjoint
family and hits of block indices for all partners.}\label{tab:middle}
\begin{tabular}{@{}lrrc@{}}\toprule
\(S\)&Disjoint family&All partners&Class\\\midrule
\(A_8\)&0.115060&0.185522&3\\
\(A_9\)&0.090835&0.136293&3\\
\(A_{10}\)&0.086525&0.118651&3\\
\(A_{11}\)&0.063361&0.094738&3\\
\(A_{12}\)&0.069794&0.095304&3\\
\(\PSL_2(8)\)&0.107144&0.162700&3\\
\(\PSL_2(11)\)&0.098218&0.170253&4\\
\(M_{11}\)&0.112047&0.170253&3\\
\(M_{12}\)&0.070267&0.097598&3\\
\(\PSp_4(3)\)&0.070644&0.093686&3\\\bottomrule
\end{tabular}
\end{table}

One exclusion is needed for Table~\ref{tab:middle}.
If \(S=\PSL_2(11)\), \(T_y\) cannot contain both \(24\) and \(33\), or both \(36\) and \(22\). All these indices are below \(64\), so only
\(X\) contributes. The surjective candidates exceed \(36\).
The actual proper subgroup indices force the factorizations
\[
      24=12\cdot2,\quad33=11\cdot3,\qquad
      36=12\cdot3,\quad22=11\cdot2
\]
into projection and kernel indices. Within each pair the two projections
are compatible and the two kernel subgroups are compatible, a
contradiction. Choose one missing integer from each pair, replace it
by its products with the five primes, and take the worst of the four
bounds. This leaves all strict multiples available.
For \(S=C_{11}\) the direct bound
\(1/11+\sum_{\ell\in P_4}\ell^{-\ord_{11}(\ell)}<0.097\) gives class 4.

Finally the expected maximum single-step losses under \(\psi\) for
the six possible lossy designated types, in the order
\(A_9,A_{10},A_{11},A_{12},M_{11},M_{12}\), are bounded by
\[
 .000161,\quad .000100,\quad .000150,\quad
 .000102,\quad .000176,\quad .000022.
\]
The finite tests are in \cod{lower.py} and \cod{verify.py}.
\end{proof}

\subsection{The proportion active at \(N\)}
Without fixing \(y\), every hit of a proper index in \(H/N\) under
\(\theta\) implies a hit in
\[
                T_*=\{8,9,10,11,12,15,28,35,343\}.
\]
This is checked on the projection lists. For the other cases every
power has exponent at least three, since \(|\SL_2(\ell)|\le336\) for
\(\ell\in P_4\), and the orders modulo eleven are at least three.
Hitting \(5^3\) under \(\theta\) implies a hit of \(8\).
In particular
\begin{equation}\label{eq:Tstar}
            D(P_5)\delta_\theta(T_*)=727/392<1.855.
\end{equation}

For any subfamily \(J'\) use the notation
\(\langle b\rangle_{J'}=\sum_{i\in J'} b_i/d_i\).
The projection to \(G/H\) gives
\(\langle w\rangle_I\le 7.7\sum_j\alpha_j g_j\) since
\(W_\psi(P_5)=7.7\). For each \(s\ge1\), restrict \(I\) to \(j_i\ge s\)
and apply Lemma~\ref{lem:fibre} at \(G/K\). Split the \(K\)-index
into the \(H/N\)-index, \(360^s\), and \(b'\) from
Lemma~\ref{lem:mark}, ignoring any further factors \(360\).
These are factors in a product, irrespective of shared primes.
The resulting bound on that subfamily's proportion is
\((1.855/\sigma)360^{-s}\ee u_x\).
Since
\[
   1-w_i=\sum_{s=1}^{j_i}\tfrac15(4/5)^{s-1},
   \qquad \sum_{s\ge1}\tfrac15(4/5)^{s-1}360^{-s}=1/1796 ,
\]
we obtain from \eqref{eq:u}
\begin{equation}\label{eq:lowf}
 f\ge\sum_{j=1}^4 b_jg_j,\qquad
 b_j=1-7.7\alpha_j-\tau_0,\qquad
 \tau_0=\frac{1.855\cdot15.64}{1796}.
\end{equation}
The four coefficients exceed \(0.02134,0.05051,0.06717,0.19074\).
If \(11\notin\pi(G)\), use \(W_\psi(P_4)=7\) in the first comparison
to get \(f\ge(1-7/8-\tau_0)g\).

\section{Separating the discounted indices}\label{sec:reserves}
For each term active at \(N\) write
\[
 n_i=[N/L:(U_i\cap N)L/L],\qquad
 \ell_i=[L:U_i\cap L].
\]
Its index in \(N\) is \(n_i\ell_i\). Use three disjoint index sets
\[
 I_0=\{i:n_i>1,\ \ell_i=1\},\qquad
 I_1=\{i:n_i>1,\ \ell_i>1\},\qquad
 I_2=\{i:n_i=1,\ \ell_i>1\}.
\]
Then \(\langle1\rangle_{I_0}=f-e\), \(\langle1\rangle_{I_1\cup I_2}=e\).
The global indices in \(I_0\) are \(P_6\)-smooth. In the two other
classes \(\ell_i\ge17\).

There is a divisibility issue in accounting for losses. In \(I_1\)
a factor used to pay for a discount might be the only factor explaining
why \(n_i>1\). The next lemma isolates precisely the exceptional
situation we need to allow.

\begin{lem}\label{lem:reservoir}
For \(i\in I_1\), remove from the step factorization of \(n_i\)
all the indices of steps with positive \(M_0\)-loss.
Except for a subfamily \(B\), the remaining product is still divisible
by an element of \(\calU\) in \eqref{eq:U}. The original \(n_i\)
for \(i\in B\) are multiples of some \(d^{13}\) with \(d\ge5\)
or some \(h^7\) with \(h\ge60\). In particular their joint hit
probability is below \(2\cdot10^{-9}\) for any of our tests.
\end{lem}
\begin{proof}
Choose a block \(X\) of \(N/L\) contributing a proper index, and
let \(B'<X\) be the corresponding subgroup. If \(B'\) projects
properly to \(S\), its projection supplies a divisor in \(\calU\),
and the step \(S\) is outside \(M_0\).

Otherwise descend the chief series of \(V\) relative to \(X\)
to the first contributing factor, say \(V_j/V_{j-1}=M\).
Thus \(B'V_j=X\) and \(B'V_{j-1}<X\). In
\(F=X/V_{j-1}\) write \(D'\) for the image of \(B'\).
We have \(F=D'M,\ D'\cap M<M\).

If \(M\) is abelian then \(D'\cap M\trianglelefteq F\), hence
\(D'\cap M=1\). If the action on \(M\) were trivial, the direct
product \(F=D'\times M\) would supply a nontrivial \(\DD\)-quotient.
Thus the linear image is a nontrivial quotient of \(X\), with simple
quotient \(S\). For \(|M|=p^a\), either \(|S|\mid|\SL_a(p)|\)
or \(S=C_{13}\) and \(a\ge\ord_{13}(p)\). These are the same
affine powers used to verify \eqref{eq:U}. The whole factor of
index \(|M|\) survives, since its steps are cyclic.

Now let \(M=T^b\) be nonabelian. For \(b=1\) conjugation supplies
a nontrivial quotient in \(\DD\). Hence \(b>1\), and the transitive
action of \(F\) on the factors has degree \(b\ge13\). Also \(D'\)
is transitive on the factors. Proper projections of \(D'\cap M\)
give a divisor \(d^b\) of the original index for a common
\(d\ge5\). Full projections give \(|T|^{\lceil b/2\rceil}\)
by the diagonal argument, with \(|T|\ge60\).
Take these terms as \(B\). Regardless of how many blocks witness these two conditions, a single union bound gives
\[
 \sum_{d\ge5}d^{-13}+\sum_{h\ge60}h^{-7}
 \le 5^{-13}+\frac1{12\cdot5^{12}}+
            60^{-7}+\frac1{6\cdot60^6}<2\cdot10^{-9}.
 \qedhere
\]
\end{proof}

\subsection{The four possibilities at \(N\)}
In an active \(N\)-fibre \(x\), project the \(I_0\) terms modulo \(L\).
They give a disjoint family in \(N/L\), of index set \(T_x\). Call a
term of this family an \emph{anchor} if it has proper index in exactly
one block \(X\). The four proportions below sum to \(f\).
\begin{enumerate}
\item \(f_c\) counts fibres with an anchor whose top is \(\PSL_2(13)\).
Designate its block \(X\). All \(I_0\) terms and all \(I_1\) projections
meeting \(x\) have proper index in \(X\), since otherwise they would
intersect the anchor. The direct probability for \(X\) is below \(0.089\), and its paired cost is at most \(\rho\).
\item \(f_a\) counts other fibres with an anchor. The same designation
gives direct probability below \(0.122\) and cost at most \(1/12\).
\item \(f_b\) counts nonempty families without an anchor. Every
index in \(T_x\) is at least \(169\), and
\[
  \ha(T_x)\le\ha(\{n\ge169:n\text{ is }P_6\text{-smooth}\})
                   <0.079951 .
\]
The divisibility-minimal entries to test are all below \(169\cdot13\).
\item \(f_z\) counts empty families. A term in \(I_2\) projects onto all
of \(N/L\) inside any \(N\)-fibre it meets, so meets only this class.
\end{enumerate}

\section{The last two comparisons together}\label{sec:joint}
Assume for now \(P_6\subseteq\pi=\pi(G)\) and \(D(\pi)\le\dpv=6.332\).
Set
\[
 c=0.176,\qquad\eta=0.15,\qquad W_6=W_r(P_6),\qquad W_*=R_*\dpv .
\]
Apply Lemma~\ref{lem:fibre} to \(G/L\) and all \(L\)-active terms.
Since \(1-W_r(\pi)\rho'\ge1-W_*\rho'>c\),
\begin{equation}\label{eq:last}
              ce\le\langle1-\omega v a\rangle_{I_1\cup I_2}.
\end{equation}
For \(i\in I_1\setminus B\) use
\(1-\omega_i v_i a_i\le(1-\omega_i v_i)+\omega_i(1-a_i)\).
For \(i\in B\) use the bound \((1-\omega_i)+\omega_i\).
On \(I_2\) both \(v_i,a_i\) equal one. Define \(p_i=\omega_i v_i\)
on \(I_1\setminus B\), and \(p_i=\omega_i\) elsewhere. Put
\[
 E=c\langle1-p\rangle_{I_0}+\langle1-p\rangle_{I_1}
              +\langle(1-p-\eta p)_+\rangle_{I_2},\qquad z_+=\max(z,0).
\]
Add \(c(f-e)=c\langle1\rangle_{I_0}\) to \eqref{eq:last}, and use
\(1-p_i\le(1-p_i-\eta p_i)_++\eta p_i\). Then
\begin{equation}\label{eq:joint}
 \begin{aligned}
 cf &\le E+M+\langle\omega\rangle_B+\eta\langle\omega\rangle_{I_2},\\
 M  &=c\langle\omega\rangle_{I_0}
                  +\langle\omega(1-a)\rangle_{I_1\setminus B}.
 \end{aligned}
\end{equation}
For smooth indices the two terms of \(M\) will share a single maximum on the fibres with an anchor.

Two errors are immediate from the comparison on \(G/N\).
Lemma~\ref{lem:reservoir} gives
\(\langle\omega\rangle_B\le 10^{-7}f\).
In a fibre containing \(I_2\) terms, choose any single \(L\)-fibre
inside it. Every one of those terms meets it, giving disjoint proper
cosets of indices \(\ell_i\). Therefore
\begin{equation}\label{eq:empty}
             \langle\omega\rangle_{I_2}\le W_*\rho' f_z .
\end{equation}

\subsection{Which primes occur in the global index?}
Let \(\calV\) be the divisibility-minimal \(P_6\)-smooth integers
at least \(17\), and set
\[
        Z_s=W_6\ha(\calV),\qquad Z_e=W_*-W_6,\qquad Z=Z_s+Z_e.
\]
Then \(Z_s<2.677,\ Z_e<2.182,\ Z<4.858\).
First apply Lemma~\ref{lem:fibre} on \(G/N\) jointly to all terms of
\(M\) with \(P_6\)-smooth global index, using \(P_6\). The coefficients
are \(c\) on \(I_0\) and \(1-a_i\) on the remaining terms.
The local index is \(n_i\ell_i\). Whenever we split off \(\ell_i>1\),
the test on that part costs at most \(\ha(\calV)\), yielding the factor
\(Z_s\) after multiplication by \(W_6\).

Apply the same lemma separately with \(P=\pi\) to the other terms of
\(M\), all in \(I_1\setminus B\). Since \(|G/L|\) is \(P_6\)-smooth,
a prime \(p>13\) divides \(\ell_i\). These primes have parameter one.
The probability of some positive valuation outside \(P_6\) is
\(1-D(P_6)/D(\pi)\), giving a factor at most \(Z_e\) after multiplication
by \(W_r(\pi)\). No other restriction on \(\ell_i\) is needed here.

\subsection{A joint estimate on the designated block}
In a fibre counted by \(f_c\) or \(f_a\), take the designated block
\(X\). Its only possible \(M_1\)-loss is at the top step. Write
\(d_i^X\) for that loss and \(a_i'\) for the \(M_1\) product on the
other blocks, so \(1-a_i\le d_i^X+(1-a_i')\).
The designation is made \emph{after} applying Lemma~\ref{lem:fibre}.
The coefficients in that lemma are fixed across fibres.

\begin{lem}\label{lem:joint}
In the smooth subfamily, take coefficient \(c\) on \(I_0\) and
\(\min(c,d_i^X)\) on \(I_1\setminus B\). The expected maximum
on this fibre is at most \(c\) times the paired cost of \(X\).
\end{lem}
\begin{proof}
Drop the factor \(\ell_i\) and split the \(N/L\) test over blocks,
using the projection and kernel tests of Section~\ref{sec:pairs}.
For each pair of states in \(X\), sample two copies of each other block
so that its two states are never both active. This is possible since
each block has direct active probability below \(0.122<1/2\).
Place the active events at opposite ends of a uniform interval and
sample conditionally within the events and their complements.
Use independent intervals across the other blocks.

If one side hits an \(I_0\) term, the other side cannot hit any
term under consideration. Indeed the \(I_0\) coset in \(N/L\) is
disjoint from every other projected term, and a hit on both sides
would give compatibility at every block. A double hit of the same
\(I_0\) term is impossible since it is proper on \(X\).

Both sides can hit \(I_1\) projections. Here the form of the pairing
matters. In \(N/L\) each pair consists of a projection hit and
a projection miss. The special pairing for \(\PSL_2(19)\) occurs
only in \(L\). On a projection miss in \(X\) every permitted subgroup
has full projection, so its top loss \(d_i^X\) is zero. Thus the
sum of the two maxima is at most \(c\). A single portion also costs at
most \(c\), and an inactive state in \(X\) permits none of these terms.
Integrating proves the assertion.
\end{proof}

\subsection{The numerical lower bound}
Write \(\Gamma_1=\Gamma_r(M_1)\) and \(L_1=L_r(M_1)\).
On a critical block \(d_i^X\le0.12<c\). Its one-step expected maximum is
\(\gamma_c=0.06/42+0.06/84=3/1400\), using the nesting of \(84\)
inside \(42\). On another designated block the excess above \(c\) costs
at most \(h=0.0004\) by \eqref{eq:prices} and the subsequent tail bound.
For the remaining loss \(1-a_i'\) split off the necessary hit of
the designated block, independent of the remaining tests, and use
Lemma~\ref{lem:loss}. Thus the respective upper bounds per unit of
the four fibre classes are
\begin{align*}
 m_c&=cW_6\rho+Z_e\gamma_c+0.089 Z L_1,\\
 m_a&=cW_6/12+Z_sh+Z_e\Gamma_1+0.122 Z L_1,\\
 m_b&=0.08cW_6+Z L_1,\qquad m_z=Z L_1 .
\end{align*}
For \(m_b,m_z\) we bounded the two contributions separately.
In the first two rows the part paid for by Lemma~\ref{lem:joint}
does not also enter the one-step loss for exterior primes.
In all cases \(M\le\sum_{j\in\{c,a,b,z\}}m_jf_j\).
By \eqref{eq:joint} and \eqref{eq:empty} we have
\(E\ge\sum_j q_j f_j\), where
\[
            q_j=c-m_j-10^{-7}-\one_{\{j=z\}}\eta W_*\rho'.
\]
Using \(0.003044\) and \(0.003164\) for the upper bounds on
\(\Gamma_1,L_1\) gives the rounded-down bounds
\[
\begin{array}{c|cccc}
 j&c&a&b&z\\\hline
 q_j\text{ at least}&0.01590306&0.01727622&0.01745795&0.03706923 .
\end{array}
\]
In particular
\begin{equation}\label{eq:lb}
                   E\ge0.015 f\ge 0.015\sum_{j=1}^4 b_jg_j .
\end{equation}

\section{The matching upper bound and the prime criterion}\label{sec:conclusion}

Write \(E=\sum_i e_i/d_i\), taking \(e_i=0\) outside the \(N\)-active
terms. We estimate two parts,
\begin{equation}\label{eq:splitE}
       E_\psi=\sum_i w_i e_i/d_i,\qquad
       E_\theta=\sum_i(1-w_i)e_i/d_i.
\end{equation}
For \(E_\psi\) use the comparison on \(G/H\). For \(E_\theta\) return
to \(G/K\). We first describe an estimate that works for both and
also for a later choice of \(c,\eta,\dpv\).

\subsection{Keeping the necessary divisors in the same test}
In the local \(H\)-index remove the step indices at every positive
loss used in the product \(p_i\). Let \(x_i=1-p_i\) and
\(\phi(x)=(x-\eta(1-x))_+\). The remaining integer has the indicated
divisor, and \(e_i=F_i(x_i)\) in the following table.
\begin{center}
\begin{tabular}{@{}llll@{}}\toprule
Family&Necessary divisor&\(F_i(x)\)&\(G_i(x)\)\\\midrule
\(I_0\)& \(u\in\calU\)& \(cx\)&\(cx\)\\
\(I_1\)& \(u\ell_i,\ u\in\calU,\ \ell_i\ge17\)& \(x\)&\(x\)\\
\(I_2\)& \(\ell_i\ge17\)& \(\phi(x)\)&\(x\)\\\bottomrule
\end{tabular}
\end{center}
On \(I_0\) only \(H/N\) losses were taken. On \(I_1\setminus B\)
use Lemma~\ref{lem:reservoir}. For \(B\) no factor in \(N/L\)
was removed. In particular the table remains valid upon also removing
a designated part in \(H/N\) which has no positive loss.

Write the positive losses in any chosen order as
\(z_1,\ldots,z_k\). Since \(x_i\le\sum_j z_j\) and
\(\phi\) has Lipschitz constant \(1+\eta\), for \(k>0\)
\begin{equation}\label{eq:firstloss}
          e_i\le F_i(z_1)+(1+\eta)\sum_{j=2}^k G_i(z_j).
\end{equation}
For \(k=0\) the contribution is zero. The deduction in \(\phi\)
is thus made at most once per term.

Fix \(\xi=\psi\) or \(\theta\) and a sublist \(M'\) of \(M_0\).
For each step index and loss \((t,d)\) of that sublist, form the
pairs of test integers and values below, ranging over
\(u\in\calU,\ v\in\calV\).
\begin{center}
\begin{tabular}{@{}lcc@{}}\toprule
 & No positive exterior valuation & A positive exterior valuation\\\midrule
\(I_0\)&\((tu,cd)\)&\((tu,cd)\)\\
\(I_1\)&\((tuv,d)\)&\((tu,d)\)\\
\(I_2\)&\((tv,\phi(d))\)&\((t,\phi(d))\)\\\bottomrule
\end{tabular}
\end{center}
An exterior prime means a prime above thirteen. In each column take
the expected maximum over \emph{all} pairs hit by one \(P_6\)-test,
calling the results \(B_0(M'),B_1(M')\) respectively.
On the left a hit of the product forces \(\ell_i\) to be smooth
where it is required, whereas the right column discards this requirement.
The columns distinguish outcomes of a single test. A term can be eligible in both columns. Since exterior primes have parameter one, multiplying by
\(W_\xi(\pi)\) gives the following upper bound for the first term of \eqref{eq:firstloss}, denoted by
\[
 J_\xi(M')=W_\xi(P_6)
      \left[B_0(M')+\left(\frac{\dpv}{D(P_6)}-1\right)B_1(M')\right].
\]
Use \(J_\xi^0\) for the same expression with \(\phi(d)\) replaced
by \(d\).

If the first step with positive loss must come from \(M'\), a bound for
the full expected maximum, including the factor \(W_\xi(\pi)\), is
\begin{equation}\label{eq:price}
 P_\xi(M')=J_\xi(M')+(1+\eta)
       \frac{\Delta_\xi(M')}{1-\Delta_\xi(M_0)} J_\xi^0(M_0).
\end{equation}
For the \(j\)-th term in \eqref{eq:firstloss} with \(j\ge2\), split
off \(j-1\) independent tests, leaving the current step together with
the necessary divisors. The earlier tests have joint probability at
most \(\Delta_\xi(M')\Delta_\xi(M_0)^{j-2}\). Lemma~\ref{lem:test}
and summation give \eqref{eq:price}.

\subsection{The two projections}
Here are upper bounds from \cod{rates.py}, with the maxima checked
by a separate summation in \cod{second.py}.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
\(\xi\)&\(\Delta_\xi(M_0)\)&\(J_\xi^0(M_0)\)&\(J_\xi(M_0)\)&\(P_\xi(M_0)\)\\\midrule
\(\psi\)&0.018916&0.007135&0.002172&0.00233\\
\(\theta\)&0.019575&0.006355&0.001944&0.00209\\\bottomrule
\end{tabular}
\end{center}
For \(M'\) restricted to one designated simple type,
\(P_\psi(M')\) is bounded as follows.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Type&\(A_9\)&\(A_{10}\)&\(A_{11}\)&\(A_{12}\)&\(M_{11}\)&\(M_{12}\)\\\midrule
Bound&0.000198&0.000119&0.000244&0.000247&0.000232&0.000050\\\bottomrule
\end{tabular}
\end{center}

Apply Lemma~\ref{lem:fibre} to \(E_\psi\) as in \eqref{eq:splitE}.
Fix an \(H\)-fibre of class \(j\) in Proposition~\ref{prop:middle}.
When the designated part has a positive loss, put it first. Its type
is fixed throughout that fibre. Thus the bound for this group is
\(k_j\), with \(k_2=k_3=0.000247\) and \(k_1=k_4=0\).
When the designated part has no loss, split it off. Its necessary hit
has probability at most \(\beta_j\), and we use \(P_\psi(M_0)\)
on the rest. Bounding the maximum by the sum of the two maxima yields
\[
                   E_\psi\le\sum_j(k_j+0.00233\beta_j)g_j .
\]
Only the second group is multiplied by \(\beta_j\). In the first group
the designated index is already used by the loss estimate.

For \(E_\theta\), expand \(1-w_i\) as in Section~\ref{sec:middle}.
At \(G/K\) on the subfamily \(j_i\ge s\), separate \(360^s,b'\)
inside \(K/H\). Apply \(P_\theta(M_0)\) on the \(H\)-part without a
designation. The fibre bound is at most \(360^{-s}u_x\,0.00209\).
It follows from \eqref{eq:u} that
\begin{equation}\label{eq:budget}
   E\le\sum_j(k_j+0.00233\beta_j+0.00209 D_0)g_j,\qquad
                 D_0=15.64\,\sigma/1796 .
\end{equation}
\begin{table}[htbp]
\centering\small
\caption{Opposite bounds for the coefficients of \(g_j\).
Lower bounds are rounded down and upper bounds up.}\label{tab:finish}
\begin{tabular}{@{}lrrr@{}}\toprule
Class&Lower from \eqref{eq:lb}&Upper from \eqref{eq:budget}&Gap at least\\\midrule
1&0.00032019&0.00030491&0.00001528\\
2&0.00075769&0.00054308&0.00021461\\
3&0.00100769&0.00070336&0.00030433\\
4&0.00286119&0.00234366&0.00051753\\\bottomrule
\end{tabular}
\end{table}
The smallest difference before rounding in the table is
\(274663/17960000000\). Thus \(g=0\) when \(P_6\subseteq\pi\).

\subsection{Omitted primes}
Keep \(2\in\pi\). For \(E'=\langle1-\omega\rangle_{I_0\cup I_1\cup I_2}\)
the comparison at \(G/N\) alone gives
\(E'\ge(1-W_r(\pi)\rho)f\).

If three or five is absent, \(E'=0\) because all types in \(M_0\)
have order divisible by fifteen. We have
\(W_r(\pi)\le(29/32)W_*\), so \(W_r(\pi)\rho<1\).
This proves \(f=0\), hence \(g=0\) by \eqref{eq:lowf}.

If seven is absent, \(W_r(\pi)\le(5/6)W_*\).
If thirteen is absent then \(N=L\) since all the added simple types
have order divisible by thirteen. We can use \(\rho'\) in place
of \(\rho\) in this case. Both give \(E'\ge0.11f\).
Repeat the two projections in \eqref{eq:splitE}, discarding the entire
\(N\) test. For the designated part bound
\(1-uv\le(1-u)+(1-v)\), using \(\kappa_j\) for its loss and
\(\beta_jL_\psi(M_0)\) for the remaining loss. This yields
\[
 E'\le\sum_j\left[
 \tfrac85\dpv(\kappa_j+0.001721\beta_j)+
 D_0\tfrac43\dpv\,0.001755\right]g_j .
\]
The four coefficients are less than \(0.002277,0.003994,0.005193,0.017533\),
respectively, each below \(0.11b_j\).

The remaining case lacks eleven. Only \(A_9,A_{10}\) can contribute to
\(M_0\). Put \(E''=\langle1-\omega v\rangle_{I_0\cup I_1\cup I_2}\).
For \(I_0\) use the comparison at \(G/N\) with \(P_6\setminus\{11\}\),
giving \(f-e\le(79/88)W_6\rho f+\langle1-\omega\rangle_{I_0}\).
For the other terms use \eqref{eq:last} and
\(1-\omega v a\le1-\omega v+\omega(1-a)\).
The new loss still needs to be counted for \(\PSL_2(13),\PSL_3(3)\).
Proceed as for \(Z_s+Z_e\), omitting eleven but using the full
\(\calV\) as an upper bound on the smooth event.
Bounding \(W_r/D\) by \(R_*\) in both contributions gives
\[
     Z_{11}\le W_*-(10/11)W_6(1-\ha(\calV))<5.539 .
\]
Thus, with the improved estimate after \eqref{eq:lowf},
\begin{align*}
 E''&\ge\left[c\big(1-(79/88)W_6\rho\big)-5.539\cdot0.003164\right]f
                     \ge0.0021960g,\\
 E''&\le\left[\tfrac85\dpv\,0.000200+
                D_0\tfrac43\dpv\,0.000230\right]g\le0.0020390g .
\end{align*}
The upper bound uses Lemma~\ref{lem:loss} on all contributing steps,
with no designation. This finishes the proof that \(g=0\).

\subsection{The terminal quotient and odd order}\label{sec:small}
From \eqref{eq:u}, \(g=0\) implies \(\nu=0\), since every active
\(K\)-fibre has \(u_x>0\). Our partition descends unchanged to \(G/K\),
of order supported on \(P_3\). We give the elementary argument that
finishes this case.

In a nontrivial finite group of this kind let \(p\) be the largest
prime divisor and \(F\) the group generated by its \(p\)-elements.
Then \(G/F\) is solvable by Burnside's theorem, hence has ordinary
comparison by composition. All proper indices in \(F\) are at least
\(p\). If an active fibre exists, Lemma~\ref{lem:fibre} forces a disjoint
family in \(F\) of proper indices \(T\) with \(D(P(p))\delta(T)>1\).

For \(p=2\) the indices are even. For \(p=3\) the group is solvable.
A primitive image at a maximal subgroup is affine and generated by
three-elements, so each proper index is divisible by three or four.
If three occurs, all are multiples of three. If four occurs we can
use the multiples of four or six. Otherwise omit three and four
themselves from the two lists of multiples. These give bounds
\(1,1,11/12\) for the product with \(D(P(3))\).

For \(p=5\) there is no index eight in \(F\). An eight-point transitive
image would be primitive, since both the block count and block size
in a nontrivial block system would be below five. It contains a
five-cycle. The supports of its conjugates separate any two points, since identical membership would otherwise define a nontrivial invariant equivalence relation.
By equal incidence counts, for every \(x\ne y\) some support contains
\(y\) but misses \(x\). The supports missing \(x\) meet pairwise, so
the corresponding cycles generate a group transitive on the other
seven points, an impossibility.

An index five forces all indices to be multiples of five. With an
index six, a partner of index prime to five contains a Sylow
five-subgroup and hence acts in the six-point image with a five-cycle.
Being intransitive, it fixes the sixth point, so its index is divisible
by six. Other partners share a prime with six and are divisible by
five. Now \(D(P(5))\delta(\{6,10,15\})=1\).
If \(5,6,8\) are absent and some index is a prime power, all indices
share its prime. For a \(P\)-smooth divisibility-upward set \(U\),
\(D(P)\delta(U)=\sum_{n\in U}1/n\), by exact valuations.
For even indices we may remove \(2,4,6,8\) from the multiples of two,
leaving \(5/6\). For multiples of three remove \(3,6\), leaving
\(3/4\). Multiples of five cost at most \(D(P(5))/5\).
If there is no prime power, the sum over all \(P_3\)-smooth integers
with at least two distinct prime factors is one.
Thus no active fibre exists. Passing to \(G/F\) and inducting on order
finishes the terminal case.

Finally any odd-order group is solvable by Feit--Thompson~\cite{FT}.
One can now invoke~\cite{Menon}, or use the same projection as follows.
Ordinary comparison and Lemma~\ref{lem:fibre} hold on an odd prime set
using independent geometric valuations for all its primes and constant
\(D(P)\). The largest-prime subgroup \(F\) has primitive affine images.
The proper indices require \(p\) or a power
\(\ell^{\ord_p(\ell)}\) with odd \(\ell<p\). Their joint probability
is at most \((1+\tfrac12 H_{(p-3)/2})/p\), with
\(H_j=\sum_{k=1}^j1/k\).
The product of \(i/(i-1)\) over odd \(3\le i\le p\) is at most
\(\sqrt p\), by squaring and using \(i^2/(i-1)^2\le i/(i-2)\).
The bound \(1+H_{(p-3)/2}/2\le\sqrt p\) follows by checking \(3,5\) and using
\(1/(p-1)\le\sqrt{p+2}-\sqrt p\) for \(p\ge5\).
Strictness in Lemma~\ref{lem:fibre} again gives descent.
This proves Theorem~\ref{th:A}.\qed

\section{Removing the restriction on cyclic factors}\label{sec:spectrum}
We turn to Theorem~\ref{th:B}. Both arguments start by removing large
cyclic primes. In the order-spectrum case Theorem~\ref{th:A} will
then suffice. In the degree case we will also need a bound on the mass
of a residual that we cannot remove at once.

\subsection{A descent test}
Let \(p\) be a prime dividing the group order but dividing none of
\(|\Aut(T)|\) for the nonabelian composition factors \(T\) of the group.
Let \(F_p\) be the subgroup generated by the \(p\)-elements.
It is normal and \(p\nmid|G/F_p|\). Every proper subgroup index of
\(F_p\) is divisible by one of
\[
                 p,\qquad \ell^{\ord_p(\ell)}
                     \quad(\ell\in\pi(G),\ \ell\ne p).
\]
Indeed the primitive image at a maximal subgroup is generated by
\(p\)-elements. For a regular elementary abelian minimal normal
subgroup of order \(\ell^j\) with \(\ell\ne p\), the linear group has
order divisible by \(p\). A single nonabelian minimal normal factor
would give a nontrivial conjugation image of order prime to \(p\).
Multiple factors require at least \(p\) coordinates, yielding the
power divisibility of Section~\ref{sec:basic}.

Suppose \(G/F_p\) has exact \(\xi\)-comparison, and \(P\) contains the
group primes and \(2\). By the strict form of Lemma~\ref{lem:fibre}
a partition with distinct indices descends to \(G/F_p\) if
\begin{equation}\label{eq:drop}
 W_\xi(P)\left(\frac1p+\sum_{\ell\in P\setminus\{p\}}
                          \ell^{-\ord_p(\ell)}\right)\le1 .
\end{equation}
For \(P=P(p)\) the parentheses are bounded by \(B_p/p\), where
\(B_p=1+\sum_{\ell\le p}1/(\ell-1)\). Put \(D_p=D(P(p))\).
For consecutive odd primes \(p<q\),
\[
        \frac{D_qB_q/q}{D_pB_p/p}
          =\frac p{q-1}\left(1+\frac1{(q-1)B_p}\right)<1 .
\]
Thus one tail calculation suffices. On finite ranges, compute powers
of \(\ell\) until reaching \(1\bmod p\) or \(10^{12}\), whichever
comes first. In the second case the reciprocal of the current power
is still an upper bound. Round the reciprocals upwards to multiples
of \(10^{-15}\).

We shall use these auxiliary parameters, with the same defaults as
in Section~\ref{sec:comparison}.
\begin{center}
\begin{tabular}{@{}lcccccr@{}}\toprule
 &3&5&7&11&13&\(W/D\)\\\midrule
\(a\)&\(13/8\)&\(17/8\)&\(23/8\)&\(7/2\)&1&\(32768/8349\)\\
\(b\)&2&4&5&9&1&120\\
\(b'\)&2&3&\(7/2\)&5&4&\(320/21\)\\
\(a^+\)&\(13/8\)&\(17/8\)&\(23/8\)&\(7/2\)&2&\(131072/30613\)\\\bottomrule
\end{tabular}
\end{center}

\subsection{Factors with prime divisors at most eleven}
Write \(L_i(q)=\PSL_i(q)\) and \(U_i(q)=\PSU_i(q)\).
By Zavarnitsine~\cite[Table 1]{Zav}, the nonabelian simple groups
with \(\pi(S)\subseteq P_5\) are the following 28 types.
Define \(\AAc\subset\BB\) by allowing the first twenty types and,
in both classes, all cyclic factors.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Class&Allowed nonabelian simple factors\\\midrule
\(\AAc\)&\(A_5,\ldots,A_{12},\ R,\ L_2(8),L_2(11),M_{11},M_{12},\PSp_4(3)\)\\
&\(L_3(4), U_3(3),\Sp_6(2), U_3(5), L_2(49), M_{22}\)\\\midrule
Additional in \(\BB\)&\(J_2,\mathrm{HS},\mathrm{McL},\PSp_4(7),
                 U_4(3), U_5(2), U_6(2),\mathrm{P}\Omega_8^+(2)\)\\\bottomrule
\end{tabular}
\end{center}
Here \(\mathrm{HS}\) in the list denotes the Higman--Sims group.
Groups in \(\AAc\) have exact \(a\)-comparison, and groups in \(\BB\)
have exact \(b\)-comparison. The finite checks are given in
Appendix~\ref{app:aux}. The relevant outer automorphism groups are
solvable and have no prime divisors outside \(\{2,3\}\)~\cite{Atlas}.
Thus \eqref{eq:drop} is available for primes greater than eleven.

For this and the next section we use the bounds computed by
\cod{prime11.py} and \cod{degree13.py}. In a tail row the bound is for
\((W/D)D_pB_p/p\) at the left endpoint. All other rows use
\eqref{eq:drop} itself.
\begin{center}\small
\begin{tabular}{@{}llcr@{}}\toprule
Parameter&Range&Prime set&Upper bound\\\midrule
\(b\)&\(p\ge10007\)&\(P(p)\)&0.838389\\
\(b\)&\(1800<p<10007\)&\(P(p)\)&0.897292\\
\(a\)&\(31<p\le1800\)&\(P(p)\)&0.713294\\
\(a\)&\(p=29\)&\(P(31)\)&0.885752\\
\(b'\)&\(p\ge2003\)&\(P(p)\)&0.420087\\
\(b'\)&\(139<p<2003\)&\(P(p)\)&0.924526\\\bottomrule
\end{tabular}
\end{center}

For a counterexample in \(\BB\), descend at the largest prime while
it exceeds \(1800\). Then \(D(\pi(G))\le D_{1800}<13.4\).
Put \(V_0=G^{\AAc}\). In Lemma~\ref{lem:blocks} for \(V_0\) the
eight possible tops are the last row of the list above. Use \(a\)
on the projection, all primes up to \(1800\) for the affine test
\eqref{eq:affine}, and \(e_0=5/2^{m(S)}\) for the nonabelian kernel
terms. The latter have prime support in \(P_5\). The direct estimates
below use the projection list of Section~\ref{sec:pairs} and the
reciprocal affine powers rounded upwards to multiples of \(10^{-17}\).
\begin{center}\small
\begin{tabular}{@{}llrr@{}}\toprule
Top&Minimal primitive entries below \(2500\)&\(A\) bound&Affine bound\\\midrule
\(J_2\)&100, 280, 315, 525, 1008&0.014320&0.004541\\
\(\mathrm{HS}\)&100, 176&0.015319&0.000317\\
\(\mathrm{McL}\)&275, 2025&0.007178&0.000247\\
\(\PSp_4(7)\)&400, 1176, 1225&0.004527&0.000661\\
\(U_4(3)\)&112, 126, 162, 280, 540, 567&0.018729&0.002358\\
\(U_5(2)\)&165, 176, 297&0.012792&0.002351\\
\(U_6(2)\)&672, 693, 891, 1408&0.005313&0.001130\\
\(\mathrm{P}\Omega_8^+(2)\)&120, 135, 1120, 1575&0.014716&0.004070\\\bottomrule
\end{tabular}
\end{center}
With \(D_0=14\) in \eqref{eq:cost} every cost is below \(0.01873\).
Lemmas~\ref{lem:tensor} and~\ref{lem:fibre} now exclude any term active
at \(V_0\), since
\[
                (32768/8349)\cdot13.4\cdot0.01873<0.98505 .
\]
The partition descends to \(G/V_0\in\AAc\).

In this quotient use \(a\) to remove primes above \(31\) one at a time,
and then remove \(29\) if present. In the latter step \(31\) is allowed
to remain. The resulting prime set is contained in
\[
                \{2,3,5,7,11,13,17,19,23,31\}.
\]
This is a set of ten primes. Theorem~\ref{th:A} gives the contradiction,
proving Theorem~\ref{th:B}\ref{it:order}. This last step avoids a
second computation for the terminal prime set.

\section{The degree-thirteen criterion}\label{sec:degree}
By the primitive group lists, the nonabelian factors allowed in \(\MM\)
are
\[
      A_5,\ldots,A_{13},\quad R,\quad L_2(8),L_2(11),
                     \quad M_{11},M_{12},\quad L_3(3).
\]
Each embeds in \(A_{13}\), since its action is faithful and its sign
map is trivial. The types of degree at most twelve already embed in
\(A_{12}\). Consequently all groups in \(\MM\) have exact
\(b'\)-comparison by the \(A_{13}\) check of Appendix~\ref{app:aux}.
They also have \(a^+\)-comparison with weight zero at \(A_{13}\)-steps
of index greater than \(300000\) and weight one otherwise.
For this use exact \(a\)-comparison on \(A_{12}\), parameter
monotonicity, and the two further \(a^+\) checks on \(A_{13}\) and
\(L_3(3)\). In particular no comparison on an arbitrary subgroup of a
zero-weight step is being assumed.

The last two rows of the descent table let us assume
\(\pi(G)\subseteq P(139)\). Use the residuals \(K,J,H,N,L\) as before.
Let \(\MM_{41}\) allow all nonabelian types of \(\MM\) and just the
cyclic primes in \(P(41)\). Write
\(U=G^{\MM_{41}}\), and let \(u\) be the proportion active at \(U\).
Then \(U\le L\). Refine the fixed series below \(L\) through \(U\).
This does not change any of the comparison weights on \(G/L\).

\begin{lem}\label{lem:41}
In this setting \(u\le0.0062 f\).
\end{lem}
\begin{proof}
For the blocks of \(U\) from Lemma~\ref{lem:blocks} the only tops are
\(C_p\), \(41<p\le139\), and the kernel primes are at most \(41\).
Put \(b_p=\sum_{\ell\in P(41)}\ell^{-\ord_p(\ell)}\).
For each of the indicated primes the check in \cod{degree13.py} gives
\[
          \max\{1/p,\,1/(2p)+(1-1/p)b_p\}\le1/43 .
\]
This uses only single-prime powers and hence needs no bound on \(D(\pi)\)
in the kernel pairing. Apply \eqref{eq:cost} and Lemma~\ref{lem:tensor}.
The resulting bound also holds for \(a^+\).

Let \(B_*\) denote the \(U\)-active terms with a zero-weight step in
\(G/U\). With \(D_{139}<8.98\), projection to \(G/U\) gives
\[
 u-\langle1\rangle_{B_*}
       \le W_{a^+}(P(139))u/43\le0.895u .
\]
A zero-weight step must be in \(N/U\), since \(G/N\) has no \(A_{13}\)
composition factor. Let \(\mc B_*\) be the divisibility-minimal entries
above \(300000\) among the \(A_{13}\) indices permitted by
Appendix~\ref{app:algorithm}. The nineteen entries are
\[
\begin{gathered}
300300,\ 308880,\ 343200,\ 360360,\ 386100,\ 393120,\ 400400,\\
405405,\ 411840,\ 432432,\ 450450,\ 463320,\ 480480,\\
514800,\ 540540,\ 554400,\ 579150,\ 675675,\ 831600 .
\end{gathered}
\]
Every nonabelian factor of \(G/N\) embeds in \(A_{12}\).
Exact \(a\)-comparison there gives
\[
    \langle1\rangle_{B_*}\le W_a(P(139))\delta_a(\mc B_*)f
                  \le35.243\cdot0.0000182 f .
\]
No summation over the number of zero-weight steps is needed.
Division by \(1-0.895\) gives the claimed bound.
\end{proof}

\subsection{A change in the last two coefficients}
In \(L\) all tops are cyclic of prime order \(17\le p\le139\).
Applying the same explicit pairing with kernel primes in \(P_6\)
gives cost at most \(1/17\). In \(N/L\) the only possible tops are
\(C_{13},L_3(3),A_{13}\), so \(1/12\) suffices.
The restricted \(M_1\) list now has \(L_r(M_1)<0.000557\).
In this section use the parameters
\[
            \dpv=6.893>D_{41},\quad c=0.209,\quad\eta=0.2 .
\]
In particular \(W_r(P(41))<13.445\) and \(1-W_r(P(41))/17>c\).

On the \(I_0\) terms the comparison at \(G/N\) gives
\(f-e\le W_6(f-f_z)/12+\langle1-\omega\rangle_{I_0}\).
For \(I'\) consisting of the \(L\)-active but \(U\)-inactive terms
use the \(G/L\) comparison. All their global indices have prime support
in \(P(41)\), and
\[
       e-u\le W_r(P(41)) e/17+\langle1-\omega v a\rangle_{I'}.
\]
Use \(E\) as in Section~\ref{sec:joint}, restricting \(I_1,I_2\)
to their intersections with \(I'\). Multiply the first inequality by
\(c\), add the second after rearrangement, and treat \(B\) and the
empty fibres as in \eqref{eq:joint}. We may bound the new loss directly
by \(ZL_r(M_1)f\), splitting off \(\ell_i\) with \(Z<5.96\).
Lemma~\ref{lem:41} gives
\begin{align*}
 c(1-W_6/12)(f-f_z)&+(c-\eta W_r(P(41))/17)f_z\\
          &\le E+\big(0.0062+5.96\cdot0.000557+10^{-7}\big)f .
\end{align*}
After subtraction the two coefficients exceed \(0.022379\)
and \(0.041314\), respectively. Hence \(E\ge0.022 f\).
The estimates in Sections~\ref{sec:seven} and~\ref{sec:middle}
depend only on \(G/N\), so \eqref{eq:lowf} is unchanged.

Use \eqref{eq:price} on the restricted terms with the new parameters.
The bounds for \(P_\psi(M_0)\) and \(P_\theta(M_0)\) are now
\(0.00288,0.00257\), and the largest single designated value is below
\(0.000308\). Put \(k_2=k_3=0.000308,\ k_1=k_4=0\).
As in \eqref{eq:budget},
\[
  0.022\sum_j b_jg_j\le E\le
        \sum_j(k_j+0.00288\beta_j+0.00257D_0)g_j .
\]
\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
Class&Lower coefficient&Upper coefficient\\\midrule
1&0.00046961&0.00037679\\
2&0.00111128&0.00067388\\
3&0.00147795&0.00087199\\
4&0.00419641&0.00289679\\\bottomrule
\end{tabular}
\end{center}
Thus \(g=0\) and the terminal argument of Section~\ref{sec:small}
proves Theorem~\ref{th:B}\ref{it:degree}. The computations in this
section are in \cod{compare13.py}, \cod{degree13.py} and
\cod{double13.py}.\qed

\section{Abstract finite images and profinite groups}\label{sec:pro}
The two classes \(\BB,\MM\) are closed under subgroups as well as
extensions and quotients. Intersect a subgroup with a composition
series. In the order case the prime restriction is inherited by every
section of a nonabelian step. In the degree case a nonabelian factor
of the intersection is a simple quotient of a subgroup of
\(\Sym(13)\), so use the point stabilizer argument. The cyclic steps
cause no restriction.

We need a way to control finite images that need not be continuous.
Write \(\gamma_1(X)=X,\ \gamma_{i+1}(X)=[\gamma_i(X),X]\), with
abstract commutator subgroups. A subnormal chain of length \(k\)
has \(k\) normal inclusions, allowing equality.

\begin{prop}\label{prop:abstract}
Let \(K\) be subnormal of length \(k\) in a profinite group \(P\)
and let \(F\) be a finite abstract quotient of \(K\).
There is \(U\trianglelefteq F\), nilpotent of class at most \(k+1\),
such that \(F/U\) is a quotient of a subgroup of a continuous finite
quotient of \(P\).
\end{prop}
\begin{proof}
Suppose a subnormal subgroup \(V\) of length \(t\) in a profinite group
\(C\) contains a finite symmetric set \(Y\) generating \(C\)
topologically. Then \(\gamma_{t+1}(C)\le V\).
Indeed, for every closed normal subgroup \(B\) of \(C\),
Nikolov and Segal~\cite[Theorem 1.6]{NS} show that \([B,C]\)
is closed and is a bounded product of sets \(\{[b,y]:b\in B\}\)
with \(y\in Y\). Starting with \(B=C\) and moving down the subnormal
chain, every such commutator lies in the next subgroup if \(B\) is in
the current one. This proves the assertion by induction.

Following the lifting idea of Wilson~\cite{Wilson}, let
\(\chi:K\twoheadrightarrow F\) and choose a finitely generated
abstract subgroup \(D\le K\) mapping onto \(F\).
Set \(D_0=D\cap\ker\chi,\ H'=\overline D,\ C=\overline{D_0}\).
By Schreier's lemma \(D_0\) is finitely generated. The subgroup \(C\)
is normal and open in \(H'\), since the finitely many cosets of \(D_0\)
in \(D\) give a finite closed covering on taking closures.
The subgroup \(C\cap\ker\chi\) is subnormal in \(C\) of length at
most \(k+1\) and contains a finite topological generating set.
Thus \(\gamma_{k+2}(C)\le C\cap\ker\chi\).
It follows that \(U=(D\cap C)/D_0\) has the required class bound
and \(F/U\cong H'/C\). Choose an open normal subgroup \(B\) of \(P\)
with \(B\cap H'\le C\). The subgroup \(H'B/B\) of \(P/B\) maps onto
\(H'/C\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:C}]
By Proposition~\ref{prop:abstract} and the closure properties, every
finite abstract quotient of \(K\) belongs to \(\mathfrak F\). If
\(K'\le K\) has finite index and \(B\trianglelefteq K'\) has finite
index there, take the core of \(B\) in \(K\).
Then \(K'/B\) is a quotient of a subgroup of a finite quotient of \(K\).
Apply Theorem~\ref{th:B} and the finite quotient reduction. Passing to
arbitrary quotients preserves the condition on finite images.
\end{proof}

For example, the full Cartesian product of any family of finite groups
in one of the two classes satisfies the hypothesis because each continuous
finite quotient factors through a finite subproduct. For a rooted tree
of branching at most thirteen, the root-preserving automorphism group
is the inverse limit of its images on finite levels. Successive kernels
embed in finite products of symmetric groups of degree at most thirteen.
Every continuous finite quotient factors through a finite level image.
This gives the assertion for trees and also for closed subgroups of the
automorphism group. The subnormal subgroups in the conclusion need not
be closed.

\section{Connected locally compact groups}\label{sec:connected}

The profinite argument controls the component group in a wider
application. We first need a bound on the finite images coming from the
identity component. All locally compact groups here are Hausdorff.
For this section put \(x^y=y^{-1}xy\) and \([x,y]=x^{-1}y^{-1}xy\).

\begin{theorem}\label{th:connected}
Let \(K\) be an abstract subnormal subgroup of length \(k\ge1\)
in a connected locally compact group \(G\). Every finite image of \(K\)
is nilpotent of class at most \(1+(6^k-1)/5\). If \(G\) is a connected
Lie group, the bound is \(k\). In particular \(K\) is HS.
\end{theorem}

The difficulty is uniformity over an infinite product of compact
simple Lie groups of unbounded dimension. We give the details, since
a homomorphism killing every single factor need not kill a Cartesian
product.

\subsection{Reduction to a product}
By Gleason--Yamabe~\cite[Theorem 2.E.14]{CdH}, take a compact normal
subgroup \(M\) with \(G/M\) a connected Lie group. Put \(C=M^\circ\).
Conjugation on \(C\) is inner by Iwasawa's theorem
\cite[Theorem 2]{MG}, because \(G\) is connected.
Thus \(Z(C)\le Z(G)\) and conjugation gives \(G\to C/Z(C)\),
restricting to the canonical map on \(C\).
Together with \(G\to G/M\) it gives a surjection onto
\(C/Z(C)\times G/M\), with kernel \(A=M\cap C_G(C)\).
The first factor is a Cartesian product of compact connected
centre-free simple Lie groups~\cite[Section 1.2.2]{NS}.

In fact \(A\le Z(G)\). The action of \(G\) on the totally disconnected
\(M/C\) is trivial by connectedness. Hence \([g,a]\in C\cap A=Z(C)\)
for \(a\in A\). For any continuous character \(\xi\) of \(Z(C)\), the
map \(a\mapsto\xi([g,a])\) is a homomorphism. By compactness of \(A\),
for \(g\) sufficiently near the identity its image is contained in
an arc containing no nontrivial subgroup of the circle. It is then
trivial. With \(a\) fixed, the same expression is a homomorphism in \(g\),
so is trivial everywhere. Characters separate points of a compact
abelian group, proving the claim. Restoring a central kernel adds at
most one to the nilpotency class of a finite image, by factoring out
the image of its intersection with the subnormal subgroup.

We keep a possible extra factor \(Y\) throughout. For \(K\) subnormal
in \(D\times Y\) and a homomorphism \(\chi:K\to F\) with \(F\) finite,
put
\[
 K_D=\operatorname{pr}_D K,\qquad
 Z_D=\{x\in D:(x,1)\in K,\ \chi(x,1)=1\}.
\]
The required assertion on \(D\) is
\begin{equation}\label{eq:local-nil}
                   \gamma_{s+1}(K_D)\le Z_D .
\end{equation}
In particular we do not assume \(\chi\) is defined on \(K_D\).
For a decomposition into finitely many such groups of factors, use
the largest \(s\) and multiply the finitely many supported elements
back together. We may work with covering groups of the factors, by
taking inverse images of the chain and composing \(\chi\) with the
covering map.

\para{The Lie group factor}
An abstract subgroup \(V\) of a finite-dimensional Lie group generated
by images of smooth paths in \(V\) from the identity is generated by
one-parameter subgroups. Indeed the velocities of such curves at the
identity form a vector space by multiplication and reparametrization,
invariant under \(\operatorname{Ad}(V)\), hence a Lie subalgebra by
differentiation. Every generating path is tangent to the corresponding
left-invariant distribution and lies in its connected immersed integral
subgroup. In Frobenius charts the paths are locally smooth in the leaf.
Taking products of paths whose velocities form a basis gives, by the
inverse function theorem, a neighbourhood of the identity in the leaf.
This proves the assertion. Such a subgroup has no nontrivial finite
image, since every one-parameter subgroup is divisible.

Let \(K_0=D\times Y\trianglerighteq\cdots\trianglerighteq K_k=K\).
For connected Lie \(D\), set \(V_0=D\times1\) and \(V_{j+1}=[V_j,K]\).
Inductively \(V_j\le K_j\), and \(V_j\) contains
\(\gamma_{j+1}(K_D)\times1\). Each \(V_j\) is generated by smooth
paths, since taking the commutator of a path with a fixed group element
produces such a path at the next stage. Thus \(V_k\) is killed by
\(\chi\). This proves \eqref{eq:local-nil} with \(s=k\).

\subsection{A quantitative local calculation}
For a compact connected Lie group \(D'\) with nonabelian simple
Lie algebra \(\mathfrak d\), take an invariant norm from the negative
Killing form. Write \(B_{D'}(t)=\{\exp X:\|X\|\le t\}\).
\begin{lem}\label{lem:ball}
For a fixed finite list of such groups there are \(c,t_0>0\) and
an integer \(m\) with the following property. Let \(\alpha\) be an
automorphism of a group on the list, \(A=d\alpha\) and
\(\beta=\|I-A\|_{\rm op}\). For \(0<t\le t_0\), every element of
\(B_{D'}(c\beta t^2)\) is a product of at most \(m\) terms
\[
       v\big(u\alpha(u)^{-1}\big)v^{-1},\qquad u,v\in B_{D'}(t).
\]
\end{lem}
\begin{proof}
For \(\beta>0\) put \(P=(I-A)/\beta\), \(W=\operatorname{im}P\).
For all such \(P\) and their limits,
\(W+[\mathfrak d,W]=\mathfrak d\).
Indeed \(P\) is normal, so \(W^\perp=\ker P\).
Along a convergent subsequence, either \(\beta\) stays away from
zero, or the limit of \(P\) is a nonzero derivation, by expanding
\((I-\beta P)[X,Y]=[(I-\beta P)X,(I-\beta P)Y]\).
In both cases \([\ker P,W]\subseteq W\). The algebra generated by \(W\)
is then a nonzero ideal and equals \(\mathfrak d\). A vector
orthogonal to \(W+[\mathfrak d,W]\) commutes with \(W\) by invariance,
so is zero.

Take an orthonormal basis \(E_1,\ldots,E_d\), and let
\(v_0=1,\ v_j=\exp(tE_j)\). The block operator with blocks
\(P,\operatorname{ad}(E_1)P,\ldots,\operatorname{ad}(E_d)P\)
is onto with its least singular value bounded below by compactness.
This remains true on replacing the last \(d\) blocks by
\(t^{-1}(\operatorname{Ad}(v_j)-I)P\) for small \(t\).
Consider
\[
 F(Z)=\log\prod_{j=0}^d v_j\big(\exp Z_j\exp(-AZ_j)\big)v_j^{-1}.
\]
Its differential \(T\) at zero has blocks \(\beta\operatorname{Ad}(v_j)P\).
Subtracting the zeroth block and rescaling as above yields a right
inverse \(R\) of norm at most \(C/(\beta t)\). On a fixed small ball
\(\|D^2F\|\le C'\beta\), by allowing \(A\) to range along the segment from
\(I\) to its given value and using that \(F\) is identically zero at
\(A=I\). All logarithms and derivative bounds are uniform over the
finite list. On the ball of radius \(at\), \(a\le1,\ CC'a<1/2\),
the map \(Z\mapsto R(Y-F(Z)+TZ)\) is a contraction into itself for
\(\|Y\|\le a\beta t^2/(2C)\). Its fixed point proves the result.
The case \(\beta=0\) is immediate.
\end{proof}

\para{Bounded dimensions}
Let \(D=\prod_iD_i\) with the \(D_i\) centre-free from a fixed finite
list. For \(x\in K_D\) set \(\delta_i(x)=\|I-\operatorname{Ad}(x_i)\|/2\).
For \(0\le d_i\le1\) let
\[
 V_a(d)=\{y\in D:\|I-\operatorname{Ad}(y_i)\|\le C d_i^a
                      \text{ for all }i\text{ and some }C\},\quad V_0(d)=D .
\]
Here and below the constant in a simultaneous estimate is independent
of the coordinate. These are normal subgroups, with
\([V_a,V_b]\le V_{a+b}\), by expanding the matrix difference \(AB-BA\)
after subtracting identities.

We claim \(V_{2^k-1}(\delta(x))\le Z_D\). At \(k=0\) every element of
\(D\) has roots of every order by maximal tori. At a later step
\(K\trianglelefteq N\) apply induction to \(N\) with the trivial map
and exponent \(e=2^{k-1}-1\). This places \(V_e(\delta(x))\times1\)
in \(N\). Apply Lemma~\ref{lem:ball} to conjugation by each \(x_i\)
with \(t_i=t_0\delta_i(x)^e\), taking zeroth powers to be one and
using identities at zero radius. The elements \(u,v\) assemble to
elements supported on \(D\) in \(N\). Commuting with a lift of \(x\)
and conjugating inside \(N\) gives, simultaneously, a product of balls
of radii \(c_1\delta_i(x)^{2e+1}\) in \(K\). The number of factors is
uniform, by padding with identities. Every element of the product has
a root of order \(|F|\) in the same product, so is killed by \(\chi\).
By compactness and injectivity of the adjoint representation, each
\(y_i\) has a logarithm of norm at most a uniform multiple of
\(\|I-\operatorname{Ad}(y_i)\|\). Use the differential at the identity
locally and bounded logarithms on maximal tori elsewhere.
Subdividing these logarithms by one common integer proves the claim.

For finitely many \(x_\nu\in K_D\), take \(d_i=\max_\nu\delta_i(x_\nu)\).
Partition coordinates by a maximizing \(\nu\) to see that
\(V_{2^k-1}(d)\le Z_D\). Each \(x_\nu\in V_1(d)\). Taking iterated
commutators now gives \eqref{eq:local-nil} with \(s=2^k-1\).

\subsection{Uniform estimates for the classical factors}
It remains to handle products of unbounded dimensions. Work separately
over \(\mathbb K=\RR,\mathbb C,\mathbb H\), using right spaces for
quaternions, with \(n_i\ge1024\). Let \(D_i\) be respectively
\(\SO(n_i),\SU(n_i),\Sp(n_i)\), the last the compact symplectic group.
Write \(B_i\) for the full group of linear isometries, \(B=\prod_i B_i\),
\(D=\prod_i D_i\). Then \([B,B]\le D\).
The centre of \(B_i\) consists of unit complex scalars in the complex
case and \(\{\pm I\}\) otherwise.

Let \(\sigma_j\) denote the \(j\)-th largest singular value, padded by
zeros. For nonincreasing lists \(1\ge d_i(1)\ge d_i(2)\ge\cdots\ge0\),
vanishing beyond dimension \(n_i\), put \(A\in\mc I_a(d)\), for
positive integers \(a\), if the matrix family \(A=(A_i)\) satisfies
\begin{equation}\label{eq:sv}
 \exists C\in\NN,\ C\ge1,\qquad
  \sigma_{C(j-1)+1}(A_i)\le C d_i(j)^a\qquad(i,\ j\ge1).
\end{equation}
This is an ideal of the algebra of uniformly bounded matrix families,
and \(\mc I_a\mc I_b\subseteq\mc I_{a+b}\). Indeed
\(\sigma_{p+q-1}(A+B)\le\sigma_p(A)+\sigma_q(B)\) and
\(\sigma_{p+q-1}(AB)\le\sigma_p(A)\sigma_q(B)\).
Approximate the matrices by ranks below \(p,q\), respectively, and
retain only the product of errors as the product error. This also
proves the rectangular versions, using singular value decomposition
over the three fields~\cite{Quaternion}. Take
\(p=C_1(j-1)+1,\ q=C_2(j-1)+1\) and enlarge \(C\).
Consequently the normal subgroups
\[
 B_a(d)=\{y\in B:y-z\in\mc I_a(d)\text{ for some }z\in Z(B)\},
 \qquad B_0(d)=B
\]
satisfy \([B_a(d),B_b(d)]\le B_{a+b}(d)\), by subtracting central
scalars in \(yz-zy\).

\para{Choosing the lists}
For \(x\in D\), split each coordinate space into orthogonal
\(x_i\)-invariant blocks of dimensions five to ten, grouping real
rotation planes and lines or complex or quaternionic eigenlines.
Greedily select a pair of remaining blocks maximizing
\[
            \tfrac12\min_{\lambda\in Z(B_i)}
                    \|x_i|_E-\lambda|_E\|_{\rm op}
\]
on their sum \(E\). Record the value as \(d_i(j)\), the sum as \(E_{ij}\),
remove the pair and repeat. Use a remaining single block last and pad
with zeros. The resulting list \(d(x)\) is nonincreasing.
One has \(x\in B_1(d(x))\). To see this choose a scalar minimizing the
distance on one of the original blocks removed last. Before choice \(j\)
every other remaining block can be paired with this block. By the
triangle inequality the distance to the chosen scalar on each is at
most \(6d_i(j)\), and at most \(20(j-1)\) dimensions have been removed.

Write \(q_i=\lfloor n_i/256\rfloor\). We will use just the first \(q_i\)
selected pairs. We may enlarge \(C\) in \eqref{eq:sv} to ensure
\(Cq_i\ge n_i\) for every \(i\).

\begin{lem}\label{lem:smallblocks}
Choose in each coordinate mutually orthogonal spaces of dimensions
five to twenty-five, at most one space for each \(j\le q_i\).
Let \(L_{ij}\) be the special group on this space, extended by the
identity on its orthogonal complement. For some uniform \(c_0>0\),
every simultaneous product of elements in
\(B_{L_{ij}}(c_0 d_i(j)^a)\) belongs to \([B_a(d),B]\), for \(a\ge0\).
\end{lem}
\begin{proof}
In each group \(L'\) on this finite list choose finitely many \(b_v\)
so that the images of \(I-\operatorname{Ad}(b_v)\) span its Lie algebra.
The common orthogonal complement for all choices is the centre of
the Lie algebra. The map
\[
           (Z_v)\longmapsto
       \prod_v \exp(Z_v)b_v\exp(-Z_v)b_v^{-1}
\]
therefore has a local smooth right inverse taking the identity to zero.
Each input logarithm has norm bounded by a uniform multiple of the
output logarithm norm. Assemble the inputs one position at a time.
For \(a>0\), after omitting at most \(25(j-1)\) dimensions the remaining
deviation from the identity is \(O(d_i(j)^a)\), giving \eqref{eq:sv}.
For \(a=0\) no estimate is needed. The assembled product uses a bounded
number of commutators.
\end{proof}

\subsection{Moving small rotations}
Suppose \(K\trianglelefteq N\) in a subnormal chain in \(D\times Y\)
and \(x\in K_D\). Write \(d=d(x)\). Assume
\begin{equation}\label{eq:shift-hyp}
                    [B_e(d),B]\times1\le N
\end{equation}
for an integer \(e\ge0\). We prove
\begin{equation}\label{eq:shift}
                    [B_{6e+1}(d),B]\le Z_D .
\end{equation}
The following three uses of Lemma~\ref{lem:ball} all draw their
\emph{input} balls from \eqref{eq:shift-hyp} via
Lemma~\ref{lem:smallblocks}. Thus the loss in the exponent at each
use is \(2e\), regardless of the preceding output radius.

\begin{enumerate}
\item Use the blocks \(E_{ij}\), \(j\le q_i\), preserved by \(x_i\).
Conjugation by \(x_i\) on the special group of each block has
\(\beta\gg d_i(j)\) in Lemma~\ref{lem:ball}. In these finitely many
dimensions the kernel of the action of the full isometry group on the
special Lie algebra consists precisely of the central scalars.
The differential transverse to that kernel is injective, giving the
bound near the kernel, and compactness gives the rest. Use a lift of
\(x\) in \(K\) and \(t=c_0d_i(j)^e\), decreasing \(c_0\) as needed.
Since \(K\trianglelefteq N\), we obtain inside \(K\) simultaneous balls
of radii \(c_1d_i(j)^{2e+1}\), supported on these blocks and trivial in
\(Y\). Where \(d_i(j)=0\) take only the identity.
\item In the complement of the selected blocks choose five mutually
orthogonal spaces \(A_{i1},\ldots,A_{i5}\), each split into \(q_i\)
five-dimensional blocks. This is possible since \(45q_i\le n_i\).
Choose in the preceding balls one real plane rotation of angle
\(\varepsilon d_i(j)^{2e+1}\) per block, for fixed sufficiently small
\(\varepsilon>0\). For each of the five spaces separately, adjoin its
\(j\)-th five-dimensional block to \(E_{ij}\). In dimension at most
twenty-five the rotation has adjoint deviation bounded below by a
constant times its angle, since its generator is noncentral.
Another application gives independent balls on the added blocks
alone of radii \(c_2d_i(j)^{4e+1}\).
\item Fix \(a\in\{1,\ldots,5\}\). On the five-dimensional blocks
of \(A_{ia}\) choose rotations with angles
\(\varepsilon' d_i(j)^{4e+1}\). Adjoin any mutually orthogonal target
two-planes in \(A_{ia}^\perp\), one per block.
The same argument in dimension seven now allows simultaneous
rotations on the target planes of angles
\(|\theta_{ij}|\le c_3d_i(j)^{6e+1}\).
Here a real rotation has matrix
\(\left(\begin{smallmatrix}\cos\theta&-\sin\theta\\
\sin\theta&\cos\theta\end{smallmatrix}\right)\)
in a chosen orthonormal \(\mathbb K\)-basis. These rotations lie in
\(Z_D\), since the same construction with angles divided by \(|F|\)
places their simultaneous root in \(K\).
\end{enumerate}

Put \(s=6e+1\). It follows that a direct sum of plane rotations \(W\)
with \(W-I\in\mc I_s(d)\) belongs to \(Z_D\) if the planes avoid
one fixed group \(A_{ia}\) in all coordinates. Indeed, sort by decreasing
absolute angles in \([-\pi,\pi]\). Each plane gives two singular values
\(2|\sin(\theta/2)|\ge 2|\theta|/\pi\).
With the enlarged \(C\) of \eqref{eq:sv}, partition the planes by their
positions modulo \(C\). Each batch has at most \(q_i\) planes and its
\(j\)-th angle is bounded by \(C\pi d_i(j)^s/2\). Divide the angles by
one sufficiently large common integer and use the third step.

\subsection{Eliminating the support restriction}
The group \(Z_D\) need not be normal in \(B\). The reason for reserving
five spaces is that the transformations used next will involve at most
four of them at once.

For equal-dimensional subspaces \(E,F'\), singular value decomposition
gives orthonormal bases \(u_j,v_j\) with
\(\langle u_j,v_k\rangle=\delta_{jk}\cos\theta_j\),
\(0\le\theta_j\le\pi/2\). For positive angles the vectors
\((v_j-u_j\cos\theta_j)/\sin\theta_j\) are orthonormal in \(E^\perp\).
Thus the change from \(F'\) to \(E\) is implemented by a direct sum
of plane rotations. If \(V:E\to F'\) is any linear map and \(\iota\)
the inclusion of \(E\), then
\((I-P_{F'})\iota=(I-P_{F'})(\iota-V)\).
Hence the decreasing list of sines is termwise bounded by the singular
values of \(\iota-V\). The implementing rotation minus the identity
has singular values \(2\sin(\theta_j/2)\le2\sin\theta_j\), each
twice. The same planes show that a product of two self-adjoint
involutions with negative eigenspaces of equal dimension is a direct
sum of rotations through signed double angles.

Use six blocks, the five reserved spaces and the orthogonal complement.
For \(y\in B_s(d)\) remove a central scalar so that \(y-I\in\mc I_s(d)\).
Eliminate the subdiagonal blocks column by column. For row \(b>a\)
in column \(a\) of the current matrix \(y'\), take
\(V=P_{E_a\oplus E_b}y'|_{E_a}\), using \(E_1,\ldots,E_6\)
for the six spaces in this paragraph. Extend its image in these
two blocks to a space \(F'\) of dimension \(\dim E_a\).
Rotating \(F'\) to \(E_a\) on the left kills the desired block and
leaves earlier columns unchanged there. Since \(\iota-V\) is a
compression of \(I-y'\), the rotation \(U\) has \(U-I\in\mc I_s(d)\).
The identity \(Uy'-I=U(y'-I)+(U-I)\) propagates the estimate.
An upper block triangular isometry is block diagonal. We have proved
\[
 y=W_1\cdots W_m T,\quad m\le15,\quad
 W_j-I,\ T-I\in\mc I_s(d),
\]
where \(T\) is block diagonal and each \(W_j\) is a sum of rotations
on two blocks. All operations use the same block numbers across
coordinates. Without singular value restrictions this also decomposes
any \(g\in B\) into at most eighteen two-block elements, by grouping
the final six diagonal blocks in pairs.

Every isometry on a space of dimension at least two is a product of
boundedly many self-adjoint involutions, allowing a scalar in the
complex case. Over the reals use two reflections on each rotation
plane. Over the complex numbers first remove a scalar to give determinant
one. Diagonalize and choose phases of sum zero. With \(b_j\) the
partial sums, their vector equals
\(\sum_{j<n} b_j(e_j-e_{j+1})\). Odd and even \(j\) separately give
disjoint pairs of opposite phases, and
\[
 \begin{pmatrix}z&0\\0&\bar z\end{pmatrix}
   =\begin{pmatrix}0&z\\\bar z&0\end{pmatrix}
     \begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Over the quaternions diagonalize with unit complex entries. Split
two phases as \((a,a)+(b,-b)\). Conjugating on the second coordinate
by the quaternion \(\mathbf j\) converts the equal pair to opposite
phases. A leftover coordinate may be paired with an already treated
one with additional phase zero. Eight involutions suffice in this case.

Take \(g\) supported on a fixed pair of blocks. Factor it there as
above. A local complex scalar commutes with \(T\). For each involution
\(r\), \([T,r]\) is a product of conjugate involutions, hence a sum
of rotations, supported on the pair, with deviation from the identity
in \(\mc I_s(d)\). This works also for \(T\) conjugated within the
pair. Using
\([y,g_1g_2]=[y,g_1][y^{g_1},g_2]\)
gives \([T,g]\in Z_D\).
Write \(W=\prod_j W_j\). In
\[
             [WT,g]=T^{-1}(W^{-1}W^g)T\,[T,g]
\]
each \(W_j\) or \(W_j^g\), conjugated by \(T\), uses at most four
blocks and still satisfies the required singular value bound. It
avoids at least one fixed reserve and so lies in \(Z_D\).
This proves \eqref{eq:shift} for a two-block \(g\). The commutator
identity extends the result to arbitrary \(g\), using normality of
\(B_s(d)\) in \(B\), without requiring normality of \(Z_D\).

\subsection{Combining scales}
Put \(s_k=(6^k-1)/5\). Inductively for each \(x\in K_D\),
\([B_{s_k}(d(x)),B]\le Z_D\).
At \(k=0\), \([B,B]\le D\) and the group \(D\) has roots of every
order. For the induction step apply the preceding assertion for \(N\)
with the trivial homomorphism and then \eqref{eq:shift} with
\(e=s_{k-1}\).

Take \(k\ge1,\ s=s_k\), and finitely many \(x_\nu\in K_D\).
Put \(d_i(j)=\max_\nu d_i(x_\nu,j)\), where the term on the right
denotes the \(j\)-th entry for \(x_\nu\).
A direct sum of rotations with deviation in \(\mc I_s(d(x_\nu))\)
belongs to \(Z_D\) without a support restriction. Write it as a
commutator of a signed half-angle rotation in \(B_s(d(x_\nu))\)
and the simultaneous reversal of the plane orientations.
For a direct sum with deviation in \(\mc I_s(d)\), sort the angles
and group them in consecutive batches of size \(C\) from \eqref{eq:sv}.
Assign batch \(j\) to a maximizing \(\nu\) for \(d_i(j)\).
For each \(\nu\), the assembled rotations have deviation in
\(\mc I_s(d(x_\nu))\), since the earlier batches occupy at most
\(2C(j-1)\) dimensions and all later assigned angles have size
\(O(d_i(x_\nu,j)^s)\). Multiplying the finitely many resulting elements
gives the assertion for \(d\).

For \(y\in B_s(d)\) and a self-adjoint involution \(r\), the commutator
\([y,r]\) is such a sum of rotations. The bounded factorization above
now gives \([B_s(d),B]\le Z_D\). Every \(x_\nu\) belongs to \(B_1(d)\).
Taking any \(s+1\) elements as this finite list, the first \(s\) entries
of their left-normed commutator give an element of \(B_s(d)\).
The last commutation places it in \(Z_D\).
These commutators generate \(\gamma_{s+1}(K_D)\), as required.

\begin{proof}[Completion of the proof of Theorem~\ref{th:connected}]
By the classification of compact simple Lie algebras~\cite{Lie},
the compact factors in the reduction split into a finite list of types
of bounded dimension, including the exceptional types, and at most
three products covered by the large classical groups considered above.
Pass to the indicated central covers on the latter products.
Combine \eqref{eq:local-nil} for these finitely many groups and the Lie
factor. Since \(s_k\ge2^k-1\ge k\), restoring the original central kernel
gives the bound \(1+s_k\). Finite nilpotent groups are in both classes
of Theorem~\ref{th:B}, which proves the partition assertion.
\end{proof}

\begin{cor}\label{cor:lc}
Let \(G\) be locally compact. Suppose every finite subset of
\(G/G^\circ\) lies in a profinite subgroup whose continuous finite
quotients all belong to one fixed class \(\mathfrak F\) of
Theorem~\ref{th:C}. Then the conclusions of Theorem~\ref{th:C} hold
for \(G\).
\end{cor}
\begin{proof}
In a finite image of an abstract subnormal subgroup \(K\),
the image of \(K\cap G^\circ\) is nilpotent.
The quotient is a finite image of the projection of \(K\) into
\(G/G^\circ\). Lift generators for this image and choose the specified
profinite subgroup containing them. Its intersection with the projection
is subnormal in it and still maps onto the finite image.
Apply Proposition~\ref{prop:abstract}, extension closure and the core
argument of Theorem~\ref{th:C}.
\end{proof}

\section{Linear composition factors and a packing bound}\label{sec:linear}

The preceding results limit the set of group primes or restrict all
nonabelian factors to a finite list. A different use of stepwise
incompatibility gives an infinite family of nonabelian factors, with a
restriction on the \emph{cyclic} factors. We include the argument
because it gives a quantitative result even in the absence of a cover.
For related multiplicative bounds on composition series see
Petkov~\cite{Petkov}.

Put \(\Pi=\{2,3,5,7,13,31\}\) and
\(\Sigma=\Pi\cup\Lambda\), where \(\Lambda\) is disjoint from \(\Pi\)
and \(\sum_{\ell\in\Lambda}1/\ell\le1/128\).
A packing is a finite disjoint family of left cosets of proper
finite-index subgroups. Write \(\calT\) for the set of indices of a
packing, counting each distinct integer once. For sets of positive
integers use \(UV=\{uv:u\in U,v\in V\}\),
\(w(U)=\sum_{u\in U}1/u\), and let \(\mc S(P)\) denote the monoid
of \(P\)-smooth positive integers.

\begin{theorem}\label{th:linear}
Suppose every nonabelian composition factor of a finite group \(G\)
is isomorphic to \(\PSL_n(q)\) with \(n\ge3\), and all cyclic composition
factors have order in \(\Sigma\). Then \(G\) is HS.
For every unital associative ring \(A\) and \(n\ge3\), packings in the
elementary group \(E_n(A)\) or the Steinberg group \(\St_n(A)\) satisfy
\[
                         w(\calT)<0.97 .
\]
In particular the same bound holds for the covered proportion when the
indices are distinct.
\end{theorem}

\subsection{The perfect sections}
Let \(\mc L_\Sigma\) consist of finite groups with a subnormal series
whose nontrivial sections \(T\) are perfect and fit into
\begin{equation}\label{eq:linear}
 1\longrightarrow P\longrightarrow T\longrightarrow
             \SL_n(q)/C\longrightarrow1,\qquad n\ge3,\ q=p^f ,
\end{equation}
where \(C\) is central and \(P\) is either a \(p\)-group or a solvable
group supported on \(\Sigma\). Each nontrivial quotient of such a section
is again of this form. Indeed the surviving image of \(P\) has the same
restriction and a nontrivial quotient of the perfect central cover
\(\SL_n(q)\) is a central quotient. A solvable perfect quotient is trivial.

\begin{prop}\label{prop:linearbound}
For a packing in a group in \(\mc L_\Sigma\),
\[
           w(\calT\mc S(\Sigma))<1 .
\]
For \(\Lambda=\varnothing\) the bound is \(0.991\).
If every kernel in \eqref{eq:linear} is a defining-characteristic
\(p\)-group, the unsaturated sum \(w(\calT)\) is less than \(0.97\).
\end{prop}

\begin{proof}
Fix a presentation of each section and group the steps in the six
classes below. Letters used for these classes are local to this proof.
\begin{center}\small
\begin{tabular}{@{}clcl@{}}\toprule
Class&Parameters&Class&Parameters\\\midrule
\(A\)&\((3,2)\)&\(R\)&remaining characteristic two\\
\(B\)&\((4,2)\)&\(Y\)&characteristic three\\
\(D\)&\((3,4)\)&\(Z\)&characteristic at least five\\\bottomrule
\end{tabular}
\end{center}
The support of a term is the set of classes where its actual step
index is proper at some step. Supports intersect pairwise by
Section~\ref{sec:basic}. If a term has just one class and is of
prime-power index, every other term has its local product in that
class divisible by the same prime.

\para{Arithmetic lists}
Take \(\Lambda=\varnothing\) first and write \(M=\mc S(\Pi)\).
The numerical inputs, with their derivation in Appendix~\ref{app:linear},
are as follows. The three small classes supply integers from
\begin{align*}
 B_A&=\{7,8,21,24\},\\
 B_B&=\{8,15,28,35,105,168,315,360,1008\},\\
 B_D&=\{16,21,56,63,105,120,189,280,315,360,864,945,1080\}.
\end{align*}
Add the powers \(E_i\) in Table~\ref{tab:cross}, with the two
indicated omissions, to obtain \(V_i=B_i\cup E_i\) for \(i=A,B,D\).
Each used small class supplies at least one such divisor, with the
rest of that class absorbed by \(M\). If a defining-characteristic
kernel is used exclusively, the index at a small step is in
\(B_i\mc S(\{2\})\).

For each large class \(i\in\{R,Y,Z\}\), the contribution to the sum
of reciprocals of products, up to factors absorbed by \(M\), is at
most \(1+b_i'\) if optional, and at most \(u_i=c_i'+(1+b_i')w(E_i)\)
if required. In the latter bound the second term accounts for a
cross-characteristic divisor in the absence of a required basic
generator. The constants are
\[
 \begin{array}{c|ccc}
 i&R&Y&Z\\\hline
 c_i'&0.147&0.177&0.119\\
 b_i'&0.052&0.013&0.059
 \end{array}
\]
Put \(B_*=\prod_{i=R,Y,Z}(1+b_i')\).
Then \(D(\Pi)=2821/576\) and \(D(\Pi)B_*<5.6\).
For \(F\subset M\) write \(C(F)=w(FM)=D(\Pi)\delta(F)\),
by exact valuations. We use \(w(UV)\le w(U)w(V)\).

\para{Singleton supports}
A term supported on \(i\) alone will be called pure of type \(i\).
If one exists, every term uses \(i\). In a small class which must
supply an even product, replace \(V\) by
\(V^{(2)}=\{\lcm(v,2):v\in V\}\).
The following bounds are checked in \cod{verify\_274.py}.
\begin{center}\small
\begin{tabular}{@{}llr@{}}\toprule
Case&Bound for \(w(\calT M)\)&Upper value\\\midrule
Pure \(A\), a power of seven&\(D(\Pi)B_*/7\)&0.789594\\
Pure \(A\), a power of two&\(B_*C(V_A^{(2)})\)&0.990353\\
Pure \(A\), neither power&\(B_*C(V_A)-s_A\)&0.979043\\
Pure \(B\), a power of two&\(B_*C(V_B^{(2)})\)&0.950280\\
Pure \(B\), no such power&\(B_*C(V_B)-s_B\)&0.972553\\
Pure \(D\)&\(B_*C(V_D)\)&0.652672\\
Pure \(i=R,Y,Z\)&\(D(\Pi)B_*u_i/(1+b_i')\)&0.971557\\\bottomrule
\end{tabular}
\end{center}
Here
\[
       s_B=1/8+1/16+1/32,\qquad s_A=s_B+1/7+1/49+1/35 .
\]
To justify the subtractions, the only class with a possible index
below eight is \(A\), whose least index is seven. Once a pure \(A\)
term occurs, an index below \(56\) can use only \(A\). With the
specified powers absent, \(8,16,32,7,49\) have no divisor occurring
as an index. Also if \(24\) and \(35\) were both in \(\calT M\), their
only possible proper index divisors, eight and seven respectively,
have been excluded. They would both be actual indices, contradicting
coprimality. Subtract at least \(\min(1/24,1/35)\) more. Similarly
exclude \(8,16,32\) in the second pure \(B\) case. Each subtracted
number is in the original arithmetic envelope.

\para{No singleton}
Enlarge the supports to a maximal intersecting family \(\mc F\)
without singletons. It contains all five-element sets and the full
set, is upward closed and takes one set from each complementary pair.
For \(S\subseteq\{A,B,D\}\), put \(V_S=\prod_{i\in S}V_i\), with
empty product \(\{1\}\). Grouping by the large classes occurring gives
\begin{equation}\label{eq:sixsupport}
 w(\calT M)\le\sum_{T\subseteq\{R,Y,Z\}}\left(\prod_{i\in T}u_i\right)
     C\left(\bigcup_{\substack{S\subseteq\{A,B,D\}\\S\cup T\in\mc F}}V_S\right).
\end{equation}
The six labels refer to actual step indices. Small-class factors
introduced by recursion inside another class are absorbed in \(M\)
and never used to infer a support. Enumeration of the 31 nontrivial
complementary pairs gives 2640 families and maximum below \(0.901210\).
One maximizing family is generated by \(AB,AD,AR,AY,AZ,BDRYZ\),
writing concatenation for union. This proves the \(0.991\) bound.

\para{Defining-characteristic kernels}
To bound the unsaturated sum, in the second and third pure \(A\) rows
also subtract \(1/40\). The integer \(40<56\) cannot be a single
\(B_A\) entry times a power of two, and two \(A\)-steps give at least
\(49\). In the pure \(B\) row without a power of two subtract \(1/24\)
for the same reason. These numbers were available in the saturated
bounds. In the pure \(Y\) row replace \(u_Y\) by \(c_Y'\).
The largest remaining bound is less than \(0.965752\).

\para{Additional primes}
Let \(\Lambda\) now be nonempty. By the geometric series bound,
\(w(\mc S(\Lambda))\le128/127\). In the affine case of
Appendix~\ref{app:linear}, a new prime \(\ell\in\Lambda\) as the
characteristic of the regular group contributes at least \(\ell^2\),
since \(\GL_1(\ell)\) is abelian. Mark these exceptional terms.
The sum for all exceptional terms, after retaining one such square
and absorbing the remaining extra powers, is at most
\[
       \frac{128}{127}\,D(\Pi)B_*\sum_{\ell\in\Lambda}\ell^{-2}
                \le\frac{128}{127}\frac{5.6}{128^2}.
\]
For nonexceptional terms use their actual supports as above and
absorb any extra multipliers at the end. A pure prime power used for
the two or seven restriction is unaffected. All subtraction tests
concern integers below \(56\), whereas every new prime is at least
\(131\). The subtractions must be made \emph{after} multiplying
the unrestricted envelopes by \(128/127\), since peeling off an extra
prime could reintroduce an omitted small number. The two subtraction
rows, including the exceptional error, are below \(0.990329,0.982278\).
The rest are bounded by \((128/127)(0.991+5.6/128^2)<1\).
\end{proof}

\subsection{Lifting over a solvable quotient}
Let \(Q\) be a finite solvable group supported on \(\Sigma\),
\(Y_i\) cosets in \(Q\) of indices \(h_i\), and \(a_i\) arbitrary
positive integers. Write \(M=\mc S(\Sigma)\). Then
\begin{equation}\label{eq:linlift}
 w\left(\bigcup_i h_i a_iM\right)
       \le\ee_{x\in Q}w\left(\bigcup_{i:x\in Y_i}a_i M\right).
\end{equation}
For prime order \(r\) let \(U\) be the union of the sets \(a_iM\)
for whole-group terms and \(V_x\) the union for point terms at \(x\).
Since \(rU\subseteq U\), the left side is at most
\(w(U)+r^{-1}\sum_x w(V_x\setminus U)\), as required.
For an extension, first apply the quotient version with the relative
index times \(a_i\), then the kernel version above each point, using
\eqref{eq:factor}. This proves the assertion by a composition series.

If \(N\trianglelefteq G\) belongs to \(\mc L_\Sigma\) with such a
quotient \(Q\), apply \eqref{eq:linlift} to the active terms, using
their \(N\)-indices as \(a_i\). In a distinct-index partition their
proportion is at most the left side. In every active fibre the right
integrand is strictly below one by Proposition~\ref{prop:linearbound}.
Hence no fibre is active. The partition descends to the solvable
quotient, covered by Theorem~\ref{th:B}.

In the finite assertion of Theorem~\ref{th:linear} take \(N\) to be the
solvable residual. Equivalently it is the residual for solvable
\(\Sigma\)-groups, since the cyclic factors have orders in \(\Sigma\).
Its blocks in Lemma~\ref{lem:blocks} are perfect, with solvable
\(\Sigma\)-kernels and the required simple tops.
Thus \(N\in\mc L_\Sigma\), proving that assertion.

\subsection{Finite images over arbitrary rings}\label{sec:rings}
For this subsection use the convention \([x,y]=xyx^{-1}y^{-1}\).
The Steinberg group is generated by the \(x_{ij}(a)\), \(i\ne j\),
with the additive root-group relations, commutation for independent
roots (\(i\ne l,\ j\ne k\) for \(ij,kl\)), and
\([x_{ij}(a),x_{jk}(b)]=x_{ik}(ab)\) for distinct \(i,j,k\).
It is perfect and maps onto the elementary group. For a finite quotient,
intersect the additive kernels of all the root parametrizations.
The intersection is of finite index in the additive group of the ring
and is a two-sided ideal by the commutator relation. The finite image
therefore factors through \(\St_n(B)\) for a finite ring \(B\).

We use the stability theorem of Suslin and Tulenbaev~\cite{ST}
in the form of~\cite[III, Remark 5.5.2]{Weibel}.
A nonzero finite ring has stable rank one. Indeed modulo its Jacobson
radical it is a product of matrix rings over finite fields.
In one matrix ring \(aB+bB=B\) means that the images of \(a,b\)
span the whole space. Choose a complement \(W\) of \(\operatorname{im} a\) inside the full space with \(W\subseteq\operatorname{im} b\).
Choose \(c\) zero on a complement of \(\ker a\) and such that \(bc\) maps \(\ker a\) isomorphically onto \(W\). Then \(a+bc\) is invertible,
and we can lift this choice modulo the radical.
Hence \(K_2(n,B)\to K_2(B)\) is an isomorphism for \(n\ge3\).
The stable kernel is central, so the unstable one is central by
injectivity. For \(B=M_t(\FF_q)\) it is trivial by Morita invariance
and \(K_2(\FF_q)=0\)~\cite[III, Theorem 5.2.1 and Corollaries
5.6.1 and 6.1.1]{Weibel}.

Steinberg groups preserve finite direct products of rings. Roots from
distinct components commute, including opposite roots by writing one
as a commutator through a third index. The additive relations and the
coordinate projections give the assertion. Decompose \(B\) by the
primary parts of its additive group, which are mutually annihilating
unital factors. We may therefore assume it has additive \(p\)-power
order. Write \(J_B\) for the radical. The kernel of
\(\St_n(B)\to\St_n(B/J_B)\) is normally generated by the roots with
parameters in \(J_B\). Its elementary image is contained in the finite
\(p\)-group \(1+M_n(J_B)\). The kernel is thus nilpotent, by centrality
above, and every finite image of it is a \(p\)-group since it is
generated by \(p\)-elements. By Artin--Wedderburn and Wedderburn's
finite division ring theorem,
\[
      B/J_B=\prod_jM_{t_j}(\FF_{q_j}),\qquad
      \St_n(B/J_B)\cong\prod_j\SL_{nt_j}(q_j),
\]
with \(q_j\) powers of \(p\). Off-block matrix units come from elementary
block operations and within-block off-diagonal units from commutators
through a different block.

Let \(F\) be a finite image, and \(P\) the image of the radical kernel.
In \(F/P\) each surviving special linear factor has image a central
quotient of that factor. In its inverse image in \(F\) take the stable
term of the derived series. This is a perfect normal subgroup of \(F\)
surjecting onto the factor image, with \(p\)-kernel. The product of
these subgroups is \(F\), since its quotient is a perfect \(p\)-group.
Multiplying them in sequence gives sections that are quotients of the
groups just described. The same argument joins the images of the
different primary components. We have obtained a series with only
defining-characteristic kernels. Apply the finite quotient reduction
and Proposition~\ref{prop:linearbound} to finish
Theorem~\ref{th:linear}.\qed

\subsection{Cartesian products with no rank bound}
The last conclusion has a useful uniform version.
\begin{cor}\label{cor:linearproduct}
Let \(A_i\) be unital rings and suppose
\(E_3(A_i)=(U_3L_3)^k\) with a single \(k\), where \(U_m,L_m\)
here denote upper and lower unitriangular groups. For arbitrary
\(n_i\ge3\), every packing in \(\prod_i E_{n_i}(A_i)\) has
\(w(\calT)<0.97\). In particular this holds for products of
\(\SL_{n_i}(\ZZ)\). The groups \(\prod_i\GL_{n_i}(\ZZ)\) are HS.
\end{cor}
\begin{proof}
By the rank reduction of Tavgen', as used in~\cite{KPV}, the same
unitriangular factorization holds for every \(m\ge3\).
Indeed, split each triangular factor into its upper left
\((m-1)\)-block and the last row or column additions. Moving the former
to the left preserves the full sets of additions because \(E_{m-1}\)
normalizes them. Induction gives left invariance under that copy of
\(E_{m-1}\). Similarly we get left invariance under the lower right
copy. The two copies generate \(E_m\) by the root commutator relation.
For fixed \(m\) it follows that
\(\prod_i E_m(A_i)=E_m(\prod_i A_i)\), by factoring triangular
matrices in a fixed order of roots. This settles bounded ranks.

For a finite image \(Q\) choose \(r>2^{|Q|}\). Restrict to the entire
subproduct with \(n_i\ge6r\). In each coordinate take \(r\) disjoint
sets of \(\lfloor n_i/r\rfloor\) letters. The corresponding \(r\)
full products of elementary subgroups commute pairwise and are conjugate
using signed permutations. Two images must coincide, so all are abelian.
It follows by simultaneous conjugation that the derived group of any
such product, with at most \(\lfloor n_i/r\rfloor\) letters per
coordinate, is killed.

Partition each coordinate into \(6r\) consecutive blocks differing in
size by at most one. With \(m_i=\lceil n_i/(6r)\rceil\) we have
\(3m_i\le\lfloor n_i/r\rfloor\). An upper unitriangular matrix splits
into block diagonal terms and a bounded number, depending only on \(r\),
of rectangular additions by eliminating successive block superdiagonals.
Each addition is a commutator through at most \(m_i\) auxiliary
coordinates disjoint from its two blocks, by factoring its rectangular
matrix through that space.
Inside one diagonal block first remove the odd and even positions of
the first superdiagonal in two such additions. The remaining matrix
\(S\) has zero first superdiagonal and is one commutator.
For \(J=I+\sum_a e_{a,a+1}\) solve \(JV=SVJ\) with \(V\) upper
unitriangular. At \(b-a\ge2\) the equation is
\[
           V_{a+1,b}-V_{a,b-1}=((S-I)VJ)_{ab}.
\]
The right side uses only distances at most \(b-a-2\) from the diagonal.
Solve successive differences on the next superdiagonal. The lower
triangular argument follows by reversing the coordinates.
The lengths are uniform, so these factorizations assemble in the
full product. Consequently all high-rank coordinates together have
trivial image in \(Q\).
The finite image is therefore obtained from the bounded-rank part,
and the finite-image argument above applies.

For the integers use bounded elementary generation in rank three
\cite{CK} and ordinary elimination. The determinant quotient in the
general linear case is abelian of exponent two, so use
\eqref{eq:linlift} in each finite image.
\end{proof}

\appendix
\section{Group data for the probability estimates}\label{app:inputs}

\subsection{Small degrees}
A maximal subgroup of a nonabelian simple group gives a faithful
primitive action. We use the socle records for degrees \(2\) to \(2499\)
from the GAP library PrimGrp~\cite{Prim}. We may include degrees
arising from a larger almost simple group with that socle. The socle
is transitive and all its proper point stabilizers have index at least
its least degree. Taking the minimum therefore still gives \(m(S)\)
whenever \(m(S)<2500\). Keep only degrees minimal under divisibility.
The input has 3896 records. After identifying the low-degree
isomorphisms, omitting \(A_5,A_6\) and computing \(A_n\) with
\(n\ge23\) separately, \cod{hs\_tables.py} has 74 rows of minimum
below \(111\). The types with minimum below \(13\) are precisely the
nonabelian types in \(\DD\) except \(\PSp_4(3)\), with \(A_5,A_6\)
restored. Those with minimum below eight are \(A_5,A_6,R,A_7\).

For \(R\) the possible proper orders are
\(1,2,3,4,6,7,8,12,21,24\).
Use the least degree seven, Lagrange's theorem and the Sylow
seven-normalizer of order \(21\). An order-twenty-four stabilizer
in any seven-point action fixes a vector or plane as in
Section~\ref{sec:seven}, so equals the corresponding stabilizer.
The \(n\)-point image of \(A_n\) is the unique index-two subgroup of
\(\Sym(n)\). The alternating groups here have outer automorphism
group of order two except \(A_6\), where it is four. The orders for
\(R,L_2(8),L_2(11),M_{11},M_{12},\PSp_4(3),L_2(13),L_3(3)\)
are respectively \(2,3,2,1,2,2,2,2\)~\cite{Atlas}.
In particular all the kernel classes in Section~\ref{sec:chain}
contain the composition factors of the relevant outer groups.

\subsection{Large degrees in Theorem~\ref{th:A}}
Put \(m=m(S)\ge111,\ u=\max(2500,m),\ n_0=|S|\).
Only nonalternating groups occur here. Of the 438 types of minimum
in \([111,2499]\), 406 have a single retained primitive degree, costing
at most \(1/111\). For the other 32, the maximum \(r\)-hit probability
of the retained list is below \(0.02005\), as checked from
\cod{MULTIPLE} in \cod{hs\_tables.py}.

The remaining maximal subgroups have index at least \(u\). For distinct
orders \(b\) with \(b^3<n_0\), the bound \(b\le\min(n_0^{1/3},n_0/u)\) gives
\[
 \sum b/n_0\le\tfrac12\min(n_0^{-1/3},n_0/u^2)+1/(2u)
        \le1/(2\sqrt u)+1/(2u)\le0.0102 .
\]
For \(b^3\ge n_0\), put \(z=\log_2 u\). We record how we bound the
number of distinct orders.
\begin{itemize}
\item For sporadic groups and the Tits group use at most 43
\cite[Table 1]{GM}. For exceptional groups use
\(C+\log_2\log_2 q\) with \(q\le m,\ C\le50\), except for \(E_8\)
where \(C=166,\ m\ge 2^{20}\)~\cite[Table 5 and its proof]{GM}.
\item For classical groups take the parameters of
\cite[Lemmas 4.2, 4.5 and Table 2]{GM}, so \(n\le z+2,\ q\le u\).
For geometric subgroups the number of isomorphism types is at most
\[
           3n/2+4\tau(n)+\omega(n)+\log_2\log_2 q+3\log_2 n+8 ,
\]
where \(\omega(n)\) counts distinct primes. For each ambient group,
\cite[Theorem 4 and Table 7]{AB} adds at most twelve large
nongeometric orders.
\end{itemize}
When \(u<4096\) we have \(n\le13,\tau(n)\le6,\omega(n)\le2\),
so 82 suffices. For \(u\ge4096\) use
\(\tau(n),\omega(n)\le2\sqrt n\) and \(3\log_2 n\le4\sqrt n\) to get
at most \(11z\). The latter bound follows already at \(z=12\) and the
upper expression divided by \(z\) decreases thereafter.
Since \(132/4096<82/2500\), the total bound on the projection is
\[
             A\le0.02005+0.0102+82/2500=0.06305 .
\]
For the affine contribution the perfect linear quotient acts
nontrivially on projective points. Hence \(m\le(\ell^a-1)/(\ell-1)\)
and \(b\le\sum_{\ell\in P_6}1/((\ell-1)m)<0.02\).

\section{Finite union comparisons}\label{app:algorithm}

We describe the certificates for Proposition~\ref{prop:weights}.
The arguments below specify the exhaustive calculations independently
of programming language. Each weight used here depends only on the
subgroup order. Keep one coset of each order, since this preserves
the target and can only decrease the actual union. A whole-group term
is immediate.

\subsection{Columns and weights}
For a group of order \(n\) and a set \(T\) of subgroup orders put
\[
 \odd(s)=s/2^{v_2(s)},\qquad
 \varphi_\xi(d)=\frac d{h_\xi(d)}
            \prod_{p\mid d}(1-\xi_p/p)\quad(d\text{ odd}).
\]
The unweighted target in numbers of group elements is
\begin{equation}\label{eq:volume}
 \Phi_\xi(T)=n\,\delta_\xi(\{n/s:s\in T\})
       =\sum_{d\ {\rm odd}}\varphi_\xi(d)
                   \max_{\substack{s\in T\\d\mid s}}h_\xi(s).
\end{equation}
A row for \(s\) covers each odd divisor column of width
\(\varphi_\xi(d)\) to height \(h_\xi(s)\). Its area is \(s\) by
geometric summation. For an intersection of rows the column sum is
over divisors of the greatest common odd part and the height is the
least of the heights. This equals \(n\) times the probability of
simultaneously hitting all corresponding indices. Inclusion-exclusion
gives \eqref{eq:volume}.

For weights \(w_s\) the required integer lower bound is
\[
       F(T)=\left\lceil\int_0^1
           \Phi_\xi(\{s\in T:w_s\ge t\})\,dt\right\rceil .
\]
Cut only at distinct weights. A row can be discarded if its odd
part divides that of another row of at least its height and weight.
It suffices to check antichains. Process rows in order of decreasing
height, breaking ties by decreasing odd part. At each weight level
record the occupied odd divisor columns. The added area comes only
from previously unoccupied columns. A row is dominated if its own odd
part column is occupied at its highest applicable weight level.
For every suffix, precompute the greatest possible remaining height
per column. Prune when the current lower bound already covers the
current area plus this maximum possible addition. Allowing all rows in
the suffix at every level is safe.

\subsection{Insertion bounds}
Use \(\gcd(s,t)\) as a cap on a pairwise intersection. For selected
groups we improve this using the subgroup lattices of Connor and
Leemans~\cite{CL}. For each order \(s\) take the union of all classes
reachable from a class of order \(s\) by downward paths, including
zero-length paths. The maximum order in the intersection of the two
reachable sets is a cap, since nonempty coset intersections are
translates of subgroup intersections. For the input audit, class sizes
times incidence multiplicities must agree in both directions of each
covering relation.

When inserting a coset \(X\) of size \(s\) into a family \(Y_i\),
write \(a_i\) for its intersection caps. The gain is at least
\((s-\sum_i a_i)_+\). For a stronger bound use as vertices just
those \(i\) for which \(a_i=\gcd(s,|Y_i|)\). Join \(i,j\)
if \(s/a_i,s/a_j\) are coprime, giving the edge weight
\(c_{ij}=a_i a_j/s\). Choose a forest \(F_0\) by adding edges in
decreasing weight without forming cycles. We may subtract from the
sum of caps the quantity
\begin{equation}\label{eq:forest}
 \min_{U}\left(\sum_{i\in U}\lceil a_i/2\rceil+
          \sum_{ij\in F_0,\ i,j\notin U}c_{ij}\right).
\end{equation}
Indeed take \(U\) to be the unsaturated vertices. Each loses at
least half its cap by divisibility. If both endpoints are saturated,
the two intersections within \(X\) have coprime indices and intersect
in exactly \(c_{ij}\) elements. A point in \(k>0\) intersections is
charged on at most \(k-1\) forest edges. This proves the bound.
On a rooted tree the minima for keeping or dropping vertex \(i\) are
\[
 f_i=\sum_j\min(f_j+c_{ij},g_j),\qquad
 g_i=\lceil a_i/2\rceil+\sum_j\min(f_j,g_j),
\]
summing over children. Add the smaller root values.

Let \(\Delta(s,V)\) be the resulting gain on inserting \(s\) into
\(V\). In a smallest counterexample every proper subfamily already
attains its target. For such a subfamily use
\[
 R(V)=\max\left(F(V),\max_{s\in V}
             \{R(V\setminus\{s\})+\Delta(s,V\setminus\{s\})\}\right),
 \qquad R(\varnothing)=0.
\]
For the full family use only the insertion alternatives, never its
unproved target. Simple greedy orders are tried before the recursion.
Any order giving enough gain is a certificate.

\subsection{Which groups are checked}
Exact comparison on \(A_6\) suffices for \(G/K\) since \(A_5\le A_6\).
For \(G/H\) use monotonicity for \(A_6\), and check \(R\) and \(A_7\).
For \(R\) the transformed orders \(s\,2^{v_7(s)}\) have 32 nonempty
divisibility antichains. For each, the maximum over subfamilies of
the sum of sizes minus the sum of pairwise gcds reaches the target.
For \(r\), exact comparison on \(A_8\) covers \(A_5,A_6,A_7,R\).
The seven checks in the first panel of Table~\ref{tab:enumerate} use
\cod{weighted.cpp}, with lattice caps on the first five rows. The
remaining five small-group calculations requiring actual positions
are given in Appendix~\ref{app:geometry}.

\begin{table}[htbp]\centering\small
\caption{Searches for the two lists and the new exact comparisons.
The order column counts retained positive-weight proper orders.
The final column counts calls to the full insertion recursion.}
\label{tab:enumerate}
\begin{tabular}{@{}lrrrr@{}}\toprule
Group&Orders&Nodes&Suffix cuts&Recursions\\\midrule
\(A_9\)&58&32811&20215&0\\
\(A_{10}\)&88&1057691&695049&47\\
\(A_{11}\)&71&4833971&679296&3\\
\(A_{12}\)&70&16827063&10327017&0\\
\(M_{12}\)&38&4902&1057&11\\
\(\PSp_4(3)\)&38&3211&757&0\\
\(\PSL_2(8)\)&11&54&1&0\\\midrule
\(\PSL_2(13)\)&12&96&3&0\\
\(\PSL_3(3)\)&22&277&18&0\\
\(A_{13}\)&35&6956&1662&5\\
\(A_{14}\)&41&157607&58383&16\\
\(A_{15}\)&25&1442&526&5\\
\(A_{16}\)&30&73520&33334&28\\\bottomrule
\end{tabular}
\end{table}

The second panel uses gcd caps and arbitrary-precision integers
in \cod{extra.py}. For the two projective groups take the orders
in~\cite{CL}. For alternating groups define candidate orders \(B_n\)
including the whole order. Start with \(B_1=B_2=\{1\}\), all divisors
for \(A_3,A_4\), \(B_5=\{1,2,3,4,5,6,10,12,60\}\), and
the orders in~\cite{CL} for \(6\le n\le12\).
For \(13\le n\le16\) retain divisors of \(n!/2\) from the following lists,
as well as the whole order.
\begin{enumerate}
\item Include \(B_{n-1}\) for a fixed point. For an invariant
\(i\)-set with \(2\le i\le n/2\), include \(xy,2xy\) with
\(x\in B_i,\ y\in B_{n-i}\). The kernel on the complement lies in
\(A_i\), and the even permutations in the image have index at most two.
\item For an imprimitive transitive subgroup include every divisor of
\((i!)^{n/i}(n/i)!/2\) for \(1<i<n,\ i\mid n\).
\item For primitive proper subgroups, the right column lists multiples of the possible orders.
\[
\begin{array}{c|l|l}
 n&\text{possible socles}&\text{order multiples}\\\hline
13&C_{13}, L_3(3)&156,\ 11232\\
14&L_2(13)&2184\\
15&A_7,A_6,A_8&5040,\ 1440,\ 40320\\
16&C_2^4&322560
\end{array}
\]
Use the socles in~\cite{Prim} and the corresponding affine or
automorphism group orders.
\end{enumerate}
The four sets have \(255,526,653,939\) members.
A smallest actual counterexample would supply one of the retained
families. The calculation does not require every candidate order to
occur. The combined list \(M_1\) has 1245 different positive-loss
indices, including all the discarded large-index possibilities.

\section{Search over actual cosets}\label{app:geometry}
The program \cod{geometry.py} implements the following version of the
position search of~\cite[Section 4]{Uyar}.
\begin{center}\small
\begin{tabular}{@{}lcrrrrr@{}}\toprule
Group&Test&Proper subgroups&Classes&Antichains&Survivors&Direct\\\midrule
\(A_6\)&\(\theta\)&500&21&91&6&0\\
\(A_7\)&\(\psi\)&3785&39&350&218&20\\
\(A_8\)&\(r\)&48336&136&5652&93&0\\
\(\PSL_2(11)\)&\(r\)&619&15&70&3&0\\
\(M_{11}\)&\(r\)&8650&38&683&14&0\\\bottomrule
\end{tabular}
\end{center}
Here survivors are intersection tables sent to the position search,
and direct counts those using the second normalization below.

Use even permutations for the alternating groups and determinant-one
matrices on the projective line for \(\PSL_2(11)\), identifying duplicate
permutations. For \(M_{11}\) take the degree-eleven generators~\cite{Wolfram}
\[
             (2\ 10)(4\ 11)(5\ 7)(8\ 9),\qquad
             (1\ 4\ 3\ 8)(2\ 5\ 6\ 9).
\]
Permutations are numbered lexicographically by their image lists,
starting at zero. The generator files give representatives. Some of the exploratory searches for these generators used adaptations of the programs accompanying~\cite{Uyar}. Generate each
subgroup and close under conjugation, removing duplicates.
The totals by order agree with the sums of class lengths in~\cite{CL}.
For a cap on \(|H\cap K|\) conjugate one subgroup to a representative
and range the other over its order. Pairs alone always attain the target,
since the test is bounded above by ordinary density and actual
intersection is at most the gcd.

\subsection{Intersection tables}
For a smallest failing family \(T\) let \(s_i\) be its sizes and
\(d_{ij}\) the pairwise intersection sizes. A positive \(d_{ij}\)
divides \(\gcd(s_i,s_j)\) and cannot exceed the computed cap.
On any proper subfamily \(V\) use
\[
       L(V)=\max\left\{F(V),\ \sum_{i\in V}s_i-
                    \sum_{\{i,j\}\subset V}d_{ij}\right\}.
\]
Use caps for unknown intersections. A split \(T=V\sqcup W\) into
nonempty parts requires overlap at least
\begin{equation}\label{eq:cut}
                         L(V)+L(W)-F(T)+1.
\end{equation}
The sum of crossing caps is an upper bound. Its excess over
\eqref{eq:cut} bounds how far any one crossing intersection can
fall below its cap. Enumerate the remaining tables over the domains for \(d_{ij}\) determined by these tests. Reject whenever a proper subfamily
or the two-term inclusion-exclusion bound already reaches the target.

For a triple with positive intersections \(x=d_{ij},y=d_{ik},z=d_{jk}\),
\[
          \max(xy/s_i,xz/s_j,yz/s_k)\le \gcd(x,y,z).
\]
Indeed the intersection of the three underlying subgroups has order
at least each indicated quotient, by the product formula inside
each subgroup, and divides all three pairwise orders. This argument
does not require a common point of the three cosets.
When \(x,y>0\) and \(s_i/x,s_i/y\) are coprime, the actual triple
intersection has size \(xy/s_i\). It forces \(z>0\), divides all
the pair sizes and must agree with every other forced value.

For each split make the crossing pairs vertices. Each forced nonempty
triple meeting both sides joins its two crossing pairs by an edge of
weight the triple size. Subtract the weights of a descending greedy
forest from the crossing sum, by the same pointwise argument as in
\eqref{eq:forest}. Reject the table if this is insufficient for
\eqref{eq:cut}.

\subsection{Placing the cosets}
Take \(p=5\) for \(A_6\), \(p=7\) for \(A_7,A_8\), and \(p=11\)
for the other two groups. In each case \(p\) divides the group order
just once. If precisely one term \(X\) has size \(d\) divisible by \(p\),
split it into \(d/p\) cosets of an order-\(p\) subgroup. Each other
term meets such a line in at most one point. With \(V=T\setminus\{X\}\),
the condition
\[
                       d+L(V)-F(T)+1>2d/p
\]
forces three other terms to meet one line in three distinct points.
Translate the first contact to the identity and conjugate the line
to a fixed Sylow subgroup \(P\). Now \(X\) is a subgroup containing
\(P\) and the three other terms are \(A,xB,yC\) with
\(x,y\in P\setminus\{1\},\ x\ne y\). Enumerate the triples, subgroups
and ordered contacts. For instance \(|A\cap xB|=j>0\) requires
\(B\cap x^{-1}A\ne\varnothing\) and \(|A\cap B|=j\), which together
are sufficient. If the line test is unavailable, translate one chosen
coset to a subgroup and try each conjugacy representative.

For the remaining positions choose a term with prescribed positive
intersection with an already placed term. If none exists the split
has zero overlap and was excluded by \eqref{eq:cut}.
Enumerate subgroups and take coset representatives in the intersected
term, removing duplicate cosets. Check all placed intersections.
The size of the placed union plus the remaining sizes minus the sum
of pair intersections involving any unplaced term gives a valid
lower bound. Stop the branch if it reaches \(F(T)\).
At a full placement compute the union itself. No table produces a
counterexample. This completes the proof of
Proposition~\ref{prop:weights}.\qed

\subsection{Why the \(A_7\) weight is sharp}\label{app:witness}
Hold the weights of all subgroups other than those of order seven
equal to one, and give the latter a common weight \(w\). For the
\(\psi\)-comparison on \(A_7\) we must have \(w\le4/5\).
Here are explicit witnesses, independent of the subgroup database.
Each row specifies \(X_s=x_s\gen{Y_s}\) in one-line notation on
\(1,\ldots,7\), composing right to left.
\begin{center}\small
\begin{tabular}{@{}rll@{}}\toprule
\(s\)&\(x_s\)&Generators \(Y_s\)\\\midrule
4&\cod{4213567}&\cod{5324671}\\
5&\cod{1234675}&\cod{2347561}\\
7&\cod{1234567}&\cod{2345671}\\
8&\cod{4123765}&\cod{1324576, 5234176, 6234715}\\
9&\cod{1234567}&\cod{1234675, 3241567}\\
24&\cod{4123576}&\cod{1234675, 1324576, 5234176}\\\bottomrule
\end{tabular}
\end{center}
Close the identity under left multiplication by the generators and
translate by \(x_s\). Using \eqref{eq:volume}, or inclusion-exclusion
as in \cod{witness.py}, gives
\[
\begin{array}{c|rrr}
 T&|\bigcup_{s\in T}X_s|&\Phi_\psi(T)&\Phi_\psi(T\setminus\{7\})\\\hline
 \{4,5,7,9\}&19&20&15\\
 \{5,7,8,9\}&23&24&19\\
 \{5,7,9,24\}&37&38&33
\end{array}
\]
The first row requires \(15+5w\le19\), and the other rows give the
same constraint. Proposition~\ref{prop:weights} attains it.
The examples overlap and concern the union comparison only.

\section{Auxiliary comparisons with unrestricted cyclic factors}\label{app:aux}

For the parameter \(a\) of Section~\ref{sec:spectrum}, every nonabelian
type of \(\AAc\) except the seven types following \(A_{12}\) in the first panel embeds
in \(A_{12}\). Use the algorithm of Appendix~\ref{app:algorithm}
on the following rows, taking the orders from~\cite{CL}.
Only \(A_{12}\) needs lattice caps.
\begin{center}\small
\begin{tabular}{@{}lcrrrr@{}}\toprule
Group&Parameter&Orders&Nodes&Suffix cuts&Recursions\\\midrule
\(A_{12}\)&\(a\)&179&492087361&352661114&39\\
\(L_3(4)\)&\(a\)&28&756&389&0\\
\(U_3(3)\)&\(a\)&21&233&64&0\\
\(\PSp_4(3)\)&\(a\)&38&2252&820&0\\
\(\Sp_6(2)\)&\(a\)&85&247117&169191&0\\
\(U_3(5)\)&\(a\)&34&1212&638&0\\
\(L_2(49)\)&\(a\)&29&601&255&0\\
\(M_{22}\)&\(a\)&46&5751&4407&1\\\midrule
\(A_{13}\)&\(b'\)&254&111983722&111120725&0\\
\(A_{13}\)&\(a^+\)&71&18246234&8485142&24\\
\(L_3(3)\)&\(a^+\)&22&258&20&0\\\bottomrule
\end{tabular}
\end{center}
The last three rows use the order lists in Appendix~\ref{app:algorithm}.
Only the \(a^+\) row for \(A_{13}\) is truncated, at index \(300000\).
Columns incident to the same set of rows can be merged by summing their
widths, as their maximum heights always agree. This gives respectively
\(36,42,30,6\) columns in the four checks of \cod{compare13.py},
including the \(A_{12}\) row.

Since \(b\) dominates \(a\) coordinate by coordinate, it remains to
verify exact \(b\)-comparison for the eight other types in \(\BB\).
The entries in the following calculation are integral at this parameter.
The elementary gain \((s-\sum_j\gcd(s,t_j))_+\) suffices without the
forest refinement.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Group&Candidate orders&Nodes&Suffix cuts\\\midrule
\(J_2\)&57&1951&1761\\
\(\mathrm{HS}\)&87&4387&4119\\
\(\mathrm{McL}\)&104&27928&27558\\
\(\PSp_4(7)\)&105&6981&6601\\
\(U_4(3)\)&146&278999&278366\\
\(U_5(2)\)&169&346896&344955\\
\(U_6(2)\)&382&39196079&39189800\\
\(\mathrm{P}\Omega_8^+(2)\)&345&22772190&22589102\\\bottomrule
\end{tabular}
\end{center}
Use the proper orders in~\cite{CL} in the first four rows.
For \(U_4(3),U_5(2),\mathrm{P}\Omega_8^+(2)\) take every divisor
of the group order whose complementary index is divisible by a
projection-list entry.
For \(U_6(2)\) the distinct maximal subgroup orders are~\cite{CT}
\[
\begin{gathered}
13685760,\ 13271040,\ 10321920,\ 6531840,\ 1474560,\\
1451520,\ 443520,\ 155520,\ 93312,\ 40320 .
\end{gathered}
\]
Take all divisors except that for \(443520\) use the orders in
\(M_{22}\), including the group itself. For \(13685760\) use \(U_5(2)\)
itself and the divisors of its maximal subgroup orders
\(82944,77760,46080,9720,3888,660\) as specified in the table data.
The computations in \cod{prime11.py} and \cod{coarse.cpp} use the
actual lists specified in the accompanying input files.

\section{The linear-group arithmetic}\label{app:linear}
This appendix gives the generators and tail estimates used in
Proposition~\ref{prop:linearbound}. Write \(v=|\SL_n(q)|\),
\(d=(n,q-1)\) and \(S=\PSL_n(q)\), where \(q=p^f,\ n\ge3\).
Then
\[
 v=q^{n^2-1}\prod_{j=2}^n(1-q^{-j})>\tfrac12 q^{n^2-1},
          \qquad |S|=v/d>q^{n^2-2}.
\]
Use \(\prod(1-x_i)\ge1-\sum x_i\),
\(\sum_{j=2}^nq^{-j}<1/(q(q-1))\), and \(d\le q-1\).

\subsection{Indices with proper projection}
For a subgroup \(H<T\) in \eqref{eq:linear}, pull its image in \(T/P\)
back to \(U\le\SL_n(q)\). Then
\([T:H]=[P:P\cap H][\SL_n(q):U]\).
If \(U\) is proper, its image modulo the centre is proper too, by
perfectness. Take a maximal subgroup \(J<S\) containing that image.
The following rules produce integer generators for the projected index.

\begin{enumerate}
\item If \(|J|^3<|S|\), take \(v/h\) for all \(h\mid v\) with
\(h^3<vd^2\), since \(|U|\le d|J|\).
\item For the stabilizer of a \(k\)-space, use \(1\le k\le n/2\)
by symmetry and put
\[
   g_{n,k}=\prod_{j=1}^k\frac{q^{n-k+j}-1}{q^j-1}\ge q^{k(n-k)},
 \qquad z_{n,k}=(q-1)(q^2-1)^{\one_{\{k=2\}}+\one_{\{n-k=2\}}}.
\]
Take all \(g_{n,k}u\) with \(u\mid z_{n,k}\).
Indeed the unipotent radical is a \(p\)-group, and the diagonal
quotient has normal subgroup \(\SL_k(q)\times\SL_{n-k}(q)\) with
cyclic quotient of order \(q-1\). The dimension-two blocks contribute
divisors of \(q^2-1\) after removal of \(p\)-powers. Recurse on proper
indices in blocks of dimension at least three, using the product rule
\eqref{eq:factor}. The original class always supplies the factor
\(g_{n,k}\). The case \(n-k<k\) simply exchanges the blocks.
\item If \(|J|^3\ge|S|\) and \(J\) is nonparabolic, use the multiples
\(m\) of possible inverse-image orders in Table~\ref{tab:nonpar}.
Put \(b=\gcd(v,m)\) and take \((v/b)u\) for all \(u\mid b\).
\end{enumerate}

\begin{table}[htbp]\centering\small
\caption{Nonparabolic order multiples from
\cite[Theorem 4, Proposition 4.7 and Table 7]{AB}.
Here \(G_m(x)=|\GL_m(x)|,\ S_m(x)=|\SL_m(x)|\).}
\label{tab:nonpar}
\begin{tabular}{@{}ll@{}}\toprule
Case&Order multiple\\\midrule
Direct sum, \(t=2,3,\ t\mid n\)&\(G_{n/t}(q)^t t!/(q-1)\)\\
Extension field, \(t=2,3,\ t\mid n\)&\(tG_{n/t}(q^t)/(q-1)\)\\
Subfield, \(q=x^t,\ t=2,3\)&\(\gcd(d,(q-1)/(x-1))S_n(x)\)\\
Unitary, \(q=x^2\)&\(\gcd(d,x-1)|\SU_n(x)|\)\\
Symplectic, \(n\) even&\(\gcd(n/2,q-1)|\Sp_n(q)|\)\\
Orthogonal, \(q\) odd&\(d|\SO_n^\pm(q)|\), both signs in even dimension\\
\((3,4)\)&\(3\cdot72,\ 3\cdot360\)\\
\((4,5),(4,7),(5,3)\)&\(d\cdot16\cdot360,\ d\cdot25920,\ d\cdot7920\), respectively\\\bottomrule
\end{tabular}
\end{table}

The first two normalizers have surjective determinant, using the norm
in the extension-field case. For a subfield take the product of the
scalars with \(\GL_n(x)\) and use determinant image
\((\FF_q^\times)^n\FF_x^\times\). For the unitary case use the
norm-one group of order \(x+1\) instead of \(\FF_x^\times\).
A symplectic similitude has determinant the multiplier to the
\(n/2\)-th power. In the determinant-one orthogonal case a multiplier
has \(n\)-th power one, with kernel the special orthogonal group.
In even characteristic the stabilizer of a nonsingular quadratic form
in even dimension preserves the polar alternating form. The exceptional
isomorphism \(\SL_4(2)=A_8\) is handled separately.

\para{Small parameters}
For \(\SL_3(2)\), take divisors of \(168\) at least seven except
twelve, which would require a subgroup of order fourteen normalizing
a Sylow seven-subgroup of normalizer order twenty-one.
For \(A_8\) use the maximal subgroup orders
\(2520,1344,720,576,360\)~\cite{Atlas,CL}.
In \(A_7\) use the full order or divisors of \(360,168,120,72\).
In \(2^3:\SL_3(2)\) use \(et\), \(e\mid8,\ t\mid168\), allowing
\(7\mid t,\ 3\nmid t\) only for \(t=7\), by the normalizer and
minimum-index bounds. Take all divisors for the remaining orders.
Exclude \(40,80,240\). An order-forty subgroup would normalize a
cyclic subgroup of order five with normalizer order sixty. The other
two candidates require \(S_6\). A subgroup of order eighty contains
a five-cycle but cannot be transitive on six letters, and eighty
does not divide \(120\). Index three in \(S_6\) contradicts simplicity
of \(A_6\). Reduce the resulting indices by retaining the least entry
for each odd part. This gives \(B_A,B_B\). The three generator rules for
\((3,4)\), with \(16\) adjoined, give \(B_D\) by the same reduction.

\subsection{Indices with full projection}
If \(HP=T\), choose a maximal subgroup containing \(H\).
In its primitive image \(F\), the image of \(P\) is solvable and
transitive. A minimal normal subgroup \(V\) inside it is elementary
abelian and regular, of order \(\ell^a\). The nontrivial perfect group
\(F/V\le\GL_a(\ell)\) has \(S\) as its only nonabelian composition
factor, with multiplicity one. Thus
\[
       \ell^a\mid [T:H],\qquad |S|\mid|\GL_a(\ell)|,\qquad
                        \ell^{a^2}>q^{n^2-2}.
\]
For \(\ell=p\) this implies \(a\ge n\). In class \(D\) one has
\(a\ge4\), and in class \(R\), \(a\ge5\) by the same order inequality.
For \(\ell\ne p\) the kernel is a solvable \(\Sigma\)-group and the
whole index is \(\Sigma\)-smooth. Use \(a\ge2\) for
\(\ell\in\Lambda\).

\begin{table}[htbp]\centering\small
\caption{Lower bounds on \(a\) in cross characteristic.
The entries one represent powers \(7,13\) already available in the
corresponding basic lists. Omit them and the dashes when forming
\(E_i\) from the powers \(\ell^a\).}\label{tab:cross}
\begin{tabular}{@{}crrrrrr@{}}\toprule
Class&2&3&5&7&13&31\\\midrule
\(A\)&--&6&6&1&3&4\\
\(B,D\)&--&6&6&4&4&4\\
\(R\)&--&8&6&6&5&4\\
\(Y\)&10&--&6&6&1&4\\
\(Z\)&10&8&6&6&5&3\\\bottomrule
\end{tabular}
\end{table}

To check a bound \(a\ge m\) in Table~\ref{tab:cross}, smaller \(a\)
would force \(|S|\mid|\GL_{m-1}(\ell)|<4096^7\). It suffices to test
\(q<4096,\ q^{n^2-2}<|\GL_{m-1}(\ell)|\).
The only survivor is \((n,q,\ell)=(3,2,13)\).
In dimension two the perfect image would lie in \(\SL_2(13)\) with
order a multiple of \(168\) dividing \(168\cdot13\). The full group
has a nonabelian factor of order \(1092\). An image of order \(168\)
would be \(\SL_3(2)\), which has several involutions whereas
\(\SL_2(13)\) has only \(-I\).
All proper indices outside \(A\) are at least eight. In the proper
projection case this follows from \(|S|>7!/2\) outside \(A\), using
\(|\PSL_3(3)|=5616\) for the small remaining case, and in the full
case from the powers above.

\subsection{From generators to convergent sums}
For characteristic two outside the small classes adjoin \(32\) to
the generators, and for odd characteristic \(p\) adjoin \(p^3\).
A recursion entering a small class uses the corresponding small list.
Up to factors in \(\mc S(\Pi)\), the required data then consist of
a nonempty product of basic generators for each large class that
contributes through a basic generator, and arbitrary powers of its
characteristic prime. A contribution solely from a cross-characteristic
power of Table~\ref{tab:cross} is handled by \(E_i\).
When \(p\notin\Pi\) an extra \(p\)-power is allowed only along with a
basic generator of characteristic \(p\), since a kernel with primes
in \(\Pi\) has no such \(p\)-power and the defining-characteristic
case always supplies a generator. For the additional-prime argument
in the main text, powers in \(\Lambda\) may also be absorbed at the end.

For a set \(H\) of generators, the sum of reciprocals of all nonempty
products is at most
\(\mathcal E(H)=\prod_{h\in H}(1-1/h)^{-1}-1\).
Within a characteristic, discard \(x\) if another generator \(y\mid x\)
has \(x/y\) supported on \(\Pi\cup\{p\}\). This leaves a list
\(H_p\). For the optional list \(H'_p\) also discard all \(\Pi\)-smooth
generators when \(p\in\Pi\). With \(t_p=1\) for \(p\in\Pi\) and
\(t_p=p/(p-1)\) otherwise, use \(e_p=t_p\mathcal E(H_p)\)
and \(e'_p=t_p\mathcal E(H'_p)\).
These bound the contributions to \(c'_R,c'_Y\) for \(p=2,3\),
respectively, and analogously to \(b'_R,b'_Y\) using the primed lists.
For \(Z\) use \(\prod_{p\ge5}(1+e_p)-1\) and its primed version.

Here are the cutoffs and the bounds for the unused parameters in
\cod{verify\_274.py}. Let \(Q=262144\). For each \(q=p^f\le Q\)
enumerate the generators explicitly for \(n\) from \(5\) at \(q=2\),
from \(4\) at \(q=4\), and otherwise from \(3\), up to the following
cutoff \(h(q)\) in the table below.
\[
\begin{array}{c|rrrrrr}
 q&2&3&4\text{--}11&12\text{--}89&90\text{--}257&>257\\\hline
 h(q)&7&6&5&4&3&2
\end{array}
\]
Merge across fields of the same characteristic before reducing the
finite lists. For \(h(q)<n\le24\) and \(q^{n-1}\le10^{15}\),
use \(g_{n,k}^{-1}\sum_{u\mid z'}1/u\) at each parabolic,
with \(z'\) obtained from \(z_{n,k}\) by stripping the primes of
\(\Pi\). Above this threshold use
\(\lfloor n/2\rfloor(1+5\log q)q^{1-n}\), by the harmonic sum
and \(z_{n,k}<q^5\). Natural logarithms in upper bounds may be
replaced by the binary length.

For the small-order list put \(H=(vd^2)^{1/3}\).
The sum of \(h/v\) over integers \(h\le H\) is at most \(H^2/v\),
bounded by \(6q^{-8/3}\) for \(n=3\) using \(d\le3\), and by
\(2q^{-\lfloor(n^2-5)/3\rfloor}\) for \(n\ge4\).
The first bound is used only above \(257\), where \(q^{2/3}>40\).
For the large nonparabolic list there are at most twelve order
multiples. For \(n\ge4\) each is at most \(2q^{n(n+1)/2+1}\),
and for \(n=3,\ q>257\) at most \(6q^4\), by the group order
formulas in Table~\ref{tab:nonpar}. In particular the unitary
product of factors \(1-(-x)^{-j}\), \(j\ge2\), is below two.
Summing \((m/v)(1+\log v)\) per entry gives respectively
\[
       48(1+n^2\log q)q^{2-n(n-1)/2},\qquad
       144(1+9\log q)q^{-4}.
\]
For \(n\ge25\) the two nonparabolic bounds together are at most
\(3(1+5\log q)q^{1-n}\), using
\(48n^2\le2^{n(n-1)/2-n-1}\).
Summing also the parabolic contribution gives
\(100(1+5\log q)/q^{24}\) as an upper bound for all these dimensions.

For \(q>Q\), put \(L=\log q\). The rank-three terms including a
possible extra \(q^{-3}\) have sum at most
\[
 (1+3L)/q^2+6q^{-8/3}+144(1+9L)q^{-4}+q^{-3}\le5L/q^2 .
\]
For \(n\ge4\) use \(60L n^2q^{1-n}\) per dimension and
\(\sum_{n\ge4}n^2/2^{n-4}=54\), giving at most \(3240L/q^3<L/q^2\).
For \(p\le Q\) the first power \(q_0>Q\) has \(\log q_0<36\),
so its tail is at most \(12\cdot36/q_0^2\). For \(p>Q\) the seed
sum is at most \(s_p=6\log p/(p^2(1-p^{-2})^2)\).
The corresponding nonempty product cost is at most
\((p/(p-1))s_p/(1-s_p)\le12\log p/p^2\). Enlarging the sum to
all integers above \(Q\) gives \(12(1+\log Q)/Q<12\cdot19/Q\).
Use the factor \((1-12\cdot19/Q)^{-1}\) for these omitted
characteristics. More generally an omitted list of reciprocal sum
\(s<1\) has product at most \(1/(1-s)\) by the ordered geometric
series. The finite Euler products and tail bounds are rounded
upwards on the \(10^{-22}\) grid. The final support calculations
are rational.

\section{Reproduction and limits of the checks}\label{app:run}

The article compiles from one pdf\LaTeX{} source file. The programs and
reference data are deposited separately at \ghlink~\cite{archive}.
The relevant directories are \cod{manuscripts/01\_linear},
\cod{manuscripts/10\_first} and \cod{manuscripts/13\_latest}.
The archived documents are earlier working drafts in Chinese.
This paper reorganizes their arguments and uses
Theorem~\ref{th:A} to shorten the proof of
Theorem~\ref{th:B}\ref{it:order}.
The code for earlier stages of a bound remains in the archive,
so some printed intermediate constants concern earlier theorems.

From the root of the tagged repository, with Python 3.10 or later
and a C++17 compiler, run
\begin{center}
\cod{python run\_all.py --only 1,10,13 --jobs 2}
\end{center}
The default compiler is \cod{g++}. The environment variable \cod{CXX}
can specify a compiler executable. No external Python packages are
needed for the numerical checks. For the order-seven example alone,
run \cod{python witness.py} in the last manuscript directory.
The optional companion bundle groups the same calculations by program
and has a single English-language entry point \cod{python reproduce.py}.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.35\linewidth}>{\raggedright\arraybackslash}p{.59\linewidth}@{}}\toprule
Program&Role in this paper\\\midrule
\cod{verify.py}, \cod{geometry.py}, \cod{weighted.cpp}&
Comparison on the smaller groups, base prices and geometric search.\\
\cod{ten.py}, \cod{lower.py}, \cod{upper.py}, \cod{extra.py}&
Local estimates, additional simple groups, final strict inequalities
and absent primes for Theorem~\ref{th:A}.\\
\cod{rates.py}, \cod{second.py}&
Joint loss calculation and a second evaluation by finite arrays.\\
\cod{prime11.py}, \cod{coarse.cpp}&
Order-spectrum descent and auxiliary comparisons. Its historical
terminal calculation is unnecessary here.\\
\cod{compare13.py}, \cod{degree13.py}, \cod{double13.py}&
Degree-thirteen comparisons, discarded mass and additional arithmetic
checks.\\
\cod{verify\_274.py}&
The linear-group lists, products, tail estimates and support enumeration.\\
\cod{witness.py}&
The three explicit \(A_7\) unions in Appendix~\ref{app:witness}.\\\bottomrule
\end{tabular}
\end{center}

For \(\theta,\psi\), replace \(X\) by \(\lfloor\log_2 X\rfloor\).
All thresholds then have integral coordinates with geometric tails.
Truncate each coordinate at its largest required value and put the
remaining tail mass there. One implementation conditions recursively
on the coordinates and integrates the successive maxima. The other
fills a rectangular array, takes prefix maxima in every direction,
and sums against the independent masses. For general \(r\) one may
instead condition on the odd valuations and integrate over the
increasing continuous thresholds. These checks share the numerical
input lists. For the C++ steps the scaled integer totals are checked
against the program bounds before the search.

The original lattice PDFs for the optional audit are available
from~\cite{CL}. Their hashes are listed in the archive. With the
24 local PDFs and \cod{pypdf}, the source checks compare the relevant
orders, class lengths or incidences with the inputs. The PrimGrp records
are checked against revision
\texttt{\small dc8f825fd4768497f8a326548d8d401ffeac58a2}.
The programs do not establish the underlying classification results,
the completeness of the external tables, the analytic reductions or
the arguments about infinite groups.

\section*{Disclosure of AI assistance}
\addcontentsline{toc}{section}{Disclosure of AI assistance}
OpenAI Codex was used extensively in this work. It proposed mathematical
arguments and numerical parameters, wrote and ran search and verification
programs, assisted with source checks, and drafted and edited the English
text and \LaTeX{} source. Its computational outputs are described above
so that the finite calculations can be repeated independently. The manuscript
has not been formally verified. The unrestricted \hs{} conjecture lies beyond the results claimed here.

\begingroup
\small
\phantomsection
\endgroup

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{4pt}
\interlinepenalty=10000
\setlength{\parskip}{0pt}

\bibitem{AB}
S. H. Alavi and T. C. Burness,
\emph{Large subgroups of simple groups},
J. Algebra \textbf{421} (2015), 187--233. \arx{1311.6733}.

\bibitem{BBMST}
P. Balister, B. Bollob\'as, R. Morris, J. Sahasrabudhe and M. Tiba,
\emph{On the \Erd{} covering problem: the density of the uncovered set}.
\arx{1811.03547}.

\bibitem{BEJ}
A. Ballester-Bolinches, R. Esteban-Romero and P. Jim\'enez-Seral,
\emph{Maximal subgroups of small index of finite almost simple groups}.
\href{https://doi.org/10.1007/s13398-022-01327-0}{DOI 10.1007/s13398-022-01327-0}.
\arx{2203.16976}.

\bibitem{CT}
T. Breuer, \emph{GAP Character Table Library}, maximal subgroup data for
\href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/U5(2).html}{\(U_5(2)\)}
and
\href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/U6(2).html}{\(U_6(2)\)}.

\bibitem{CK}
D. Carter and G. Keller, \emph{Elementary expressions for unimodular
matrices}, Comm. Algebra \textbf{12} (1984), 379--389.
\href{https://doi.org/10.1080/00927878408823008}{DOI 10.1080/00927878408823008}.

\bibitem{CL}
T. Connor and D. Leemans,
\emph{An Atlas of subgroup lattices of finite almost simple groups}.
\arx{1306.4820}. \href{https://leemans.dimitri.web.ulb.be/atlaslat/}{Online subgroup tables}.

\bibitem{Atlas}
J. H. Conway, R. T. Curtis, S. P. Norton, R. A. Parker and R. A. Wilson,
\emph{Atlas of Finite Groups}, Oxford University Press, 1985.
See also the \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/}{ATLAS of Finite Group Representations}.

\bibitem{CdH}
Y. Cornulier and P. de la Harpe,
\href{https://www.normalesup.org/~cornulier/MetricLC.pdf}{\emph{Metric Geometry of Locally Compact Groups}},
EMS Tracts in Mathematics \textbf{25}, 2016.

\bibitem{Duan}
L. Duan, Z. Ge, B. Wang, C. Wang and B. Xue,
\emph{On covering systems over finite nilpotent groups and lattices}.
\arx{2611.03290}.

\bibitem{Erdos}
T. F. Bloom (ed.), \emph{\Erd{} Problems},
\href{https://www.erdosproblems.com/274}{Problem 274}.

\bibitem{Lie}
P. Etingof, \href{https://ocw.mit.edu/courses/18-755-lie-groups-and-lie-algebras-ii-spring-2024/mit18_755_s24_lec_full.pdf}{\emph{Lie Groups and Lie Algebras I and II}},
MIT lecture notes, 2024.

\bibitem{FT}
W. Feit and J. G. Thompson, \emph{Solvability of groups of odd order},
Pacific J. Math. \textbf{13} (1963), 775--1029.

\bibitem{Prim}
The GAP Group and the authors of \emph{PrimGrp},
\href{https://docs.gap-system.org/pkg/primgrp/doc/chap1.html}{Primitive permutation groups},
Chapter 1 and
\href{https://github.com/gap-packages/primgrp/blob/dc8f825fd4768497f8a326548d8d401ffeac58a2/lib/cohorts.grp}{the socle data file}.

\bibitem{GM}
M. Garonzi and L. Margolis, \emph{The \hs{} conjecture for simple
and symmetric groups}. \arx{2509.25118v2}.

\bibitem{GS}
Y. Ginosar and O. Schnabel,
\emph{Prime factorization conditions providing multiplicities in coset
partitions of groups}, J. Comb. Number Theory \textbf{3} (2011), 75--86.

\bibitem{Hasa}
J. H\"as\"a, \emph{Growth of cross-characteristic representations of
finite quasisimple groups of Lie type}. \arx{1112.3941}.

\bibitem{HS}
M. Herzog and J. Sch\"onheim, \emph{Research problem no.~9},
Canad. Math. Bull. \textbf{17} (1974), 150.

\bibitem{Hough}
B. Hough, \href{https://annals.math.princeton.edu/2015/181-1/p06}{\emph{Solution of the minimum modulus problem for covering systems}},
Ann. of Math. \textbf{181} (2015), 361--382.

\bibitem{KKL}
J. Klein, D. Koukoulopoulos and S. Lemieux,
\emph{On the \(j\)-th smallest modulus of a covering system with
distinct moduli}. \arx{2212.01299}.

\bibitem{KPV}
B. Kunyavskii, E. Plotkin and N. Vavilov,
\emph{Uniform bounded elementary generation of Chevalley groups}.
\arx{2307.15756}.

\bibitem{MS}
L. Margolis and O. Schnabel, \emph{The \hs{} conjecture for small
groups and harmonic subgroups}, Beitr. Algebra Geom. \textbf{60}
(2019), 399--418. \arx{1803.03569}.

\bibitem{Maroti}
A. Mar\'oti,
\href{https://www.renyi.hu/~maroti/SelectedTopics.pdf}{\emph{Minimal degree, base size, order --- selected topics on primitive permutation groups}},
survey, p.~5.

\bibitem{Menon}
M. Menon, \emph{The \hs{} conjecture for solvable groups}.
\arx{2611.11002}.

\bibitem{MG}
S. Murakami and M. Got\^o,
\href{https://doi.org/10.1017/S0027763000023084}{\emph{On the inner automorphisms of a compact group}},
Nagoya Math. J. \textbf{4} (1952), 119--123.

\bibitem{Neumann}
B. H. Neumann,
\href{https://publi.math.unideb.hu/paper/2620}{\emph{Groups covered by finitely many cosets}},
Publ. Math. Debrecen \textbf{3} (1954), 227--242.

\bibitem{NS}
N. Nikolov and D. Segal,
\emph{Generators and commutators in finite groups. Abstract quotients
of compact groups}. \arx{1102.3037}.

\bibitem{OH}
C. B. Owens and G. L. W. Hart,
\emph{The \hs{} conjecture for almost simple groups}.
\arx{2612.23369v2}.

\bibitem{Petkov}
S. Petkov, \emph{The Herzog-Schonheim Conjecture (Erdos \#274) for
Compositional Towers, Affine Classical Matrix Groups,
Minimal-Normal-Abelian Extensions, O'Nan-Scott Socle-\(S^2\) / Wreath
Products, and Three-Fold Quasisimple Central Products},
\href{https://hexagonmath.org/2612.01630v1}{Hexagon 2612.01630v1} (2026).

\bibitem{PS}
C. E. Praeger and J. Saxl, \emph{On the orders of primitive permutation
groups}, Bull. London Math. Soc. \textbf{12} (1980), 303--307.

\bibitem{Sambale}
B. Sambale, \emph{On the complement of a union of cosets}.
\arx{2609.09052}.

\bibitem{Sun}
Z.-W. Sun, \emph{On the \hs{} conjecture for uniform covers of groups},
J. Algebra \textbf{273} (2004), 153--175. \arx{math/0306099}.

\bibitem{ST}
A. A. Suslin and M. S. Tulenbaev,
\href{https://doi.org/10.1007/BF01091768}{\emph{Stabilization theorem for the Milnor \(K_2\)-functor}},
J. Soviet Math. \textbf{17} (1981), 1804--1819.

\bibitem{Uyar}
A. Uyar,
\href{https://www.aliuyar.dev/math/herzog-schonheim-five-primes/}{\emph{The \hs{} conjecture for groups with at most five prime divisors}},
2026. \href{https://doi.org/10.5281/zenodo.25139322}{Zenodo 25139322}
and \href{https://github.com/aliuyar1234/verified-math-bounds/tree/main/192-herzog-schonheim-conjecture}{companion programs}.

\bibitem{Weibel}
C. A. Weibel, \emph{The \(K\)-book. An Introduction to Algebraic
\(K\)-theory}, Graduate Studies in Mathematics \textbf{145}, AMS, 2013.
\href{https://sites.math.rutgers.edu/~weibel/Kbook/Kbook.III.pdf}{Chapter III}.

\bibitem{Wilson}
J. S. Wilson, \href{https://doi.org/10.1215/ijm/1258488173}{\emph{A note on the finite images of profinite groups}},
Illinois J. Math. \textbf{47} (2003), 567--570.

\bibitem{Wolfram}
Wolfram Research, \href{https://reference.wolfram.com/language/ref/MathieuGroupM11.html}{\emph{MathieuGroupM11}}, default degree-eleven generators.

\bibitem{Zav}
A. V. Zavarnitsine, \emph{Finite simple groups with narrow prime spectrum},
Siberian Electronic Math. Reports \textbf{6} (2009), 1--12.
\arx{0810.0568}.

\bibitem{Quaternion}
F. Zhang, \emph{Quaternions and matrices of quaternions},
Linear Algebra Appl. \textbf{251} (1997), 21--57.

\bibitem{archive}
\emph{\Erd{} 274. Research drafts and verification code},
\href{https://github.com/IEadCa1/erdos-274/releases/tag/v0.1.0}{GitHub release v0.1.0},
21 December 2026, commit \texttt{68c700cac28f646962841b289a2cc4a115f5def8}.

\end{thebibliography}
\end{document}